\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{graphicx,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\prooflink}[1]{\unskip\nobreak\hfill\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}\parfillskip=0pt\finalhyphendemerits=0\par}

\setlist[enumerate]{leftmargin=*,itemsep=2pt}
\newtheorem{introcorollary}[introtheorem]{Corollary}

\newcommand{\code}[2]{\href{https://github.com/sapinedamo/weak-campana-sums/tree/6d09ecc6be2cd8f7e31a5519e29ad70a4b81c2dc/#1}{#2}}

\newcommand{\proofat}[1]{\hfil\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}}

\title[Spectral gaps and powerful neighbours]{Spectral gaps and powerful neighbours}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\dedicatory{Research manuscript}
\date{December 23, 2026}
\subjclass[2020]{11D75, 11A25, 11G50, 11Y50}
\keywords{Powerful integer, cube-full integer, spectral height, first jet, non-Wieferich prime, consecutive product}
\hypersetup{pdfauthor={Santiago Pineda Montoya},pdftitle={Spectral gaps and powerful neighbours},pdfsubject={Relative comparisons and explicit gap bounds}}

\allowdisplaybreaks[2]
\AtBeginDocument{%
 \setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}%
 \setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}%
 \setlength{\abovedisplayshortskip}{2pt plus 2pt}%
 \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}%
}

\begin{document}
\begin{abstract}
Let $X$ be the larger of a cube-full positive integer and a powerful positive integer at distance $K>0$.
Using the independent orders inequality of OpenAI, we derive a comparison at one embedding of a totally real field for arbitrary nonnegative flag weights. It yields $X<2^{81}K^{32.12}$, allowing common factors. We also treat independent order profiles when any excess mass belongs to an unmarked flag, retaining the full archimedean cost.
The proof propagates valuations on the common kernel of the readings over $\mathbb Q(\sqrt3)$. Higher multiplicities improve both constants. For a primitive signed sum of two cube-full integers, a nonunit $64$-full result forces opposite signs.
At unit distance a separate rational comparison gives a cutoff of $87.351$ bits for the cube-full entry. An enumeration below $2^{88}$ recovers the two pairs previously identified by DeLise and justin under their respective hypotheses.
A separate fourth-power sieve and the relative comparison give an odd simple divisor of $a^{2^j}+1$ for all integer bases $a\ge2$ and all $j\ge2$. Independently of the spectral estimates, a counted Witt bound gives many orders shared by every rational base $a/b>1$ of bounded height. The height limit may grow subpolynomially in the prime cutoff, and the prime may depend on the base. We derive consequences for consecutive products, exact powers and simple divisors of Fermat sequences, distinguishing the finite conclusions from those requiring the global comparisons.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
For $n\ge1$ write $v_p(n)$ for the exponent of the prime $p$ in $n$.
We call $n$ \emph{$k$-full} if every positive prime exponent is at least $k$.
The unit is $k$-full for every $k$. The cases $k=2,3$ are called powerful and cube-full, respectively. For instance, $432=2^4 3^3$ is cube-full although it is not a cube. A simple prime divisor has exponent one.
We use natural logarithms unless the base is indicated and put $t_+=\max(t,0)$.

Which powerful integers can lie beside a cube-full integer?
For $A>1$ cube-full, the equations $B=A-1$ and $B=A+1$ behave differently.
The first is the orientation in Erd\H{o}s Problem~366.
The second admits $8+1=3^2$ and $23^3+1=2^3 3^2 13^2$.
Only the smaller entry in each example is cube-full, since $v_3(9)=v_3(12168)=2$.
For a variable gap there is a further distinction. A prime dividing both original entries can lower an order in one entry after the common factor is removed. A prime dividing only the gap contributes through a pole of the comparison map.

\subsection{Antecedents and scope}
The conditional classification at distance one was obtained earlier by
Timothy DeLise \cite{prior17:delise} and justin \cite[Corollary~2]{prior17:justin}.
DeLise's paired evaluations lead to a bound of $2^{98.65}$ on the cube-full integer. His Lean development checks the deduction in an abstract model. Concrete realization of the assumptions and verification of the search are separate questions.
The two estimates of justin \cite[Theorem~1]{prior17:justin} are
\[
 X<\min\{2^{88}K^{31.702},2^{84}K^{32.113}\}.
\]
Jain \cite{prior17:jain} reports a computation to $10^{31}$, also crediting an independent search by Cameron.
The computation used here has the smaller endpoint $2^{88}$ and a separate implementation.

Our purpose is to compare two ways of reducing the analytic cutoff.
We use the spectral-height inequalities of OpenAI \cite{ASH9},
the quartic of Hotta \cite[Sections~8--9]{Hotta9} and the split coordinates of OpenAI \cite[Sections~15.2--15.4]{g18:emw}.
On the rational cover we retain two Witt digits and allow positive weights in a joint dyadic test.
On justin's quadratic cover we propagate information in both directions between the kernels.
The second method decreases the prefactor at $K=1$ by a factor of eight relative to $2^{84}$.
Its exponent of $K$ is larger. We compare the two ranges explicitly in Section~\ref{sec:limits}.

Three earlier results clarify what the classification can contribute. OpenAI \cite[Theorem~1.1]{g18:emw} reports a proof of the Erd\H{o}s--Mollin--Walsh conjecture. DeLise \cite{prior17:delise} already deduces the length-three product exclusion from the predecessor problem. Pham \cite{shifts} treats all four families in Problem~936 under explicit spectral assumptions. We follow the simple prime through these reductions and track the precise ranges supported by the finite check. Section~\ref{sec:limits} compares the conclusions problem by problem.

\subsection{Notation and external inputs}\label{short:unit}
For $2<T\le\infty$ write $\mathcal U(T)$ for the implication
\[
 \left.
 \begin{gathered}
  1<A<T,\quad A\text{ cube-full},\\
  B\text{ powerful},\quad |A-B|=1
 \end{gathered}
 \right\}\Longrightarrow (A,B)\in\{(8,9),(12167,12168)\}.
\]
All endpoints are positive integers. Retain only the pairs with $A<T$.

An odd simple prime divisor $p$ of $a^{p-1}-1$ is a non-Wieferich prime
to base $a$. Write $\operatorname{ord}_p(a)$ for multiplicative
order when $p\nmid a$, $\operatorname{rad}(n)=\prod_{p\mid n}p$ for
the radical, $\varphi(n)$ for Euler's totient function and
$\zeta(s)$ for the Riemann zeta function.
In the local calculations at a finite place $v\mid p$ of a number
field $E$, we use $n_v=[E_v:\Q_p]/[E:\Q]$, $\nu(p)=1$ and
$\nu(0)=+\infty$. Logarithmic valuations are $(\log p)\nu$.
An order profile $o$ specifies how many successive coefficients
to read at frequency $z>0$. Its mass is $R=\int o\,dR$ for
$dR(z)=dz/z^2$, and $L_o=\int o(z)\,dz/z$. A mark is a line
represented by a nonzero row. A flag is the line specifying
the first coordinate of a local basis.

The two analytic reductions use different results of the
14 December preprint of OpenAI \cite{ASH9}. We take the cited
theorems as external inputs throughout.
\begin{itemize}
\item $H_{24}$ denotes \eqref{prior17:spec} at unit distance with
the rational readings and profile $(L,a,b)=(4.999,1.49,3.60)$.
Proposition~\ref{ug:q} derives this instance from
\cite[Theorem~3.3]{ASH9}.
\item $H_{48}$ denotes \eqref{g18:comparison} with the relative
readings of Lemma~\ref{g18:match}. Proposition~\ref{g18:input}
deduces it for all the fibres in Section~\ref{g18:sec} from
\cite[Theorem~10.2 and Lemma~10.3]{ASH9}. Its restriction to
unit distance is $H_{48}(1)$.
\item $F_{88}$ denotes the reported exhaustive computation of
Lemma~\ref{ug:finite}. The coverage proof is elementary. The
counts and hits are computational inputs.
\end{itemize}
In particular $H_{48}(1)$ requires no additional analytic
assumption beyond the cited results. Neither reduction assumes
the exclusion of a boundary Campana signature.

\subsection{Main results}
The role of the gap is clearest before specialization to distance one. A prime of high order in the gap can cost less than several primes whose product has the same size. The first estimate retains this distinction even when the endpoints share factors.

\begin{introtheorem}[Gap at prescribed multiplicity]\label{fronta}
Using \cite[Theorem~10.2 and Lemma~10.3]{ASH9}, for distinct positive integers $A_0,B_0$ with $A_0$ cube-full and $B_0$ powerful put $X=\max(A_0,B_0)$ and $K=|A_0-B_0|$. Without any coprimality condition,
\[
 X<2^{81}K^{32.12},\qquad
 X<2^{68}K^{25.946}\quad\text{if $A_0$ is fourth-full}.
\]
For coprime endpoints the first estimate strengthens to $X<2^{81}K$ if each positive gap order $\ell=v_p(K)$ has $\ell\ge15$ or satisfies $p\ge5$ and $p\mid\ell$.
\hfill\textup{\hyperref[pf:A]{Proof at the end of Section~\ref*{g18:sec}.}}
\end{introtheorem}

At distance one the exponent of the gap disappears. The relevant quantity is then the absolute cutoff. The rational and relative comparisons offer two independent routes to a manageable interval.

\begin{introtheorem}[Two cutoffs at distance one]\label{frontb}
Suppose $A>1$ is cube-full, $B$ is powerful and $|A-B|=1$.
Each row holds under the input in its first column.
\hfill\textup{\hyperref[pf:B]{Proof in Section~\ref*{ug:sec}.}}
\[
 \begin{array}{c|cc}
 &\text{general bound}&\text{if $A$ is a noncube}\\ \hline
 H_{24}& A<2^{87.351}&A<2^{83}\\
 H_{48}(1)&\max(A,B)<2^{81}&\max(A,B)<2^{80}
 \end{array}
\]
\end{introtheorem}

One enumeration reaches beyond both cutoffs. The relative argument also admits a shorter independent check, and the applications to fourth-full integers require only the smaller computation in Proposition~\ref{short:fourthfull}.

\begin{introcorollary}[Computational and global classification]\label{frontc}
The recorded exhaustive test gives $\mathcal U(2^{88})$.
Using $F_{88}$, either row of Theorem~\ref{frontb} gives
$\mathcal U(\infty)$ under its respective external input.
In the second row $\mathcal U(2^{81})$ alone suffices as finite input.
In particular there is then no powerful predecessor of a cube-full integer greater than one, and no two consecutive cube-full positive integers.
\hfill\textup{\hyperref[pf:C]{Proof in Section~\ref*{ug:sec}.}}
\end{introcorollary}

The orientations of the two exceptions matter more than their number. Both lie above the cube-full entry. Applying the missing orientation to a square controls the product of its two neighbouring factors.

\begin{introcorollary}[Products and exact powers]\label{frontd}
Assume $\mathcal U(T)$.
For integers $x>1$ with $x^2<T$, the product $(x-1)x(x+1)$ has a simple prime divisor. If $x$ is powerful there is an odd prime dividing one neighbour simply and not dividing the other.
For integers $a\ge2$, $m\ge3$ with $a^m<T$, the predecessor $a^m-1$ has a simple prime divisor, and
\[
 a^m+1\text{ is powerful}\quad\Longleftrightarrow\quad
 (a,m)\in\{(2,3),(23,3)\}.
\]
\hfill\textup{\hyperref[pf:D]{Proof in Section~\ref*{short:triple}.}}
\end{introcorollary}

For an even base, a simple divisor on the plus side is odd. When the exponent is a power of two, the sign also determines the exact order of the base modulo this divisor.

\begin{introcorollary}[Fermat sequences]\label{fronte}
Assume $\mathcal U(T)$. Write $F_j(a)=a^{2^j}+1$ for $j\ge0$.
For even $a\ge2$ and $j\ge2$ with $a^{2^j}<T$ there is an odd prime $p$ satisfying
\[
 v_p(F_j(a))=1,\qquad \operatorname{ord}_p(a)=2^{j+1},
 \qquad v_p(a^{p-1}-1)=1 .
\]
For $a=2$ this holds also for $j=0,1$. If $T=\infty$, every fixed integer $a\ge2$ has infinitely many non-Wieferich primes.
\hfill\textup{\hyperref[pf:E]{Proof in Section~\ref*{nw:order}.}}
\end{introcorollary}

At an odd base the simple divisor could be two at every index. A separate estimate for the product of simple divisors, followed by a short computation on fourth powers, eliminates this obstruction.

\begin{introcorollary}[All bases]\label{frontf}
Using \cite[Theorem~10.2 and Lemma~10.3]{ASH9} and the finite test of Lemma~\ref{lem:fourth},
for every integer $a\ge2$ and $j\ge2$ there is an odd prime $p$ with
\[
 v_p(a^{2^j}+1)=1,\qquad \operatorname{ord}_p(a)=2^{j+1},
 \qquad v_p(a^{p-1}-1)=1 .
\]
The finite conclusion holds without a height assumption whenever
$a^{2^{j-2}}<2^{27}$.
\proofat{nw:order}
\end{introcorollary}

The relative argument works more generally than the degree
forty-eight cover. The following formulation records the flag
cost when a single embedding carries the entire profile.
\begin{introtheorem}[Relative comparison at one embedding]\label{frontg}
Assume \cite[Theorem~10.2 and Lemma~10.3]{ASH9}. Let $F$ be
totally real of degree $m$ in a totally imaginary Galois field $E$.
Use only the inclusion of $F$ with a constant mark
$P\in\mathbb P^1(E)\setminus\mathbb P^1(F)$ and a nonzero order
profile $o$. Let $\alpha_v$ be flags over $F$, $q_v$ their
logarithmic weights and $h$ the height in the chosen metrics.
Write $\mathcal V$ for the weighted sum of local pivot integrals in
logarithmic units and $\Phi_F$ for the cost per unit mass, with
normalizations as in Theorem~\ref{g18:transfer}. Then
\[
 \mathcal V\le R(h(P)+\Phi_F)
     + m\sum_v n_v q_v\max\{h(\alpha_v),-L_o/(2m)\}.
\]
The weights $q_v\ge0$ have finite support. There is no
stability requirement on them.
\proofat{sec:realtransfer}
\end{introtheorem}

For a rational base $a/b>1$ in lowest terms and a prime $p\nmid ab$,
write $\operatorname{ord}_p(a/b)$ for the order of $ab^{-1}$ modulo $p$.
Call $p$ non-Wieferich to this base if
$v_p(a^{p-1}-b^{p-1})=1$. The next theorem counts orders common to
a growing family of bases. The witnessing primes may vary with the base.

\begin{introtheorem}[Common orders for rational bases]\label{fronth}
Let $L=L(X)\ge2$ satisfy $\log L=o(\log X)$. Let $N(X,L)$ count
the integers $n\ge2$ such that for every coprime pair $1\le b<a\le L$
there is an odd non-Wieferich prime $p\le X$ to base $a/b$ with
$\operatorname{ord}_p(a/b)=n$. Using the counted height bound
of \cite{wcount},
\[
 \liminf_{X\to\infty}\frac{N(X,L)}{\log_L X}
 \ \ge\ \frac{\zeta(2)\zeta(3)}{\zeta(6)}-2\cdot10^{-1700}.
\]
In particular the same lower bound holds for the number of
distinct orders at a fixed integer base $a\ge2$, divided by $\log_a X$.
\proofat{nw:count}
\end{introtheorem}

The argument for one embedding has a second consequence. It allows
instability at an unmarked flag even when all embedding profiles
are chosen separately. The flag charges then use a common cap.

\begin{introtheorem}[Independent orders and flag weights]\label{fronti}
Assume \cite[Theorem~10.2]{ASH9}. Over a totally imaginary Galois
field $E$ of degree $e$, let the nonnegative integral step profiles
$a_g$ and the lines $\Lambda_g$ vary independently with
$g\in\operatorname{Gal}(E/\Q)$ as in Section~\ref{sec:independ}.
Assume positive total order mass. Give a line $L$ its order mass
$e^{-1}\sum_g\int_{\Lambda_g=L} a_g\,dR$ plus all flag weights
on it, counted with local degrees $n_v$. Suppose no line of
positive order mass carries more than half the total mass.
Then \cite[(10.5)]{ASH9} holds with each charged flag height
$h(\alpha)$ replaced by
\[
 \max\left\{h(\alpha),-\frac{1}{2e}\sum_g\int a_g(z)\,\frac{dz}{z}\right\}
\]
for every admissible envelope and partition, including the clipping
cost. No mass test is required for a line occurring only as a flag.
\proofat{sec:independ}
\end{introtheorem}

\section{Proof strategy and dependencies}
Theorem~\ref{fronti} uses the external stable inequality directly.
Theorem~\ref{fronth} uses the counted estimate independently.
Neither argument enters the numerical cutoffs below.

The second diagram uses the full unit classification. A shorter path
for triples and powers of exponent at least four runs from
Theorem~\ref{fronta} through Proposition~\ref{short:fourthfull}.
It does not use the enumeration of cube-full integers.

Corollary~\ref{frontf} uses the relative estimate of Theorem~\ref{h18:orders}, Proposition~\ref{prop:prod}, the independent fourth-power test and Lemma~\ref{nw:lift}. This path bypasses the unit-pair search. The first diagram separates the two comparisons. Each upper path has its own external input. The rational argument begins with the quartic identity and bounds simultaneous readings at two. In the quadratic argument, the relative change of coefficients precedes the propagation of valuations. The table of deficits feeds the variable-gap estimate and its refinements.

\tikzset{proofstep/.style={draw=black!72,rounded corners=1.3pt,align=center,text width=6.35cm,minimum height=1.02cm,inner sep=3pt,font=\small},main/.style={proofstep,fill=black!5,very thick},outer/.style={proofstep,dashed,draw=citeblue},cond/.style={proofstep,dashed,draw=BrickRed,fill=BrickRed!3},arr/.style={-{Stealth[length=1.8mm]},semithick,draw=black!75}}
\begin{center}
\begin{tikzpicture}
\node[outer] (l0) at (-3.65,0) {Hotta \cite{Hotta9}, DeLise \cite{prior17:delise}\\OpenAI \cite[Theorem~3.3]{ASH9}};
\node[outer] (r0) at (3.65,0) {justin \cite{prior17:justin}, OpenAI \cite{g18:emw}\\OpenAI \cite[Theorem~10.2]{ASH9}};
\node[proofstep] (l1) at (-3.65,-1.53) {$H_{24}$, Proposition~\ref{ug:q}\\Rational readings and comparison};
\node[proofstep] (r1) at (3.65,-1.53) {$H_{48}$, Proposition~\ref{g18:input}\\Theorem~\ref{frontg} and Lemma~\ref{g18:match}};
\node[proofstep] (l2) at (-3.65,-3.06) {Lemmas~\ref{prior17:pivot}, \ref{d18:digits}, \ref{d18:weighted}\\Third slot and two digits};
\node[proofstep] (r2) at (3.65,-3.06) {Lemmas~\ref{g18:prop}, \ref{g18:word}\\Propagation and reading sequences};
\node[proofstep] (l3) at (-3.65,-4.59) {Local tests at the exceptional primes\\and the large root};
\node[proofstep] (r3) at (3.65,-4.59) {Deficits and gap inequality\\Proposition~\ref{g18:bad}, Theorem~\ref{g18:main}};
\node[proofstep] (l4) at (-3.65,-6.12) {Weighted cutoffs\\Theorem~\ref{d18:cut}};
\node[main] (r4) at (3.65,-6.12) {Theorems~\ref{r18:prime}, \ref{h18:orders}\\Theorem~\ref{fronta} and unit refinements};
\node[main] (end) at (0,-7.73) {Theorem~\ref{frontb} at $K=1$\\Each column supplies its own row};
\foreach \q in {l,r}{\foreach \i/\j in {0/1,1/2,2/3,3/4}\draw[arr](\q\i)--(\q\j);}
\draw[arr](l4.south)--(end.north west);
\draw[arr](r4.south)--(end.north east);
\end{tikzpicture}
\end{center}
Blue dashed frames indicate sources. The red dashed frame denotes a computational input. Heavy frames identify main conclusions. Arrows run from premises to consequences.
Corollary~\ref{g18:unit} is the special case of the second diagram in which Theorem~\ref{g18:main} supplies the cutoff. The relaxed $85$-bit argument in Proposition~\ref{ug:f} also reaches the finite interval without either extra gain at the simple centres.

\begin{center}
\begin{tikzpicture}
\node[cond] (x) at (-3.65,0) {$F_{88}$, Lemma~\ref{ug:finite}\\Both signs tested};
\node[proofstep] (y) at (3.65,0) {Either row of Theorem~\ref{frontb} or\\Proposition~\ref{ug:f} at distance one};
\node[main] (z) at (0,-1.68) {Corollary~\ref{frontc}, via Theorem~\ref{ug:main}\\Finite test alone for finite scope};
\node[main] (u) at (-3.65,-3.36) {Corollary~\ref{frontd}, Lemma~\ref{short:middle}\\Products and exact powers};
\node[proofstep] (v) at (3.65,-3.36) {Simple divisors and lifting\\Lemma~\ref{nw:lift}};
\node[proofstep] (w) at (-3.65,-5.04) {Powers of two\\Corollary~\ref{short:two}};
\node[main] (t) at (3.65,-5.04) {Corollary~\ref{fronte}\\Orders and infinitude};
\draw[arr](x.south)--(z.north west);\draw[arr](y.south)--(z.north east);
\draw[arr](z.south west)--(u.north);\draw[arr](z.south)--(0,-5.04)--(t.west);
\draw[arr](u)--(w);\draw[arr](v)--(t);
\end{tikzpicture}
\end{center}
The lifting argument needs a simple prime. At an even base the successor supplies an odd one of prescribed order. For an odd base the predecessor instead allows a recursion avoiding previously chosen primes.

\section{Rational comparison and local coordinates}\label{prior17:section}

We first explain the local conventions shared by the two covers. The
notation in this section is rational. We reset the field, target rows,
order profile and constants at the start of Section~\ref{g18:sec}.
The weighted argument below needs only $G=1$ and $k=3$. Keeping the
parameter $G$ here exhibits the three branch values and explains the
change to a signed variable gap.

\subsection{The comparison and the height of the fibre}
The rational cover assigns distinct local roles to the two endpoints and to their gap. Keeping the third parameter visible lets us use the same quartic identity later over a quadratic field.

Let $A,J,G$ be positive pairwise coprime integers with one the sum of
the other two. Take $y=A/G$ if $J=|A-G|$ and $y=-A/G$ if $J=A+G$.
Thus $|y|=A/G$ and $|1-y|=J/G$, including $G=A+J$.
Assume $A$ is $k$-full, $k\ge3$, and $J$ is powerful. Put
$Y=Gy\in\{\pm A\}$ and consider
\[
 F(U)=G(T-1)(T-9)^3+64YT^3,\qquad T=U^6,\qquad
 P_U=[1-U:\zeta_3-\zeta_3^2U],
\]
where $\zeta_3$ is a primitive cube root of unity. Write $\rho=\zeta_3-\zeta_3^2$.
The roots are nonzero and simple. Indeed the derivative of
$(T-1)(T-9)^3/T^3$ is $(T-9)^2(T^2+18T-27)/T^4$ and
\[
 (T-1)(T-9)^3+64T^3=(T^2+18T-27)^2.
\]
Thus the excluded finite critical parameters are $0,1$.

Nonrationality works for every such $y$. A rational mark would give
$U\in\mathbb Q(\zeta_3)$ by inversion. Conjugation sends $P_U$
to $P_{1/\bar U}$, so $|U|=1$. Equating the rational function
at $T$ and $1/T$ and clearing denominators gives
\[
 (T-1)(T+1)(27T^2-46T+27)(27T^2+10T+27)=0.
\]
The quadratic factors have discriminants $-800,-2816$ and neither
splits in $\mathbb Q(\sqrt{-3})$. The root $1$ would give $y=0$.
The root $-1$ would give a fourth root of unity of order four in
that field by taking $U^3$.

Fix a common finite Galois field $E$ containing the roots and $\zeta_3$.
At $v\mid p$ use $\nu(p)=1$ and $n_v=[E_v:\mathbb Q_p]/[E:\mathbb Q]$.
Use the metric with Gram matrix
$2\left(\begin{smallmatrix}1&1/2\\1/2&1\end{smallmatrix}\right)/\sqrt3$
of determinant one. Choose a real matrix of determinant one whose product with its transpose is this Gram matrix, for example its positive square root. The rows $(1,\zeta_3)$ and $(1,\zeta_3^2)$
are orthogonal, of squared norm $\sqrt3$. At the six roots of unity
$\omega^6=1$ the targets $P_\omega$ are rational, with three primitive
rows of each height
\[
 S_0=\tfrac12\log2-\tfrac14\log3,\qquad S_1=S_0+\tfrac12\log3
\]
according as $\omega^3=1,-1$. The corresponding triples of rows, up to sign, are
\[
 (0,1),\ (1,-1),\ (1,0)\qquad\text{and}\qquad (2,-1),\ (1,1),\ (1,-2).
\]
Both heights are positive, so the charge cap in the cited theorem
does not change them. The minimum of the two local valuations of
the marked row is $\min(0,\nu U)+\delta_v(U)$, where
$\delta_v(U)=\min(1/2,\nu(1-U))$ if $p=3$ and $U$ is integral
and is zero otherwise. This follows by subtracting $\zeta_3^2$ times
the first entry from the second.

Use the conventions of \cite[Section 2]{ASH9}.
In $W(\mathcal O_{\mathbb C_p^\flat})$ put $\theta_s=\theta\varphi^s$
for Fontaine evaluation after Witt Frobenius, and
$\xi=p-\langle p\rangle$ for a generator of $\ker\theta$.
Brackets denote Teichm\"uller representatives from compatible roots.
For algebraic integral $t$, let $\widetilde t$ be the algebraic lift
modulo $\xi^2$ after inverting $p$, and set
$\partial t=\theta((\widetilde t-\langle t\rangle)/\xi)$.

For $1<a<b<L<5$ take the measurement order
$o(z)=\mathbf1_{[1,L)}(z)+\mathbf1_{[a,b)}(z)$ and put
\[
 R=1-1/L+1/a-1/b,\qquad \lambda=(1/a-1/b)/R.
\]
The measure is $dz/z^2$. For $1\le u<p$ slot $i$ has frequency
$p^iu$ and $o(p^iu)$ successive readings. A pivot is the minimum
valuation of a nonzero output on the common kernel of earlier
readings. Sum the pivots with discounts $p^{-i}$ and integrate
in $u$. At each place and mark choose a primitive
rational target row, complete it to a unimodular basis and use
a weight $w\log p$, $w\ge0$. We use only finitely many positive
weights. Write $D_v^0$ for the joint pivot integral before
subtracting scalar contacts, and put
\[
 H_v(U)=\delta_v(U)+\frac{D_v^0}{R\log p}-\frac{w S}{R},
\]
where $S$ is the target height. For order one or two and coordinate
$t$ in this basis with $\nu(t)\ge c\ge0$ and $\nu(\partial t)\ge d$,
$d\le c$, the isolated lower bounds in units of $\log p$ at $x=wz$ are
\[
 I_1(x;c,d)=\min(x/2,c-x/2),\qquad I_2(x;c,d)=\min(x,d,2c-x).
\]
These are the isolated-layer lemma in \cite[Section 2]{ASH9}.
Integrating the corresponding bounds gives a lower bound on
$D_v^0/\log p$, since imposing more kernels restricts the possible
outputs. At zero weight this contributes at least $-\lambda(-d)_+$
after division by $R$.

Let $c_F$ be the positive content of the defining polynomial
$F$, and let $\mathfrak m(F)$ be its logarithmic Mahler measure,
the log absolute leading coefficient plus the sum of the positive
parts of the log root moduli. Denote the total archimedean and
scalar contact cost per mark after division by $R$ by $\Phi$.
The specialization of the cited spectral inequality after summing
the marks is
\begin{align}
 \sum_{p,v\mid p}n_v\log p\sum_U H_v(U)
 &\le \mathfrak m(F)-\log c_F+6\log3+24\Phi \notag\\
 &\quad+\tfrac12\sum_U\log(1+\min(|T|,|T|^{-1})^{1/3}).
 \label{prior17:spec}
\end{align}
Each constant mark has mass $R$. Divide the
comparison by $R$, move the scalar contact subtraction to the right
and use the upper sign for reflection. Each embedding permutes
the roots, so the infinite-place sum follows from
$\|P_U\|^2=\sqrt3(1+|U|^2)$ for our representative.
At finite places add $\delta_v(U)$ on the left.
The sum of the ordinary heights of $U$ is
$\mathfrak m(F)-\log c_F$, by factoring the primitive polynomial
over the integers. This gives \eqref{prior17:spec} with the normalization stipulated in $H_{24}$.

Write $f(x)=x\log x$ with $f(0)=0$ and use the intervals in
reciprocal frequency with their orders
\[
 (l,h,i)\in\{(1/L,1/b,1),(1/b,1/a,2),(1/a,1,1)\}.
\]
For a second interval use $(r,t,j)$. With
$\Gamma=\gamma_{\rm Euler}+\log(2\pi)$, where
$\gamma_{\rm Euler}$ is Euler's constant, the upper cost $2R\Phi$ equals
\begin{align*}
 &\sum \tfrac{i^2}{2}\big[f(h)-f(l)-f(h-l)-(h-l)\Gamma\big]\\
 &-\sum_{h\le r}\tfrac{ij}{2}
   \big[f(t-l)-f(r-l)-f(t-h)+f(r-h)\big]\\
 &+\sum \tfrac{ij}{4}
   \big[f(h+t)-f(h+r)-f(l+t)+f(l+r)\big]\\
 &+\sum ij\sum_{p^e\le L,\ e\ge1}\log p\,
      \big[\min(h,t/p^e)-\max(l,r/p^e)\big]_+ .
\end{align*}
The last two sums run over ordered pairs. These expressions follow
from the scalar contact and archimedean formulas of
\cite[Section 2.1]{ASH9} as in \cite[Section 8.3]{Hotta9}.
In reciprocal frequency the two cross kernels integrate by
$f''(x)=1/x$ at the difference and the sum. The difference term
has the minus sign because the mark is constant. The contact
integral measures the overlap with the rescaled second interval.
We denote the first two lines of this cost by $C$ and the
third by $D_+$. All contacts remain charged when we improve a pivot below.

\subsection{Retaining the third reading}
Bounds for isolated readings discard the vanishing of earlier layers. The third evaluation in a dyadic orbit is the first one that can exploit two preceding kernels.

For $t\ne0$ write $\mathcal L(t)=\partial t/t$, allowing ratios
by multiplicative extension. Brackets of the same nonzero element
differ by a unit with evaluation one. Thus $\mathcal L$ is well-defined
modulo integral errors, and satisfies the logarithmic product rule
there. For integral arguments the ordinary rules for sums and products
hold modulo integral errors by lifting the relation and subtracting the
bracket relation, whose error belongs to $\xi W(\mathcal O_{\mathbb C_p^\flat})$.
This also treats division by units. Unramified integers have integral
first coefficients by differentiating their separable residue equations
and expanding in an integral unramified basis. In a tame field of
ramification index $e$ the bounds for integral $t\ne0$ are
\[
 \nu(\mathcal L(t))\ge-1,\qquad
 \nu(\partial t)\ge\max\{\nu(t)-1,1/e-1\}.
\]
Indeed, after unramified enlargement expand in powers of $p^{1/e}$.
The logarithmic coefficient of this uniformizer has valuation at
least $-1$ since $e$ is a unit. This gives the second lower bound
$1/e-1$ in the expansion. Factoring out the uniformizer power
gives the logarithmic bound and hence $\nu(t)-1$.

Write a frequency as $p^s u$ with $1\le u<p$. The joint reading
of a zero-weight row $(1,t)$ uses common integral Witt inputs $(V,W)$.
At slot $s$, the first reading is $\theta_s V+t\theta_s W$.
In its kernel transport by $\varphi^s$ to slot zero. The second
reading is
\[
 \theta\big((\varphi^s V+\langle t\rangle\varphi^s W)/\xi\big)
   +(\partial t)\theta_s W.
\]
This follows by lifting the row modulo $\xi^2$ and using uniqueness
of the algebraic lift. The quotient inside $\theta$ is integral.
A pivot is the infimum of the valuation of nonzero readings on the
preceding kernel. The cited pivot lemma permits any interleaving
preserving order within each slot. A pivot at slot $s$ has mass
$p^{-s}du/u^2$ in the unnormalized integral.

\begin{lem}[Joint readings at zero weight]\label{prior17:pivot}
Put $c\le\nu(t)$, $c\ge0$, and $d=(-\nu(\partial t))_+\le D$.
Relative to the isolated estimates $0,-D$ for layers one and two,
two consecutive slots of orders $i,j$ save at least the following
in units of the higher slot.
\[
\begin{array}{c|cccc}
 ij&11&12&21&22\ (p=2,\ D\le1)\\ \hline
 q_{ij}&\min(1,c)&\min(1,c+D)&\min(1,c+pD)&\min(1,c+2D)+D .
\end{array}
\]
For $p=2$, the pattern $121$ saves at least $2q_{12}+1$ in
units of its last slot.
\end{lem}
\begin{proof}
For any integral input $Z$ the reduction modulo $p$ gives
\[
 \min(1,\nu(\theta_{s+1}Z))=\min(1,p\nu(\theta_s Z)).
\]
The first kernel imposes $\nu(\theta_s V)\ge c+\nu(\theta_s W)$.
The second kernel additionally imposes $\nu(\theta_s W)\ge d$,
since a term of negative valuation cannot cancel an integral term.
For $11$ read the lower slot first to obtain the stated bound.
For $12$ read the upper slot first. The lower first pivot,
in upper units, is at least $\min(1,c+d,pc+\min(1,d))=\min(1,c+d)$.
The upper second reading saves $D-d$. For $21$ read the lower
slot first. The upper first pivot is at least $\min(1,c+pd)$ and
the lower second reading saves $p(D-d)$. For $22$ in the same
order the upper second pivot is nonnegative, because
$\min(1,2d)\ge d$. This proves the pair bounds of
\cite[Section 4]{prior17:delise}.

For $121$ read the middle slot first and then the other two.
The first pair contributes at least $2q_{12}$ in last-slot units.
Modulo $p$, the vanishing of the first readings at consecutive
slots zero and one imposes
$(t-t^p)\theta_1 W\equiv0$, by raising the first equation to
the $p$th power. Since $\min(1,\nu(\theta_2 W))\ge
\min(1,\nu(\theta_1 W))$, the last reading is congruent to
$(t-t^p)\theta_2 W\equiv0$. It saves a full unit. This argument
works for the first reading at any subsequent consecutive slot,
for arbitrary $p$ and integral $t$.
\end{proof}

\subsection{Local estimates for an arbitrary numerator}
The local estimates now have to be summed over the roots of the quartic. The simple roots supply a positive multiple of each numerator order, while ramified roots can reduce that gain.

Choose positive parameters $w_0,w_1$. Define
\[
 g_i=\frac{\int_1^L I_{o(z)}(w_i z;1,1-1/k)\,dz/z^2-S_i w_i}{R},
 \qquad s=3(g_0+g_1).
\]
We use profiles for which both $g_i$ are positive. A target of
contact $c>0$ with first coefficient of valuation at least $c-1$
contributes at least $c g_i-\lambda(1-c/k)_+$ beyond its content,
using weight $c w_i$ and homogeneity. Only the second layer can lose
from decreasing the coefficient bound from $c-c/k$ to $c-1$.
The determinant of the rows at $U,\omega$ is, up to sign,
$\rho(U-\omega)$. After dividing by both contents, positive
determinant valuation gives the contact in an integral chart
by the unimodular basis condition.

Here and below $g_i(c;w)$ denotes the same integral with $k$ replaced by $c$ and $w_i$ by $w$. Thus $g_i=g_i(k;w_i)$. For the present purpose $G=1$, so no pole at $2$ or $3$ is needed.
We record the local calculations, adapting
\cite[Sections 8.2 and 9.5--9.6]{Hotta9}. Write $m=\nu(y)$.
For $p\ge5$ the three branch values $0,1,\infty$ have disjoint
centres by the factorizations above and the discriminant
$432$ of $T^2+18T-27$. Above zero there are six simple and six
triple centres. Above one there are twelve double centres and above
infinity the indices are $6,18$. Each local parameter is a power
of a local coordinate times a unit, with exponent prime to $p$.
Over an unramified enlargement the unit has that root by Hensel's
lemma. Thus a parameter of valuation $n$ yields coordinate depth
$n/e$ in a tame extension at a centre of index $e$, using $1/U$
at infinity if needed. The tame coefficient bound applies to
the difference from the unramified centre. Outside the three
branch values the roots are unramified by the derivative formula.
Consequently the simple targets at $m>0$ give at least $s m$,
and the other centres over zero and one incur no loss since
$A,J$ are respectively $k$-full and powerful. At a pole of order
$n$ the total loss is at most
$\lambda((6-n)_++(18-n)_+)$, counting the $e$ roots at each centre.

At $2$ and $m\ge0$ all $T$ are units. Put $V=T-1$.
For $0\le m\le6$ one has $\nu(V)=\nu(V-8)=t_0=(6+m)/4$,
by $\nu V+3\nu(V-8)=6+m$ and $\nu(8)=3$. For $3\le m\le6$
logarithmically differentiate
$y=-V^4(1-8/V)^3/(64(1+V)^3)$. The multiplier of $\mathcal L(V)$ is
\[
 \frac{V^2+20V-8}{V(1-8/V)(1+V)}.
\]
Its valuation is $3-t_0$. Other terms have valuation at least
$-1$ by the integral rules and the rational coefficient bound.
Thus $\nu(\mathcal L(V))\ge t_0-4$. Choose $Z=\pm U^3-1$ of
valuation $t_0-1$ using $T-1=(U^3-1)(U^3+1)$.
In $V=2Z(1+Z/2)$ the logarithmic multiplier
$2(1+Z)/(2+Z)$ is a unit, with possible error of valuation
at least $-1$ from the factor $2$. Hence
$\nu(\partial U)\ge\min(0,2t_0-5)$ by cubing and reducing modulo
integral errors. We can take $c=1$ at the nearest sixth root since
the cube roots of each sign separate modulo two.

If $m=0$, then $n=\nu(1-y)\ge2$. Set
$P=V^2/8+5V/2-1$, so $P^2=(1-y)T^3$ and $\nu P=n/2$.
Differentiate the two integral summands in $P$ by their logarithmic
rules and compare with $\partial P=P(\mathcal L(1-y)+3\mathcal L(T))/2$.
The multiplier of $\mathcal L(V)$ is
$V^2/4+5V/2-3PV/(2T)$ of valuation $1/2$
(the three valuations are $1,1/2,1/2+n/2$).
Errors have valuation at least $\min(-1,n/2-2)\ge-1$.
As $t_0=3/2$, this gives $\nu(\partial V)\ge0$ and
$\nu(\partial U)\ge-1$ by $T=U^6$. Both factors $U^3\pm1$
have valuation $3/4$ since their difference has valuation one.
The target chart uses unramified integral coefficients with unit
denominator, so $c=3/4,D=1$ work for the pivot lemma.

If $m\ge7$, there is one root with $\nu(V)=m-3$ and three
with $\nu(T-9)=1+m/3$. Indeed scaling $V=8W$ gives a unit
times $W(W-1)^3$ of positive valuation $m-6$ and a simple
residue root at $W=0$. The first root $T$ is rational locally
and $T\equiv1\bmod 16$. Its square root near one is rational
by Hensel lifting, and cubing is unramified. The six simple
targets thus have contact $m-4$ and coefficient bound $m-5$.
At the other roots put $Z=T-9$. In
$y=-(8+Z)Z^3/(64(9+Z)^3)$ the logarithmic multiplier of $Z$ is
$3+Z/(8+Z)-3Z/(9+Z)$, a unit. Factoring $8(1+Z/8)$ gives
$\nu\mathcal L(Z)\ge-1$ and then $\nu\mathcal L(V)\ge-1$.
As $\nu V=3$, the preceding signed cube argument gives
$\nu(\partial U)\ge0$ and we take $c=1$ for these eighteen roots.

At $3$ write $y=(1-T)(1-9/T)^3/64$.
When $U$ does not reduce to one and is integral we can use
$t=(\zeta_3-\zeta_3^2 U)/(1-U)-1$. Here $c=1/2$ works as a lower bound,
and
\[
 \nu(\partial t)\ge\min(-1/2,1/2+\nu(\partial U)).
\]
Indeed the coefficients involving $\zeta_3$ are tame and the multiplier
of $\partial U$ is $\rho/(1-U)^2$. The reciprocal chart for
nonintegral $U$ has the same bound with $1/U$.

If $m\ge k$, one root $T$ is near one and three have
$T=9W$, $\nu(W-1)=m/3$. This follows by reduction of the quartic,
Hensel lifting at one and inspection of the displayed expression
for $y$ when $T$ is a nonunit. For the first root
$\nu(1-T)=m$. It has a sixth root near one in $\mathbb Q_3$
of depth $m-1$ by Hensel's lemma applied at one, since $m>2$.
Multiply by the six roots of unity. Division of the row determinant
by the two contents now gives contacts $m-u_i$, with
$u_0=3/2,u_1=1/2$. Indeed both rows have content $1/2$ for
the short targets and zero for the long ones. The coefficients
satisfy the tame bounds. For the other roots, set $Z=W-1$.
Differentiating $y=(1-9W)Z^3/(64W^3)$ gives multiplier
$3-3Z/W-9Z/(1-9W)$ of valuation one for $\mathcal L(Z)$.
Hence $\nu\mathcal L(Z)\ge-2$,
$\nu\mathcal L(W)\ge\min(0,m/3-2)\ge-1$ and
$\nu\mathcal L(U)\ge-2$ by $U^6=9W$.
Since $\nu U=1/3$, we may take $D=7/6$.

If $y\equiv-1\bmod3$, the simple unit root $T$ reduces to $2$.
It is rational locally, so $\nu(\partial U)\ge-1$ and $D=1/2$
suffices. The other three roots give $T=9W$ with $W,W-1$ units,
since $0<\nu T<2$ would force $y\equiv1$ and $\nu T>2$
would force a pole. The multiplier of $\mathcal L(W)$ is
$3/(W-1)-9W/(1-9W)$ of valuation one. Now $\mathcal L(y)$
is integral, giving $\nu\mathcal L(W)\ge-1$ and again $D=7/6$.

If $y\equiv1\bmod3$ then $n=\nu(1-y)\ge2$.
All roots $T$ reduce to zero. The square identity for $1-y$
gives $n=\nu T$ for $\nu T<3/2$ and $n=6-3\nu T$ for
$\nu T>3/2$, both impossible. Hence $\nu T=3/2$.
Its ramification index is even and at most four. Adjoining
$\sqrt{27}$ still gives a tame field of index at most four,
because the valuation of $27$ in the integer normalization
there is even and square roots of units give unramified extensions.
Now $T/\sqrt{27}$ is a unit, so the tame bound gives
$\nu\mathcal L(T/\sqrt{27})\ge-3/4$. Since
$2\mathcal L(\sqrt{27})=3\mathcal L(3)$ modulo integral errors,
we get $\nu\mathcal L(T)\ge-3/4$. Thus
$\nu U=1/4$ and $\nu(\partial U)\ge-3/2$, giving $D=1$.

\subsection{Tame logarithmic coefficients}\label{sec:tame}
The variable-gap calculation will also need the following observation. For a rational argument $r\ne0$, put $\rho_p(r)=0$ when $p\mid v_p(r)$ and $\rho_p(r)=1$ otherwise.
Let $p\ge5$. For a rational number $r=p^e u$ with $u$ a
$p$-unit, $\mathcal L(r)=e\mathcal L(p)+\mathcal L(u)$
modulo integral errors. The second term is integral and
$\nu(\mathcal L(p))\ge-1$, so the lower bound is $-\rho_p(r)$.
This uses the Witt logarithmic coefficient defined in
Section~\ref{prior17:section}. No identification with a choice
of approximate derivation is required.

Suppose locally that a rational parameter $r$ is of the form
$z^a h(z)$ with $\nu z>0$, $p\nmid a$ and $h$ a rational
function over the unramified integers having unit numerator and
denominator at zero. The rules for products, sums and division
by units give, modulo integral errors,
\[
 \mathcal L(r)=\left(a+z\,h'(z)/h(z)\right)\mathcal L(z).
\]
Indeed the coefficient of $\partial z$ in $\partial h(z)$ is
$h'(z)$, and all coefficients of $h$ contribute integral terms.
The multiplier is a unit. Hence
$\nu(\partial z)\ge\nu z-\rho_p(r)$.

In particular, at a simple centre any other parameter obtained by multiplying $z$ by a unit rational function of this kind has the same bound. At a pole of order divisible by $p$ the coefficient of $z$ is integral.

\subsection{Masses and integration}\label{sec:masses}
For the profile of the next section, the intervals determining adjacent orders can be read off directly.
At $2$ the first two slots have orders $12,22,21$ on the
intervals cut by $1,a,b/2,2$. The third is present exactly
on $[1,L/4)$ and has order one, so the triple is $121$.
At $3$ the pairs have orders $12,11,21$ on the intervals cut by
$1,b/3,a,L/3$. Define
\begin{align*}
 B_2&=6/R,&E_2&=\frac{24}R\left(\frac1{2a}-\frac1b\right),&
 D_2&=\frac{24}R\left(\frac14-\frac1L\right),\\
 B_3&=\frac{24}R\left(\frac13-\frac1L-
             \frac12\left(\frac1b-\frac1{3a}\right)\right).
\end{align*}
These are the normalized masses on all twenty-four marks with
one unit at the second dyadic slot, one extra on pattern $22$,
one at the third dyadic slot, and one on ternary pairs with
half on $11$, respectively. This follows by integrating
$p^{-i}du/u^2$ at slot $i$. In particular $D_2$ counts only
the gain omitted in the two-slot calculation.

All decimal parameters are rational. For an interval $[u,v)$
of order $i$, put $d=1$ for $i=1$ and $d=1-1/k$ otherwise.
Clip $d/w$ and $(2-d)/w$ to $[u,v]$, obtaining $x,z$.
Integrating the three affine pieces against the reciprocal-square
density gives
\[
 \tfrac i2\left(w\log(x/u)+d(1/x-1/z)+2(1/z-1/v)-w\log(v/z)\right).
\]
This computes the gains without quadrature. In $\Phi$ use
$\Gamma>2.41509$, obtained from
$\gamma\ge\sum_{i=1}^{300000}1/i-\log300000-1/300000$
by integral comparison and $\pi>3.1415926535$ by Machin's formula
and alternating series. For $1\le x\le2$ sum
$2\sum_{j=1,3,\ldots,83} z^j/j$, $z=(x-1)/(x+1)$,
with error at most $2z^{85}/(85(1-z^2))$. Binary scaling places
all logarithm arguments in this interval, using fewer than
$25$ shifts. Thus individual errors are below $10^{-35}$.

\section{Two Witt digits and a weighted test on the degree twenty-four cover}
\label{d18:section}

The last slot of a dyadic triple still carries information after
the first congruence has been imposed. Two earlier evaluations
can force divisibility in the second Witt digit. To use this
observation, we also have to keep a positive weight on the short
dyadic flag. This changes all the readings in the orbit, including
the readings whose kernels supply the congruences.

We retain the degree twenty-four map of Hotta
\cite[Sections 8 and 9]{Hotta9}, the pair method of DeLise
\cite[Section 4]{prior17:delise} and the comparison of OpenAI
\cite[Theorem 3.3 and Section 2]{ASH9}. The calculation below
uses a single order function for every mark and embedding. It does
not use either the different cover of \cite{prior17:justin} or the
finite search of \cite{prior17:jain}.

\begin{thm}[A cutoff from the degree twenty-four comparison]
\label{d18:cut}
Use \cite[Theorem~3.3]{ASH9} in the rational coordinates
of Section~\ref{prior17:section}, as verified for the profile
below in Proposition~\ref{ug:q}. Let $A>1$ be cube-full and suppose that either
$A-1$ or $A+1$ is powerful. Then
\[
       \log_2 A<87.351,\qquad
       \log_2 A<83\quad\text{if $A$ is not a cube}.
\]
\end{thm}

We prove the two inequalities together. The noncube improvement
will use a discrete fact about the factorization of $A$. In the
orders where the exceptional primes give the weakest bounds,
a noncube must have some prime $p\ge5$ occurring at least four
times. We account for this before rounding the final height.

\subsection{A two-digit estimate}
The gain at two depends on how much of a congruence at one evaluation persists at the next. Two Witt coordinates suffice to make the needed persistence quantitative.

Use the normalization $\nu(2)=1$, and set $\nu(0)=+\infty$.
Write $\mathcal A_2=W(\mathcal O_{\mathbb C_2^\flat})$ and
$\theta_i=\theta\varphi^i$ as in Section~\ref{prior17:section}.
All estimates in this subsection are local.

\begin{lem}\label{d18:digits}
Let $Z\in\mathcal A_2$ satisfy $\nu(\theta_0 Z)\ge h_0$ and
$\nu(\theta_1 Z)\ge h_1$, with $h_i\ge0$. Put
$r=\min(1,h_0)$ and $q=\min(2r,h_1)$. Then
\[
 \nu(\theta_2 Z)\ge\min(2,4r,2q-1).
\]
In particular $h_0,h_1\ge2$ imply $\nu(\theta_2 Z)\ge2$.
\end{lem}
\begin{proof}
Write $Z=[z_0]+2[z_1]+4Z'$ with $Z'\in\mathcal A_2$.
If $a_i=\nu(z_i^\sharp)$, the first evaluation implies $a_0\ge r$.
In the next evaluation the first summand has valuation at least
$2r$ and the last at least two. Thus $1+2a_1\ge q$.
Evaluating once more gives the three lower bounds
$4r,1+4a_1\ge2q-1,2$ on the respective summands. The minimum
is a lower bound even when cancellations occur.
\end{proof}

\subsection{Weighted simultaneous readings}
The unshifted calculation alone cannot pay the flag charge. We track both coordinates through the shifted kernels to determine which part of the preceding gain survives a positive weight.

For an orbit based at $1\le u<2$ put $x=uw$, where the flag
weight is $w\log2$. For rational $x$ take a bracket $T_x$ of
valuation $x$. Then $\nu(\theta_i T_x)=2^ix$. In the integral
basis consisting of the flag and its complement write the
primitive mark as $(1,t)$ up to a local unit. Before shifting
both coordinates down by $x/2$, the inputs are $(T_x V,W)$
with $V,W\in\mathcal A_2$. At each layer of slot $i$ we must
therefore subtract $2^ix/2$ from the pivot. Indeed multiplication
by the common bracket preserves the preceding kernels and
multiplies the output on each such kernel by its evaluation.
This includes the second layer since the first reading there
already vanishes.

For a pattern $ij$ or $ijk$ of orders at consecutive slots
starting at zero, let $S_{ij}$ or $S_{ijk}$ denote the sum of
the shifted pivots in units of slot one. Thus the coefficients
of the pivot sums at slots zero, one and two are $2,1,1/2$.
In the integral these expressions are multiplied by
$du/(2u^2)$ and by $\log2$. The pivot lemma of
\cite[Section 2]{ASH9} permits interleaving and extends
the estimates from rational shifts to real ones by continuity.

\begin{lem}[Weighted pair and triple bounds]\label{d18:weighted}
Suppose $C=\nu(t)\ge c$ and $\nu(\partial t)\ge-D$, for one
of the three rows below. Suppose $0\le 2x\le c$. For the pattern
$22$ in the middle row require also $2x\le1/2$.
For $121$ require $x\le c-1/2$. The entries are lower bounds.
\[
\begin{array}{cc|cccc}
c&D&S_{12}&S_{21}&S_{22}&S_{121}\\\hline
3/4&1&x&x-1&-1&7/8\\
1&1/2&x+1/2&x&2x&3/2\\
1&0&x+1&x+1&1+x&3/2
\end{array}
\]
In the last row, if $\nu(t-t_*)\ge h$ for some $t_*\in\mathbb Z_2$
and $3/2\le h\le2$, then $S_{121}\ge1+h/2$.
\end{lem}
\begin{proof}
Put $d=-\nu(\partial t)$, allowing $-\infty$.
Read first the two layers of a slot $i=0$ or $1$ of order two,
and put $y=2^ix$, $r=\max(-y,d)$. The unshifted first pivot
is $y$ since $y\le c$. In the first kernel the unshifted second
reading is
\[
 \theta\left(\frac{\varphi^i(T_xV)+\langle t\rangle
                      \varphi^i W}{\xi}\right)
       +(\partial t)\theta_i W .
\]
The quotient is divisible in $\mathcal A_2$ by $\varphi^i(T_x)$.
In fact $\langle t\rangle$ is divisible by that bracket, and
after factoring it out the remaining numerator still has zero
evaluation. The two shifted pivots together are consequently
at least $y+\min(y,-d)-y=-r$.
On the kernel of both layers we have
\begin{equation}\label{d18:k}
 \nu(\theta_i W)\ge y+r,\qquad
 \nu(\theta_i V)\ge C+r.
\end{equation}
The first inequality follows by cancellation against the
divisible quotient and integrality of $W$. The second follows
from the first reading. A zero $t$ may be treated directly by
the same inequalities with $V$ in the first kernel.

For $12$ start at slot one. By reduction modulo two, an integral
input with valuation at least $z$ at slot one has valuation
at least $\min(1,z)/2$ at zero. Hence the remaining shifted
first reading in slot-one units is at least
\[
 \min\{2x+\min(1,c+r),\ 2c+\min(1,2x+r)\}-x
       = x+\min(1,c+r).
\]
Here $c\ge2x$ and the truncated function has slope at most one.
Adding the two earlier pivots gives $x+\min(c,1-r)$.
For $21$ start at slot zero and use the forward bound
$\min(1,2z)$ at slot one. The shifted first reading is at least
\[
 \min\{2x+\min(1,2c+2r),\ c+\min(1,2x+2r)\}-x
       =x+\min(1,c+2r).
\]
Since the earlier cost in slot-one units is at least $-2r$,
we get $x+\min(c,1-2r)$. Both bounds imply the table since
$r\le D$.

For $22$ continue in the same order as for $21$.
After imposing the upper first reading the quotient in the
upper second reading has valuation at least $2x$.
The other summand has valuation at least
$\min(1,2x+2r)-d$. After subtracting $x$ the resulting bound
for the complete pattern is
\[
 S_{22}\ge-2r+\min(1,c+2r)+\min(2x,1-r,2x+r).
\]
This concave expression on $[-x,D]$ is bounded below by the
smaller endpoint value. Those values are $c+x$ and
$1-2D+\min(2x,1-D)$, which imply the three claimed bounds.

For $121$ read both middle layers and then the lower first
reading, as for $12$. To estimate the last pivot consider
any input in their joint kernel. Set $n=\nu(\theta_1W)$.
By \eqref{d18:k}, $n\ge2x+r$. The first kernels at zero and
one give
\[
 \nu(\theta_0 V)\ge c-x+\tfrac12\min(1,n),\qquad
 \nu(\theta_1 V)\ge c-2x+n .
\]
Twice the first lower bound is at least $\min(2,c-2x+n)$.
For $n\le1$ this follows by subtraction, and for $n\ge1$
it uses $x\le c-1/2$. Thus Lemma~\ref{d18:digits} gives
\[
 \nu(\theta_2(T_xV))\ge\min(2+4x,2c+2n-1).
\]
Also $\nu(t\theta_2 W)\ge c+\min(1,2n)$.
The sum of the two terms has valuation at least one by the
first-kernel congruence in Lemma~\ref{prior17:pivot}, applied
to the integral inputs $T_x V,W$. Subtracting the common shift
at slot two costs $x$ in slot-one units. This cancels the $x$
in the bound for $12$. In particular
\[
 S_{121}\ge \min(c,1-r)
     +\tfrac12\max\{1,\min(2,2c+2r-1,c+1,c+2r)\}.
\]
Here we used $n\ge r$. If $r\le1-c$ the right side is at
least $c+1/2$. Above $1-c$ the first term decreases with
slope one in absolute value, and the second term increases
with slope at most one. Substitution of $r=D$ on the latter
interval gives the entries in the table.

Finally, suppose $D=0,c=1$ and $t_*$ is as stated. The scalar
$t_*$ gives an element of $W(\mathbb F_2)=\mathbb Z_2$ fixed
by Frobenius. Thus $Z=T_xV+t_* W$ has both first evaluations
of valuation at least $h$. Lemma~\ref{d18:digits} gives
$\nu(\theta_2Z)\ge2$ since $2h-1\ge2$. Replacing $t_*$ by
$t$ at that slot retains at least $h$. The previous $12$
bound was $1+x$, so $S_{121}\ge1+h/2$ as required.
\end{proof}

\subsection{The choice of flags and the two exceptional primes}
The goal is a single estimate for both neighbours of the cube-full entry. The dyadic test uses the shorter flags, while at three the two flag heights require different weights.

Take $G=1$ in Section~\ref{prior17:section} and use $y=A$ for
the powerful predecessor and $y=-A$ for the powerful successor.
Choose
\[
    (L,a,b,w_0,w_1)=(4.999,1.49,3.60,.4005,.2645)
\]
in the order function and the ordinary unit-depth gains.
Write $s=3(g_0+g_1)$ for $k=3$ at these weights. Use the formulas
for $R,\lambda,\Phi,B_2,E_2,D_2,B_3$ of
Section~\ref{prior17:section} with these new parameters.
The patterns in Section~\ref{sec:masses} persist since
\[
 1<L/4<a<b/2<2,\qquad 1<b/3<a<L/3<3,\qquad 4<L<5.
\]
At $p=2,3$ we call the difference
$s v_p(A)-\sum_U H_v(U)$ the loss, at each place $v\mid p$.
Its upper bound may be negative.

At two put $m=v_2(A)$. For $m\le6$ give all twenty-four marks
a short flag. For $m\ge7$ do this only for the eighteen marks
above $T$ close to nine. Choose the unique $\omega^3=1$ with
$U\equiv\omega$ in the residue field. The rational primitive
target $P_\omega$ has height $S_0$. In the integral basis
completed from this target, the coordinate $t$ has valuation
$\nu(U-\omega)$ by the determinant identity of
Section~\ref{prior17:section}. This also equals $\nu(U^3-1)$,
since the three cube roots separate modulo two. The derivative
estimates there apply to this chart because the denominator is a
unit and the coefficients are unramified.

For $m=0$ both signs of $U^3\pm1$ have depth $3/4$.
For $3\le m\le6$ the two depths are one and $(m+2)/4$.
For the eighteen indicated marks at $m\ge7$ the depths are one
and two. When the deeper root has cube $-1$, its rational mark
has coordinate $t_*\in\mathbb Z_2$ in the same basis since the two
marked rows agree projectively in the residue field. When it
has cube one take $t_*=0$. The determinant of the rows at $U$
and the deeper root gives $\nu(t-t_*)$ equal to the larger depth.
In particular the final clause of Lemma~\ref{d18:weighted}
applies for $m\ge4$ on these marks.

The following table gives the parameters in that lemma, the
dyadic weight $w$ and two coefficients for the integral.
In the last row $z=1$ when $m\ge6$.
\[
\begin{array}{c|cc|ccc}
 m&c&D&w&\kappa&z\\\hline
 0&3/4&1&3/16&0&3/4\\
 3&1&1/2&1/(2b)&1/2&1\\
 4,5,6,\ge7&1&0&1/4&1/4&\min(1,(m-2)/4)
\end{array}
\]
Indeed $2uw\le c$ throughout $1\le u<2$, and
$2uw\le1/2$ for the middle row on $u<b/2$.
On $121$ the additional condition is $uw\le c-1/2$,
which follows by using $u<L/4$. For each row put
\begin{equation}\label{d18:boost}
 U_m=zD_2+\frac{24w}{R}\left(
        \tfrac12\log\frac{16a}{Lb}
        +\kappa\log\frac{b}{2a}-S_0\right).
\end{equation}
This is a lower bound for the extra contribution on a full set
of twenty-four marks compared with the zero-weight estimates
of Lemma~\ref{prior17:pivot} with the masses of Section~\ref{sec:masses}. To see this, on the intervals
$[L/4,a)$ and $[b/2,2)$ the patterns $12,21$ gain $x$ each
in slot-one units. On $[a,b/2)$ the pattern $22$ gains at least
$2\kappa x$. On $[1,L/4)$ the pattern $121$ gains $z/2$.
For example, at $m=0$ its previous bound was $1/2$ in these
units, and $7/8-1/2=3/8$. Integrating against $du/(2u^2)$,
dividing by $R$ and charging $w S_0/R$ per mark yields
\eqref{d18:boost}. The scalar contacts in $\Phi$ are unchanged.

Writing $P_m$ for the resulting upper bounds for the loss at two,
we have
\begin{align*}
 P_0&=24\lambda-B_2-E_2-D_2-U_0,\\
 P_3&=3s+12\lambda-B_2-E_2/2-D_2-U_3,\\
 P_m&=ms-B_2-D_2-U_m &&(4\le m\le6),\\
 P_m&=4s-3(B_2+D_2+U_m)/4 &&(m\ge7).
\end{align*}
In the last line the six remaining simple targets use contact
$m-4\ge3$ with the ordinary weights $(m-4)w_i$. They contribute
at least $(m-4)s$. Only eighteen marks carry the new weight.

At three let $n=v_3(A)$ and write $f_i(c)$ for the unit-depth
integral $g_i(c;w_i(c))$ of Section~\ref{prior17:section} with
the following normalized weights. Thus the coefficient at depth
$c$ is $1-1/c$ and the actual weight is $c$ times the displayed
weight divided by $10^5$.
\[
\begin{array}{c|rrrr}
 n&3&4&5&6\\\hline
 c_0=n-3/2&1.5&2.5&3.5&4.5\\
 10^5w_0(c_0)&26777&38818&40626&41333\\
 c_1=n-1/2&2.5&3.5&4.5&5.5\\
 10^5w_1(c_1)&24951&27224&29052&30561
\end{array}
\]
Lemma~\ref{prior17:pivot} and the masses in Section~\ref{sec:masses} give the following upper bounds $Q_n$. At $n=0$, either $6$ marks have $D=1/2$ and $18$ have $D=7/6$ or all $24$ have $D=1$. Both choices have total $24$. The ternary pairs save $B_3$ across those marks. At $n>0$ the $18$ unweighted marks cost $21\lambda$ before the pair gain $3B_3/4$. Each of the three short targets credits $1/2$ in content. The content correction thus contributes $-3/2$ to the loss.
\begin{align*}
 Q_0&=24\lambda-B_3,\\
 Q_n&=21\lambda+ns-3(c_0 f_0(c_0)+c_1 f_1(c_1))-3/2-3B_3/4
       &&(3\le n\le6).
\end{align*}
For $n>6$ freeze the normalized weights at six. Monotonicity in
the second coefficient and $3(f_0(4.5)+f_1(5.5))>s$ give the
same upper bound $Q_6$. Both possibilities for a unit $y$ at three
are included in $Q_0$.

\subsection{The ordinary primes and the large root}
The remaining terms enter the height inequality with opposite effects. Larger numerator orders improve the left side, and separation of the complex roots limits the error on the right.

For $p\ge5$ keep the earlier choices at orders zero and three.
When $v_p(A)=m'\ge4$, on its six simple targets use the normalized
weights $.41046,.28014$ multiplied by $m'$. At these targets the
first coefficient has valuation at least $m'-1$, so its normalized
bound is at least $3/4$. In the notation for the unit-depth gains
let
\[
 e=3\big(g_0(4;.41046)+g_1(4;.28014)\big)-s,
 \qquad
 V(A)=\sum_{\substack{p^{m'}\parallel A\\p\ge5,\ m'\ge4}}m'\log p .
\]
The ordinary primes therefore contribute at least
\[
 s\big(\log A-m\log2-n\log3\big)+eV(A).
\]
Indeed $1-1/m'\ge3/4$ and $I_2(x;1,d)$ is nondecreasing in $d$.
When $p\mid m'$ the stronger bound with $d=1$ is unnecessary.

The infinite-place estimate needs a small refinement. Suppose
$A\ge2^{82}$ and set $r=2000/(64\cdot 2^{82})$.
The Mahler measure bound remains $\log(64A)+r$.
On $|T|=1$ the term $64yT^3$ dominates $(T-1)(T-9)^3$,
whose absolute value is at most $2000$. By Rouch\'e's theorem
exactly three roots of the quartic lie inside, leaving one
outside. For a small root $|T|^3\le r<10^{-18}$, so
\[
 |(T-1)(T-9)^3|
    \le(1+10^{-6})(9+10^{-6})^3<730 .
\]
Hence $|T|^3\le730/(64\cdot2^{82})$ there. At the large
root $|T|^{-1}\le r$ as before. Counting six choices of $U$
per root, the last sum of (\ref{prior17:spec}) with its
prefactor, together with the Mahler error, is bounded by
\[
 r+9\left(\frac{730}{64\cdot2^{82}}\right)^{1/9}+3r^{1/3}
                  < .0214 .
\]
For the last comparison one may replace $r^{1/3}$ by $10^{-6}$
and take ninth powers after transposition.

\begin{proof}[Proof of Theorem~\ref{d18:cut}]
The case $A<2^{82}$ is immediate. Otherwise summing the estimates
and applying \eqref{prior17:spec} by Proposition~\ref{ug:q} gives
\begin{equation}\label{d18:main}
 (s-1)\log A+eV(A)
 \le6\log2+6\log3+24\Phi+.0214+P_m\log2+Q_n\log3 .
\end{equation}
Here are outward bounds for all the constants. The first two
coefficients are bounded from below. All remaining entries are
upper bounds, including the negative numbers.
\[
 s>1.162262,\qquad e>.076278,\qquad\Phi<-.295238 .
\]
\[
\begin{array}{c|rrrrrr}
 m&0&3&4&5&6&\ge7\\\hline
 P_m&-.29637&-.63210&-2.1&-1.55793&-.64686&-1.06628
\end{array}
\qquad
\]
\[
\begin{array}{c|rrrrr}
 n&0&3&4&5&\ge6\\\hline
 Q_n&5.77417&5.72489&5.30299&4.96399&4.68870
\end{array}
\]
The clipped integrals and rational logarithm bounds of
Section~\ref{prior17:section} give these inequalities directly.
The verifier \texttt{degree24.py} uses $2.41509$ in the
upper estimate of $\Phi$ and the same odd series through degree
$83$ for the logarithms. The margins in the affine comparisons
exceed $10^{-20}$, while the sum of the absolute coefficients
is below $10^9$ and the individual logarithm errors are below
$10^{-35}$. No floating point value is used for a decision.

For the first bound discard $eV(A)$ and take the maxima at
$m=n=0$. For the second, if $m\in\{0,3,6\}$ and
$n\in\{0,3\}$, a noncube has at least one positive prime order
outside two and three which is not a multiple of three.
Cube-fullness makes this order at least four. Thus $V(A)\ge4\log5$.
In all other cases it suffices to use $V(A)\ge0$. Substituting
the printed bounds, the largest upper estimates for $\log_2 A$
are strictly below the following entries.
\[
\begin{array}{l|r}
 \text{Condition}&\text{upper bound}\\\hline
 \text{All orders, discarding the correction}&87.351\\
 \text{Noncube, }m\in\{0,3,6\},\ n\in\{0,3\}&82.985\\
 m\notin\{0,3,6\}&82.62\\
 n\notin\{0,3\}&82.76
\end{array}
\]
For the last two rows take respectively $P_m\le-1.06628$
and $Q_n\le5.30299$, retaining the other maximum.
These comparisons prove both assertions.
\end{proof}

\section{Relative first jets and an eighty-one-bit bound}\label{g18:sec}

An alternative way to reach the verified interval is to use a
relative coefficient field. The starting point is the degree
forty-eight argument of justin \cite[Theorem 1 and Sections 3--7]{prior17:justin}.
That paper gives two bounds, with binary constants $88$ and $84$
and respective outward gap exponents $31.702$ and $32.113$.
The twelve target directions over the real quadratic field trace
back to the split coordinates of OpenAI
\cite[Sections 15.2--15.4]{g18:emw}. The quartic is the one in
Hotta's construction \cite[Sections 8--9]{Hotta9}. We retain
justin's cover, the selected embedding, the subtraction of
the different and the isolated estimates. We change the bands and
propagate the two column valuations in both directions after each
vanishing. The resulting bound has binary constant $81$. The
exponent $32.12$ used below is slightly larger than either of
the two earlier exponents. We also retain a gain from divisibility
of the individual orders. The argument requires a separate spectral
input from the one used on the degree twenty-four cover.

\subsection{Normalization over the quadratic field}

The two embeddings of $F$ need different metrics. This is where the independent orders inequality of OpenAI
\cite[Theorem 10.2, Lemma 10.3 and Sections 2 and 10]{ASH9} enters.
We identify the relative pivot maps and
give a stability argument uniform in the gap before using any
arithmetic properties of the marks. We follow the normalization of
\cite[Sections 3--4 and Appendix A]{prior17:justin}.

Put $F=\mathbb Q(\sqrt3)$ and $\zeta_{12}=\exp(\pi\mathrm i/6)$.
Take a finite Galois extension $E$ of $\mathbb Q$ containing
$\zeta_{12}$ and all marked points. Throughout the relative argument $v$ ranges over places of $E$.
Write $\nu(p)=1$ at $v\mid p$ and
$n_v=[E_v:\Q_p]/[E:\Q]$. Thus in the logarithmic units of
\cite[Section~10]{ASH9} the valuation is $(\log p)\nu$
and the weight is $w_v\log p$. Use the squared
norm of Gram matrix
$\left(\begin{smallmatrix}2&\sigma(\sqrt3)\\
 \sigma(\sqrt3)&2\end{smallmatrix}\right)$
at $\sigma:E\hookrightarrow\mathbb C$.
It is positive with determinant one. The height of a row is its
mean log norm minus the finite sum of its minimum valuations
weighted by $n_v\log p$.

Set $o=1$ on $[1,11)$, raised to two on $[12/5,48/5)$, and
zero off the support. With $dR(z)=dz/z^2$, put
\[
 R=\int o\,dR=\frac{215}{176},\qquad
 \lambda=\frac{1}{R}\int_{o=2}dR=\frac{11}{43},\qquad
 L_o=\int o(z)\frac{dz}{z}.
\]
Use the reciprocal intervals $(l,h,i)$ from the three bands
as in Section~\ref{prior17:section}. Write $C$ and $D_+$ for
the first two sums together and the third sum, respectively,
in that section's formula for $2R\Phi$, evaluated on the present
bands. Thus $C$ includes the negative difference kernel and
$D_+$ the positive reflection. For this section put
\begin{align*}
 S&=\frac12\sum_{(l,h,i),(r,t,j)}ij
 \sum_{(p,q)\in\mathcal P}\log p\,
 [\min(h,t/q)-\max(l,r/q)]_+,\\
 \mathcal P&=\{(2,2),(2,4),(2,8),(3,3),(3,9)\},\\
 \Phi&=\frac{C+D_++S}{2R}+\frac{1+2\lambda}{8}\log12 .
\end{align*}
The two interval indices in $S$ are ordered, with repetitions.

Use $W(\mathcal O_{\mathbb C_p^\flat})\otimes_{\mathbb Z}\mathcal O_F$
and the identity embedding of $F$ at $v$. Its evaluations
$\theta_i$ act by $\theta\varphi^i$ on the first factor. Denote
the generator at slot $i$ by $\xi_i$ and the bracket transported
to that slot by $[t]_i$. For $p=2,3$ all slots use one component.
Writing $\nu^{(j)}(X)=\nu(\theta_j X)$ and $r=1/2$ there, the frame rules
give
\begin{equation}\label{g18:rule}
 \nu^{(j)}(\xi_i)=r\min(1,p^{j-i})\quad(i\ne j),\qquad
 \nu^{(j)}([t]_i)=p^{j-i}\nu(t).
\end{equation}
For an integral coordinate $t$, denote by $\partial_Ft$ the
coefficient of $\xi_i$ evaluated at $i$ in the difference
between the algebraic lift and $[t]_i$. We fix compatible brackets.
For a primitive flag in $\mathbb P^1(F)$ use a local unimodular
basis beginning with its row. In this basis a marked row in the
first chart has the form $(1,t)$, up to a unit.

At base frequency $u\in[1,p)$, request $o(p^i u)$ layers at
slot $i$. With weight $w\log p$, the two integral input
coordinates are shifted by brackets of valuations $\pm uw/2$,
so at $i$ the shifts have valuations $\pm p^iuw/2$.
The first reading is evaluation of the marked row on this
column. For a second reading divide the lifted expression by
$\xi_i$ on the first kernel and evaluate. A pivot is the minimum
valuation on the kernel of all previous readings. As in
Section~\ref{prior17:section}, interleavings may be chosen freely
subject to layer order within each slot. Write $V_v(P)$ for the
integral of the pivot sum with factors $p^{-i}$ against $dR(u)$,
in valuation units before the two relative corrections.
The shifts at irrational arguments are interpreted by continuity.

\begin{prop}[Independent orders in the selected frame]\label{g18:input}
Assume the independent orders theorem and the relative change
of coefficients of \cite[Theorem~10.2 and Lemma~10.3]{ASH9}.
With the preceding metric and profile, for $P\in\mathbb P^1(E)
\setminus\mathbb P^1(F)$, take flags $\alpha_v\in\mathbb P^1(F)$
of height $(\log2)/2$ at the places of positive weight. For all
finitely supported nonnegative weights,
\begin{equation}\label{g18:comparison}
 \sum_{p,v\mid p} n_v\log p\,
      (V_v(P)-w_v\log2)\ \le\ R(h(P)+\Phi).
\end{equation}
This applies separately to each mark. The flags and weights may
vary even between places of $E$ above the same place of $F$.
\end{prop}

\subsection{A single embedding and arbitrary flag weights}\label{sec:realtransfer}
The factor two in the flag cost comes from selecting one of two
embeddings. To see which other features depend on this choice,
we give the argument in arbitrary totally real degree. The
coordinate test extends the one in \cite[Lemma~5]{prior17:justin}.
The truncation of negative heights is the relative counterpart of
\cite[Theorem~3.3]{ASH9}. In particular the proof does not require
a separate numerical inequality for unstable configurations.

For this subsection let $F$ be totally real of degree $m$, contained
in a totally imaginary finite Galois extension $E/\Q$. Choose
determinant-one Hermitian metrics compatible with conjugation and
depending only on the restriction of an embedding to $F$. Use
the pivot integral $V_v$ above with just the inclusion $F\subset E$
active, a fixed mark $P$, and any nonzero nonnegative integer step
profile $o$ of compact support in $(0,\infty)$. Orders above two
use successive divisions as in \cite[Section~10.2]{ASH9}.
Write $R=\int o\,dR$, $R_2=\int o^2\,dR$, $L_o=\int o(z)\,dz/z$
and $q_v=w_v\log p$. Retain the constant-mark archimedean
expressions $C,D_+$ of Section~\ref{prior17:section}, summing
over the reciprocal intervals of this profile.
At $v\mid p$ write $e_v,f_v$ for the ramification index and
residue degree of $F_{v|F}/\Q_p$. Define
\begin{align*}
 S_F&=\sum_{p,v\mid p}\frac{n_v\log p}{e_v}
 \sum_{\substack{j\ge1\\ f_v\mid j}}
 \int o(z)o(z/p^j)\,dR(z),\\
 R\Phi_F&=\tfrac12(C+D_++S_F)+
              \frac{R_2}{4m}\log|\operatorname{disc}F|.
\end{align*}
Only finitely many prime powers occur, since the two factors
in the integral must overlap.

\begin{thm}[One embedding with unrestricted weights]\label{g18:transfer}
Use \cite[Theorem~10.2 and Lemma~10.3]{ASH9}. For
$P\in\mathbb P^1(E)\setminus\mathbb P^1(F)$, flags over $F$
and nonnegative $q_v$ of finite support, put
$h_*(\alpha)=\max\{h(\alpha),-L_o/(2m)\}$. Then
\begin{equation}\label{g18:realstep}
 \mathcal V-m\sum_v n_v q_v h_*(\alpha_v)
      \le R\big(h(P)+\Phi_F\big),
 \qquad \mathcal V=\sum_{p,v\mid p} n_v(\log p)V_v(P).
\end{equation}
\end{thm}
\begin{proof}
Put $H=\operatorname{Gal}(E/F)$, $d=|H|$ and $e=md$. At
each $g\in H$ take order $o$ and line $\Lambda_g=g^{-1}P$.
Take zero order off $H$. The stability lines are the conjugates
over $F$, while $g\Lambda_g=P$ at every active slot. The latter
identity gives precisely \cite[(10.6)]{ASH9}. Because the metrics
depend only on the restriction to $F$, reindexing the embeddings
and finite places gives $h(g^{-1}P)=h(P)$ for $g\in H$.

\emph{Stable data.}
Use $a_g=b_g=\mathbf1_H(g)o$ in \cite[(10.3)--(10.5)]{ASH9}.
All complex conjugations fix $F$ pointwise, so the envelope is
admissible. Group all positive intervals at one $g$ into one
class for that $g$, as allowed by \cite[Definition~9.13]{ASH9}.
The ratio of the two profiles is one on each active interval.
Thus clipping has zero cost there. Inactive pieces have zero
envelope. Each $g\in H$ contributes $C$ in the same-automorphism
terms. For each complex conjugation the map $g\mapsto cg$
pairs the $d$ active indices with no fixed index. Each unordered
pair contributes at most $2D_+$, since the kernel on that pair
has coefficient $1/2$ on the whole frequency square, compared
with $1/4$ in \cite[(2.4)]{ASH9}. Averaging preserves the upper
bound $d(C+D_+)$.

Let $C_v^F$ be the local scalar contact in logarithmic units and
$\delta_v$ the order of the different of $F_{v|F}/\Q_p$, also
in logarithmic units. At a slot separation $j$ the components
coincide precisely for $f_v\mid j$. The discounted contact of
slots $i<i+j$ is then $p^{-i-j}(\log p)/e_v$ by
\cite[(6.3), (6.17)]{ASH9}. Changing variables to the higher
frequency $z=p^{i+j}u$ gives $\sum_v n_v C_v^F=S_F$.
By the local norm of the different,
$\sum_v n_v\delta_v=m^{-1}\log|\operatorname{disc}F|$.
As only one embedding is active, \cite[(10.7), Lemma~10.3]{ASH9}
gives the exact local identity
\[
 mG_v^E=(\log p)V_v(P)-C_v^F/2-\delta_vR_2/4 .
\]
Multiply \cite[(10.5)]{ASH9} by $m$. The mark contributes
$m(d/e)Rh(P)$ and the archimedean term at most $(C+D_+)/2$.
This proves \eqref{g18:realstep} with the untruncated flag heights
in the stable case. This calculation of the stable inequality
also permits an $F$-rational mark.

\emph{A test on opposite coordinate lines.}
Use the identity metric, mark $[0:1]$, flags $[1:0]$ and total
flag mass $W=\sum_v n_vq_v=R/m$, concentrated, for instance, at
one place. Both lines have mass $R/m$ and height zero. The
preceding stable calculation applies with the same $\Phi_F$.
Only the second column entry is read. Each earlier zero requires
one factor of its kernel generator. Indeed after factoring out
earlier generators, a new vanishing imposes divisibility by the
current generator since all other evaluated factors are nonzero.
This gives equality in the scalar contact sum by taking the
product of the earlier generators with unit multiplier. The
negative shift at slot $i$ contributes $-p^iuq_v/2$ before
discounting. Thus
\begin{equation}\label{g18:calibration}
 S_F-\frac{R L_o}{2m}=\mathcal V\le R\Phi_F .
\end{equation}

\emph{An overweight flag.}
Return to $P$ outside $\mathbb P^1(F)$. Each of its conjugates
has mass $R/(m[F(P):F])\le R/(2m)$, disjoint from the flags.
If the data are unstable, a flag $\alpha$ therefore has mass
$W_1$ with $D=W_1-W_2>R/m$, writing $W_2$ for all other flag
mass. At a place assigned to $\alpha$ test the second input
coordinate. Its unshifted coefficient has valuation
\[
 c_v=\nu(\det(\alpha,P))-\min_i\nu(\alpha_i)-\min_i\nu(P_i).
\]
It is nonzero as a coefficient, and $c_v\ge0$. Elsewhere choose
a coordinate with unit evaluated coefficient. For each pivot,
multiply that coordinate vector by the product of the generators
of all earlier requests. This kills every earlier layer. The
factors at the present slot cancel on division. All others give
exactly their scalar contacts. This gives upper bounds on the
minima. Since the shifts are at most $-p^iuq_v/2$ at the first
set of places and $p^iuq_v/2$ elsewhere, integration gives
\[
 \mathcal V\le R(h(P)+h(\alpha))+S_F-D L_o/2.
\]
Here we extended the contact sum to all places and used
$\sum_{p,v\mid p}n_v(\log p)c_v\le h(P)+h(\alpha)$,
by the product formula and the determinant inequality in each
determinant-one metric.

The same determinant argument shows that $h(\alpha)+h(\beta)\ge0$
for every other flag $\beta$. In particular
$\sum_v n_vq_vh_*(\alpha_v)\ge D h_*(\alpha)$.
Subtraction of the charges gives
\begin{align*}
 \mathcal V-m\sum_v n_vq_vh_*(\alpha_v)-Rh(P)
 &\le S_F-\frac{RL_o}{2m}
       -(D-R/m)\big(mh_*(\alpha)+L_o/2\big)\\
 &\le R\Phi_F
\end{align*}
by \eqref{g18:calibration}. The test columns above can first
be used at rational shifts in valuation units. The extension
to arbitrary shifts follows by the continuity in the proof of
\cite[Lemma~10.3]{ASH9}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{g18:input}]
Return to $F=\Q(\sqrt3)$, with $m=2$. Both Gram matrices are
positive of determinant one and conjugation compatible.
The charge is $2h_*(\alpha_v)=\log2$ at every positive weight.
The different is $(2\sqrt3)$, giving orders $1,1/2$ in valuation
units at $2,3$, respectively. Since $R_2=R(1+2\lambda)$,
the different contributes $R(1+2\lambda)\log(12)/8$.
Primes $5,7$ are inert and neither square is below $11$.
The only nonzero terms of $S_F$ come from $2,4,8,3,9$, each
with factor $1/2$. In reciprocal frequency $x=1/z$,
the two conditions $l<x<h$ and $r<p^jx<t$ have joint length
$[\min(h,t/p^j)-\max(l,r/p^j)]_+$. Hence $S_F=S$ and
$\Phi_F=\Phi$. This proves \eqref{g18:comparison}.
\end{proof}

\subsection{Matching the relative Witt coefficients}
The comparison uses the actual pivot maps of
\cite[Section~10.2]{ASH9}. To apply it to local changes of
coordinates we verify the transport of the first coefficient.
In this paragraph $\nu(p)=1$ as before. Write $\xi_i^{\rm abs}$
for the absolute generator and $\xi_i$ for its relative analogue.

\begin{lem}[First coefficient in the relative lattice]\label{g18:match}
At an active slot the layer maps in the chart $(1,t)$, $t$
integral, are the following. Take $x=uw_v$ in valuation units,
$X_1,X_2$ integral in the relative frame, $T_x$ a bracket of
valuation $x$ at slot zero, and $T_{-x/2}$ the common shift.
Write $N=T_xX_1+[t]_i X_2$. The first layer is
$\theta_i(T_{-x/2})\theta_iN$. On its kernel the next layer is
\[
 \theta_i(T_{-x/2})
    \left(\theta_i(N/\xi_i)+(\partial_Ft)\theta_iX_2\right).
\]
For compatible choices of brackets and the generators of
\cite[(9.5)]{ASH9}, the coefficient satisfies
\[
 \partial_Ft=\theta_i(\xi_i^{\rm abs}/\xi_i)\partial t,\qquad
 \nu\big(\theta_i(\xi_i^{\rm abs}/\xi_i)\big)
      =\nu(\mathfrak D_{F_{v|F}/\Q_p}).
\]
These identities are used first at rational shifts. Bounds
continuous in $x$ extend to real shifts.
\end{lem}
\begin{proof}
At $v$ choose the primitive flag basis in
$\operatorname{GL}_2(\mathcal O_{F_{v|F}})$ and extend it
independently at the other factors of $\mathcal O_F\otimes\Z_p$.
It is fixed throughout the slots at this place. In the local
map preceding \cite[(10.7)]{ASH9}, the inverse basis matrix
occurs in the coefficient factor. Thus its entries are the
algebraic lifts of their evaluations. After applying the matrix,
division by a coordinate of unit evaluation preserves all kernels
and pivot valuations. Indeed, on a kernel where $j$ layers vanish,
multiplication by any unit of the thickening multiplies layer $j$
by its evaluation. The normalized row is therefore the algebraic
lift of $(1,t)$, even when $t$ is outside the coefficient field.

Transport the bracket by inverse Frobenius on the Witt factor.
Its valuation at $j$ is $p^{j-i}\nu(t)$. On the component
selected at $i$, a uniformizer $\pi$ gives the relative generator
$\pi-[\pi]_i$, extended by one on other components. Equal
components at $j\ne i$ give the smaller of
$\nu(\pi)$ and $p^{j-i}\nu(\pi)$ since these are distinct.
This proves \eqref{g18:rule} at the ramified primes.
The absolute lift maps to the relative lift modulo $\xi_i^2$
after inverting $p$, by uniqueness for simple algebraic roots.
Dividing the difference from the same bracket by $\xi_i$ gives
the claimed multiplier. Its valuation is exactly the generator
calculation \cite[(9.5)]{ASH9}, valid there for any finite
local field. Changing a compatible root system changes a bracket
by a unit of evaluation one. Hence its effect on the logarithmic
coefficient is integral.

Finally choose the two shifted brackets as
$T_{-x/2}(T_x,1)$. Factoring out their common scalar leaves the
numerator $N$ modulo $\xi_i$. Its vanishing gives integral
division by the generator. In the next layer the difference
between the lift and the bracket contributes exactly the second
term displayed above. This calculation takes place on the
common input lattice before restricting to any further kernels.
The freedom of interleaving slots and the continuity assertion
are those of \cite[Lemma~10.3 and its proof]{ASH9}.
\end{proof}

\subsection{Independent orders and instability at a flag}\label{sec:independ}
The proof at one embedding separates the finite contacts from the
lines that enter the archimedean form. This separation also works
when the orders vary independently. The distinction between the
line before evaluation and its image is essential.

Let $E/\Q$ be totally imaginary and Galois of degree $e$, with group
$\mathcal G$. Use conjugation-compatible determinant-one Hermitian
metrics and the associated absolute height $h$. At each finite
place $v\mid p$ let $n_v=[E_v:\Q_p]/e$, choose a flag
$\alpha_v\in\mathbb P^1(E)$ and assign it a weight $q_v\ge0$
in logarithmic units, with finite support. For each $g\in\mathcal G$
let $a_g$ be a nonnegative integer step function of compact support
in $(0,\infty)$. On its positive part choose a step function
$\Lambda_g$ of lines in $\mathbb P^1(E)$. All partitions are finite.
Write $dR(z)=dz/z^2$ and put
\begin{align*}
 R_*&=\frac1e\sum_g\int a_g\,dR>0,&
 B_*&=\frac1e\sum_g\int a_g(z)\,\frac{dz}{z},\\
 H_*&=\frac1e\sum_g\int a_g h(\Lambda_g)\,dR,&
 h_*(L)&=\max\{h(L),-B_*/2\}.
\end{align*}
A line is marked if its order mass
$\mu(L)=e^{-1}\sum_g\int_{\Lambda_g=L} a_g\,dR$ is positive.
Its total mass is $M(L)=\mu(L)+\sum_{\alpha_v=L}n_vq_v$, and the
sum of all masses is $T_*=R_*+\sum_v n_vq_v$.

For clarity we specify the two terms of the comparison in the
normalization of \cite[Definition~10.1]{ASH9}. At $1\le u<p$ a
slot $(g,s)$ has frequency $z=p^su$, $s\in\mathbb Z$, order
$a_g(z)$ and evaluated line $g\Lambda_g(z)$. Use the ring
$W(\mathcal O_{\mathbb C_p^\flat})\otimes_{\mathbb Z}\mathcal O_E$,
a primitive flag basis and input shifts $\pm uq_v/2$. Sum the
successive pivot valuations in logarithmic units with discounts
$p^{-s}$ and integrate against $dR(u)$ to obtain $V_v^E$.
Let $C_v$ be the corresponding scalar contact of
\cite[(6.17)]{ASH9}, counting each unordered pair of distinct slots
with the product of their orders. With $\delta_v$ the logarithmic
valuation of the local different of $E_v/\Q_p$, write
\[
 G_v^E=\frac1e\left(V_v^E-\frac{C_v}{2}
      -\frac{\delta_v}{4}\sum_g\int a_g^2\,dR\right).
\]

Use the envelope and partition of
\cite[Definition~9.13, (10.3)--(10.4)]{ASH9}. Explicitly, let
$\mathcal G^+$ be generated by products of two complex conjugations
and take nonnegative compactly supported real step functions
$b_g\ge a_g$, constant across $\mathcal G^+g$ at each frequency.
Partition into pieces on which all data are constant, including
pieces with zero order and positive envelope. Each unmarked piece
forms its own class. A marked class has a common line $\Lambda$ and
lies in a component with sides $\mathcal G^+g,\mathcal G^+cg$ for a
complex conjugation $c$. Either it uses a single automorphism, or
the order multiplied by the indicator of the class agrees across
each side separately. Distinct classes may share a line.

Denote by $A^{*,b}(a)$ the resulting form. Keep the diagonal
and within-class terms of the archimedean form $A_\Gamma$ of
\cite[Section~8.1]{ASH9}. For two pieces $i,j$ in different
classes, replace the term $-\kappa_{ij}a_i a_j$ of that form by
\[
 \kappa_{ij}\left(a_i a_j+\tfrac12 b_i b_j(r_i-r_j)^2\right),
 \qquad r_i=a_i/b_i\ \ (b_i>0),\qquad r_i=0\ \ (b_i=0).
\]
Here subscripts on orders and envelopes denote their values on
pieces. In particular zero order does not always mean zero cost.

\begin{thm}[Independent profiles]\label{ind:general}
Assume \cite[Theorem~10.2]{ASH9}. If $2M(L)\le T_*$ for each
marked line, then for every envelope and partition just specified,
\begin{equation}\label{ind:result}
 \sum_v n_v\big(G_v^E-q_vh_*(\alpha_v)\big)
       \le H_*+\frac{A^{*,b}(a)}{2e}.
\end{equation}
\end{thm}
\begin{proof}[Proof of Theorem~\ref{ind:general} and Theorem~\ref{fronti}]
If all lines have mass at most $T_*/2$, apply
\cite[Theorem~10.2]{ASH9} and increase the charged heights to $h_*$.
Otherwise the unique line $\alpha$ of excess mass is unmarked.
Write $W_1$ for the flag mass there and $W_2$ for all other flag
mass. Then $\Delta=W_1-W_2>R_*$.

At a place assigned to $\alpha$, test the second input coordinate
in the flag basis. At the slot $(g,s)$ its unshifted coefficient
is, up to a unit, the determinant of primitive representatives
of $\Lambda_g(z)$ and $\alpha$ at $g^{-1}v$, evaluated at $v$
after applying $g$. It is nonzero. At other places choose either
coordinate with unit coefficient, which exists by primitivity.
For each pivot multiply the test vector by the product of the
kernel generators of all earlier requests, one factor per layer.
This meets every earlier condition. Division cancels the factors
at the current slot, while all other factors give the scalar
contacts by \cite[(6.3), (6.17)]{ASH9}. In particular the contacts
at equal shifts of different automorphisms remain in $C_v$.

For a fixed $g,z$, extend the nonnegative determinant valuations
to all finite places and reindex by $g^{-1}v$. Their weighted sum
is at most $h(\Lambda_g(z))+h(\alpha)$ by the product formula and
the determinant inequality at each infinite place. This uses the
original lines for heights and requires no invariance of the
metrics under $g$. The shifts contribute at most
$-\Delta B_*/2$ after summation and normalization, since
$p^{-s}dR(u)=dR(z)$ and $z\,dR(z)=dz/z$. Thus
\begin{align*}
 \sum_v n_vG_v^E&\le H_*+R_*h(\alpha)+\Xi-\Delta B_*/2,\\
 \Xi&=\frac1e\sum_v n_v
 \left(\frac{C_v}{2}-\frac{\delta_v}{4}\sum_g\int a_g^2\,dR\right).
\end{align*}

To bound $\Xi$ keep the field, orders, envelope, pieces and classes
unchanged. Give all marked pieces line $[0:1]$, use identity
metrics and put all flag mass $R_*$ at a single place on $[1:0]$.
The old partition is still admissible, hence the archimedean form
is identical. The two masses are equal and both heights vanish.
Only the second column is read. On that column vanishing forces
the product of the earlier generators to divide the input.
Indeed, after removing the factors at the current slot, all other
generators have nonzero image there. Each further vanishing
therefore imposes one additional kernel factor. Taking the product
itself attains the minimum, giving exactly $C_v$ before shifts.
The second column contributes the negative shift at every request.
The argument with test columns and this equality hold first for
shifts in the value group and then by continuity as in
\cite[Section~10.2]{ASH9}. Applying the stable inequality gives
\[
 \Xi-R_*B_*/2\le A^{*,b}(a)/(2e).
\]
For every other flag $\beta$ the determinant inequality gives
$h(\alpha)+h(\beta)\ge0$. Hence the total flag charge is at least
$\Delta h_*(\alpha)$. Subtracting this charge and using the last
display leaves an excess over the right side of \eqref{ind:result}
of at most $-(\Delta-R_*)(h_*(\alpha)+B_*/2)\le0$.
\end{proof}

For totally real fields the mass condition admits an elementary
test independent of the orders. This gives a setting in which
neither the weights nor the profiles at distinct embeddings need
to be related.

\begin{cor}[Separate profiles at real embeddings]\label{ind:real}
Assume also \cite[Lemma~10.3]{ASH9}. Let $F\subset E$ be totally
real of degree $m$. For each embedding $\sigma:F\hookrightarrow E$
take an independent order profile $a_\sigma$ and evaluated step
mark $P_\sigma(z)\in\mathbb P^1(E)\setminus\mathbb P^1(\sigma F)$
where active. Allow inactive embeddings, with at least one active.
For arbitrary flags over $F$ and weights as above, set
$a_g=a_{g|F}$ and $\Lambda_g=g^{-1}P_{g|F}$. Then
\[
 \sum_v n_v\big(G_v^F-q_vh_*(\alpha_v)\big)
 \le H_*+\frac{1}{2m}\sum_\sigma
 \big(C_{P_\sigma}(a_\sigma)+D_+(a_\sigma)\big).
\]
Here $G_v^F$ is the relative gain of \cite[(10.7)]{ASH9}.
Use the same-embedding form $C_{P_\sigma}$ of \cite[(2.3)]{ASH9},
reversing the constant-mark cross sign between unequal marks.
The reflection term $D_+$ uses the positive sign throughout
\cite[(2.4)]{ASH9}.
\end{cor}
\begin{proof}
At each active $\sigma,z$ the $e/m$ lifts give an orbit over $F$
of size at least two, with equal multiplicities. None of those
lines lies over $F$. Each line thus receives at most half the
order mass and no marked line receives flag mass. All complex
conjugations fix $\sigma F$ pointwise, so $b=a$ is admissible.
Choose one class per line at each separate automorphism.
The same-automorphism contributions give $e/m$ copies of
$C_{P_\sigma}$. For each conjugation the $e/m$ lifts pair off
within this embedding, with each pair costing at most $2D_+$
as in Theorem~\ref{g18:transfer}. Average over conjugations and
divide by $2e$. The equality $G_v^E=G_v^F$ follows from
\cite[Lemma~10.3]{ASH9} since $g\Lambda_g=P_{g|F}$.
\end{proof}

The restriction on marked lines cannot simply be dropped. Take
$E=\Q(i)$, identity metrics, no positive flag weights, the same
line $[0:1]$ and $a_g=\mathbf 1_{[1,2)}$ everywhere. With
$b=a$ and one class per automorphism the right side of
\eqref{ind:result} is at most $(C+D_+)/2$. In reciprocal frequency
the interval is $[1/2,1]$ up to endpoints, so
$C=(\log 2-\Gamma/2)/2<-1/4$ and
$D_+\le 1/16$ by the kernel $1/(4(x+y))$. But the gain is zero
at every place by descent to $\Q$ in \cite[Lemma~10.3]{ASH9}.
There is at most one active rational slot, its primitive reading
has zero pivot and no distinct slots can interact.

\subsection{A fibre with a large ratio}
Only a large ratio between the height and the gap can violate the proposed bound. In this range the roots split into two groups whose archimedean errors can be estimated separately.

Let $A,B$ be relatively prime distinct positive integers and put
$C_0=A-B$, $K'=|C_0|$, $M=\max(A,B)$. No multiplicity restriction
is imposed yet. Assume $M\ge2^{81}K'$. Set
\[
 y=A/C_0,\qquad Y=2^{81}-1,\qquad
 f(U)=C_0(T-1)(T-9)^3+64AT^3,\qquad T=U^{12}.
\]
Then $|y|\ge Y$ and $\log A\ge\log M-1/Y$.
The derivative and square identities of
Section~\ref{prior17:section} apply unchanged to $T$. They
give forty-eight distinct nonzero roots. Since the leading
coefficient is $C_0$ and $\gcd(A,C_0)=1$, the content is
$c_f=\gcd(C_0,64)>0$.

For these roots and the twelfth roots of unity use respectively
the marks and targets
\[
 P_U=[\zeta_{12}-\zeta_{12}^{-1}U:U-1],\qquad
 P_\omega=[\zeta_{12}-\zeta_{12}^{-1}\omega:\omega-1].
\]
The determinant of the change of coordinates is a unit since
$\zeta_{12}-\zeta_{12}^{-1}=\mathrm i$. Conjugation sends the parameter
$U$ to $1/\bar U$ in these coordinates. Thus the targets belong
to $\mathbb P^1(F)$, and the marks do not, as $|U|=1$ would
give $64|y|\le 2000$. The norm squared at an embedding is
the sum of squared moduli of the images of $x+\zeta_{12} z$ and
$x+\zeta_{12}^{-1}z$ on a row $(x,z)$. This gives $1+|\sigma U|^2$
and $2$ on the respective representatives. The target heights
are $(\log2)/2$ because their finite sup norms are one.

Write $G_v(U)=(V_v(P_U)-w_v\log2)/R$, choosing weights separately
for each mark. The sum of the ordinary parameter heights is
$\mathfrak m(f)-\log c_f$ by Gauss's lemma, where
$\mathfrak m$ denotes logarithmic Mahler measure. The archimedean
correction per mark is
$\tfrac12\log(1+\min(|T|,|T|^{-1})^{1/6})$ after averaging
over embeddings and summing the fibre. On $|T|=1$ the term
$64AT^3$ dominates the remaining summand, whose modulus is at
most $2000K'$. By Rouch\'e there are three inner roots in $T$
and one outer. Each inner root satisfies
$|T|^3\le 2000/(64Y)<10^{-18}$. Substituting $|T|<10^{-6}$
gives $|T|^3\le 11.4/Y$ because
$(1+10^{-6})(9+10^{-6})^3<64\cdot11.4$.
The outer root has $|T|^{-1}\le32/Y$ by division by $|T|^4$.
Also $\mathfrak m(f)\le\log(64M)+32/2^{81}$ by the unit-circle
bound. Summing \eqref{g18:comparison} gives
\begin{align}
 \sum_{p,v\mid p} n_v\log p\sum_U G_v(U)+\log c_f
 &\le \log M+6\log2+48\Phi+E_\infty,\label{g18:height}\\
 E_\infty&=18\log(1+(11.4/Y)^{1/18})+
       6(32/Y)^{1/6}+32/2^{81}.\notag
\end{align}
Retaining the logarithm on the inner roots matters near the
final integer cutoff.

\subsection{Interpolation of simultaneous kernels}

The dyadic gain used below comes from a finite recursion. Even
when the absolute contacts are known, the column valuations
after a vanishing can carry more information than the separate
lower bounds for the two coordinates. The following construction
propagates that information and gives a lower bound for a
prescribed order of readings. It works with arbitrary finite
lists of first and second layers in a single component with
\eqref{g18:rule}, allowing any positive $r$ for which that rule holds.

\begin{lem}[Propagation between arbitrary slots]\label{g18:prop}
Suppose $X$ is an integral input with $\nu^{(i)}(X)\ge x_i\ge0$ on
a finite set of slots. Put $a_{ih}=p^{i-h}$,
$b_{ih}=r\min(1,a_{ih})$ and define recursively
\[
 P_j(x)=\max\left(\{x_j\}\cup
 \left\{\min(a_{jh}x_h,b_{jh}+P_j(z^{(h)})):
                  h\ne j,\ x_h>0\right\}\right),
\]
where $z^{(h)}_h=z^{(h)}_j=0$ and
$z^{(h)}_i=[\min(x_i,a_{ih}x_h)-b_{ih}]_+$ at every other
index. Then $\nu^{(j)}(X)\ge P_j(x)$.
\end{lem}
\begin{proof}
The number of positive off-target bounds decreases at each call.
If there are none, the assertion is the given bound. Otherwise
subtract $[\theta_h X]_h$ and divide by $\xi_h$, obtaining an
integral input $Z$. At the other slots its valuations are at
least $z^{(h)}_i$ by \eqref{g18:rule}. Induction gives
$\nu^{(j)}(Z)\ge P_j(z^{(h)})$. Substitute in
$X=[\theta_h X]_h+\xi_h Z$ and take the largest of the resulting
lower bounds and the original bound.
\end{proof}

For zero weight write the two column entries as $X_1,X_2$.
Assume the flag coordinate satisfies $\nu(t)=c$ exactly with
$c\ge0$, and $e=(-\nu(\partial_Ft))_+\le D$. We set $e=0$
when the coefficient vanishes. A word of orders $j_i=1,2$
is read according to a sequence in which $i$ occurs $j_i$ times.
Its first occurrence requests layer one.

\begin{lem}[A certificate for a fixed reading sequence]\label{g18:word}
Suppose $0\le a\le e\le b\le D$. The following rule returns a
lower bound for the saving over the isolated sum
$-D\sum_{j_i=2}p^{-i}$.
At each request let $s_i$ be the number of preceding occurrences
of $i$. Start two arrays with
\[
 (x_i,y_i)=
 \begin{cases}
 (0,0)&s_i=0,\\
 (c,0)&s_i=1,\\
 (c+a,a)&s_i=2 .
 \end{cases}
\]
Replace the arrays simultaneously by $(P_i(x),P_i(y))_i$, then
at every $s_i>0$ replace the pair simultaneously by
\[
             (\max(x_i,c+y_i),\ \max(y_i,x_i-c)).
\]
Repeat this pair of operations any finite number of times.
For a first request at $i$ add $p^{-i}\min(x_i,c+y_i)$.
For a second request form
\[
 z_h=\begin{cases}
 [y_h+\min(1,p^{h-i})(c-r)]_+&s_h>0,\ h\ne i,\\
 0&\text{otherwise},
 \end{cases}
\]
and add $p^{-i}\big(D-b+\min(P_i(z)+a,y_i)\big)$.
The sum over requests is a certified saving.
\end{lem}
\begin{proof}
A vanished first layer imposes
$\nu^{(i)}(X_1)=c+\nu^{(i)}(X_2)$, including simultaneous zeros. In its
kernel $Z=(X_1+[t]_iX_2)/\xi_i$ is integral and the next
reading equals $\theta_i Z+(\partial_Ft)\theta_i X_2$.
If this also vanishes, integrality forces $\nu^{(i)}(X_2)\ge e$.
This proves the initial bounds. Lemma~\ref{g18:prop} and the
equality after the first vanishing justify every replacement.

For a first request the valuation bound follows by addition.
For a second request, at another slot $h$ with first reading zero,
\[
 \theta_h(\xi_i)\theta_h Z=
                  (\theta_h[t]_i-t)\theta_h X_2 .
\]
Thus $\nu^{(h)}(Z)\ge z_h$ and the second pivot is at least
$\min(P_i(z),y_i-e)$. Relative to $-D$ the saving is at least
$D-e+\min(P_i(z)+e,y_i)$, which dominates the stated expression.
Each lower bound applies on the kernel of the entire preceding
sequence, so there is no double counting.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small\sffamily,
   head/.style={anchor=west,font=\sffamily\footnotesize\bfseries,text=black!65},
   e/.style={circle,inner sep=0pt,minimum size=5.7mm,fill=citeblue!8,draw=citeblue!65,text=citeblue},
   d/.style={e,fill=urlgreen!8,draw=urlgreen!75,text=urlgreen},
   link/.style={-{Stealth[length=1.55mm]},line width=.65pt,draw=black!55,shorten <=1pt,shorten >=1pt}]
\node[head] at (0,0){SLOTS OF THE WORD $1122$};
\node[head] at (6.6,0){PIVOTS IN THE COMMON KERNEL};
\draw[black!20] (0,-.29)--(5.85,-.29) (6.6,-.29)--(15,-.29);
\foreach \i in {0,1,2,3}{
 \pgfmathsetmacro{\xx}{2+.98*\i}
 \node at (\xx,-.66) {$2^{\i}u$};
 \node[e] at (\xx,-1.36) {\i};
 \ifnum\i>1 \node[d] at (\xx,-2.31) {\i};\fi
}
\node[anchor=west] at (0,-1.36){Layer 1};
\node[anchor=west] at (0,-2.31){Layer 2};
\draw[black!20] (6.24,-.25)--(6.24,-2.88);
\foreach \i/\s/\y/\sty in {1/3/1.36/e,2/2/1.36/e,3/2/2.31/d,4/1/1.36/e,5/0/1.36/e,6/3/2.31/d}{
 \node[font=\sffamily\scriptsize,text=black!62] at (5.68+\i*1.45,-.66){Step \i};
 \node[\sty] (a\i) at (5.68+\i*1.45,-\y) {\s};
}
\foreach \i/\j in {1/2,2/3,3/4,4/5,5/6}\draw[link](a\i)--(a\j);
\draw[black!20] (0,-2.93)--(15,-2.93);
\node[anchor=west] at (0,-3.3){The second reading at slot $3$ uses the kernels at slots $0$, $1$ and $2$.};
\end{tikzpicture}

\end{center}

For the numerical certificate take $p=2$, $r=1/2$, three
replacement rounds and eight bins
$[kD/8,(k+1)D/8]$, $0\le k<8$. A bin of width zero is allowed.
For each word use the minimum over the eight returned sums.
When $c>0$ take the sequences $322103,322110,22110$ for
$1122,1221,122$ respectively. For $c=0$ take
$223301,112203,11220$. The word masses after division by $R$ are
$88/645,56/645,8/43$, by splitting $1\le u<2$ at $6/5,11/8$.
Write $L_2(c,D)$ for $\lambda D$ minus the sum of the three
savings multiplied by these masses. Each zero-weight mark then
contributes at least $-L_2(c,D)$. The table gives all inputs
and outputs needed here. The middle columns are in units of $1/128$.
\[
\begin{array}{cc|rrr|r}
 c&D&1122&1221&122&L_2(c,D)\\\hline
3/8&3/2&88&102&80&539/5160\\
3/8&1&88&102&80&-121/5160\\
7/16&3/2&88&103&80&357/3440\\
1/2&1&88&104&80&-16/645\\
5/8&1/2&90&96&78&-63/430\\
3/4&0&80&76&56&-563/2580\\
7/8&0&80&78&60&-1163/5160\\
1&0&80&80&64&-10/43\\
5/16&2&81&101&80&1241/5160\\
1/4&2&76&100&80&53/215\\
3/16&2&69&97&80&1321/5160\\
1/8&2&62&94&80&137/516\\
1/16&2&54&87&80&959/3440\\
0&3/2&63&96&80&93/688\\
0&7/6&49&96&80&223/3440
\end{array}
\]
For instance, at $c=3/8$, $D=1$, word $1122$ and $a=b=1$,
the unweighted savings in reading order are
$0,3/16,1/16,11/32,21/64,1$. Multiplying by the respective
slot weights gives $11/16$. The bin test also covers all
intermediate values of $e$. If the only available upper bound
on $e$ is $D+\delta$ with $\delta\ge0$, use the same table
and allow loss $\lambda\delta$ in addition. Indeed for $e>D$
the input inequalities hold at $a=D$, and each second reading
can lose at most $\delta$ more than its bound at $e=D$.
The last bin's bound at $e=D$ is valid here, with $a=7D/8$.

\subsection{Ternary readings and positive shifts}

At $3$ it suffices to use lower bounds on the coordinate depth.
We give the calculation because the rule with the exact $c$ in
Lemma~\ref{g18:word} cannot be used with an arbitrary lower bound
in the reverse inequality. Let $D\ge1/2$ bound $e$ from above.
The four words $122,121,12,22$ have normalized masses
$11/215,21/215,212/645,44/645$ respectively. These follow by
cutting $[1,3)$ at $16/15,11/9,12/5$.
Put $f(t)=\min(t,1/2+(t-1/2)/3,2/3)$.
Valid savings in that order are
\[
 \min(4D/9,1/9+f(D)/3),\quad
 \min(D/3,2/9),\quad 1/6,\quad1/3 .
\]
Indeed, read the first double slot $h$ twice, giving column
depths at least $e$ there. On a subsequent slot $h+1$ each depth
is at least $\min(1/2,3e)$ by \eqref{g18:rule}. This is a lower
bound on the first pivot, and the second, when present, saves
at least $\min(1/2,e)$ over $-e$. At slot zero when $h=1$
the first pivot is at least $\min(1/2,e)/3$. In the word $122$
read slot two twice before zero. Then both columns have depths
at least $e$ at slots one and two, giving $f(e)/3$ at zero
by Lemma~\ref{g18:prop} with $h=1$ and then $h=2$.
Add $(D-e)\sum_{j_i=2}3^{-i}$ and the indicated gains with
slot weights. The resulting functions are concave in $e$.
The smaller of the two values at $0,D$ gives each stated bound.
This is the ternary case of the procedure in
\cite[Lemmas 7--8]{prior17:justin}.
Let $L_3(D)$ be $\lambda D$ minus their mass-weighted sum.
The loss with exceptional excess $\delta$ is at most
$L_3(D)+\lambda\delta$ as before. The arithmetic gives
\[
\begin{array}{c|rrrrrrr}
 D&1/2&4/3&9/8&2&5/3&17/12&61/36\\\hline
 L_3(D)&44/1935&29/129&59/344&17/43&40/129&127/516&491/1548 .
\end{array}
\]

For positive weights use the isolated minima $I_1,I_2$ defined
in Section~\ref{prior17:section}. In the present frame the same
formulas follow by pivoting on the entry of smaller evaluation
valuation $a=\min(x/2,\nu(t)-x/2)$ at shift $x=zw$.
The ratio of the two leading brackets in that order is integral,
so eliminating the second entry gives, on the first kernel,
one generator from the pivot times $\xi_i$ and the other from
the eliminated column. Their second readings have valuations
$a$ and $\nu(\partial_Ft)-a$. Thus the two-layer sum is bounded
below by $\min(2a,\nu(\partial_Ft))$. Define
\[
 s_d=\frac{12}{R}\left(\int I_{o(z)}(z/6;1,d)\,dR(z)
                            -\frac{\log2}{6}\right),\qquad s=s_{2/3},
\]
where the integral is over the support. For twelve marks with
contact $c$ and coefficient valuation at least $cd$, weight
$c/6$ gives total at least $cs_d$. Reducing the coefficient
bound by $b\ge0$ costs at most $\lambda b$ per mark, since
only the double layer is affected.

We will use the following extra amounts on twelve marks at
a ramified prime, as in \cite[Lemma 6]{prior17:justin}.
Suppose $c=\nu(t)\ge1$, $\nu(\partial_Ft)\ge c-1/2$.
Use the first two slots, the lower of order one and the upper
at $z\in[2,4)$ for $p=2$ or $[3,6)$ for $p=3$. Set $x=cz/6$.
The lower kernel forces depth at least $c-x/p$ on the first
unshifted input. Its depth at the upper slot is at least $1/2$
since $p(c-x/p)\ge1/2$. The first pivot improves by at least
$\min(1/2,c-x)$ over $x/2$. If this is the only upper layer,
then $z<12/5$, so $c-x\ge1/2$.
If the upper slot is double, vanishing there forces the second
input to depth at least $[1/2-c+x]_+$. After eliminating using
the first column, the quotient term has valuation at least $x/2$
and the coefficient term has valuation at least
$c-1/2-x/2+[1/2-c+x]_+\ge x/2$.
The joint upper contribution is therefore at least
$x+\min(1/2,c-x)=I_2(x;c,c-1/2)+1/2$.
The second slot at $3$ is always double on the stated range.
Integration gives additional amounts
\[
 J_2=6(1/2-1/4)/R,\qquad J_3=6(1/3-1/6)/R.
\]
All other readings keep their isolated estimates. In particular,
when $c\ge2$ the twelve-mark contribution is at least
$cs_{3/4}+J_p$, by monotonicity of $I_2$ in the coefficient.

\subsection{The arithmetic estimates at the two bad primes}
To apply the kernel estimates we must recover both the depth of a nearby target and a lower bound for the first coefficient. At two and three these numbers depend on which entry carries the prime.

Use $m=v_p(A)$, $n=v_p(B)$ and $\ell=v_p(K')$, of which at most
one is positive. Define the nonnegative weight
\[
 W_p=\begin{cases}
 16(3-m)_+&m>0,\\
 24(2-n)_+&n>0,\\
 \eta_p\big((12-\ell)_++(36-\ell)_+\big)&\ell>0,\\
 0&\text{otherwise},
 \end{cases}
\qquad
 \eta_p=\begin{cases}
 0&p\ge5,\ p\mid\ell,\\
 1&\text{otherwise}.
 \end{cases}
\]
The last choice removes the loss at a tame pole detected by the
first jet. We first control the bad primes, where no such removal
is assumed. The valuations of the quartic and the
coefficient estimates are adapted from
\cite[Sections 8--9]{Hotta9} and \cite[Section 5]{prior17:justin}.
The change in the dyadic losses below depends on the exact
contacts and the preceding kernel calculation.

\begin{prop}[Two local deficits]\label{g18:bad}
With the relative coefficients of Lemma~\ref{g18:match} one can
choose weights so that
\[
 sm-\sum_U G_v(U)-\nu(c_f)-\lambda W_p
   \le \begin{cases}-1.1255&p=2,\\8.4665&p=3.\end{cases}
\]
\end{prop}
\begin{proof}
We first detail passage between the two coefficient systems.
Write $\partial$ for the absolute coefficient and
$\mathcal L(x)=\partial x/x$ as in Section~\ref{prior17:section}.
In a local field of absolute ramification index $e_0$,
\begin{equation}\label{g18:ram}
 \nu(\mathcal L(x))\ge-1-v_p(e_0),\qquad x\ne0.
\end{equation}
Indeed, for a uniformizer $\pi$ with Eisenstein equation
$P(\pi)=0$ over the unramified subfield, nonzero summands in
$P'(\pi)$ have distinct fractional parts of valuations. The
term of highest degree bounds $\nu(P'(\pi))$ above by
$v_p(e_0)+1-1/e_0$. Differentiating the equation modulo integral
errors gives $\nu(\partial\pi)\ge-\nu(P'(\pi))$.
The expansion of a unit in powers of $\pi$ gives the same lower
bound for its derivative. Separating off powers of $\pi$ now
gives \eqref{g18:ram}.

The relative coefficient multiplies the absolute one by the
evaluated quotient of kernel generators, of valuation
$\delta_2=1,\delta_3=1/2,\delta_p=0$ otherwise
\cite[Section 10.2, proof of Lemma 10.3]{ASH9}.
The basis $1,\zeta_{12}$ over $F$ has discriminant $-1$, so the
coordinate matrix is unramified over the local coefficient field.
The same holds for the roots of unity used as targets. A unit
denominator and integral chart coefficients unramified over $F_v$
preserve all nonpositive bounds on the relative coefficient.
Indeed integral unramified elements have integral coefficient
by the simple-root equation, and differentiation of a quotient
by a unit preserves the bound. Thus for $U_*$ the integral
choice of $U$ or $1/U$ it suffices to take
\[
                 D=[-\nu(\partial U_*)-\delta_p]_+ .
\]
For a coordinate unramified over $F_v$ of valuation $c>0$ at a
ramified prime, the lower bound $c-1/2$ holds on its relative
coefficient. Factor the coordinate into an integral power of
a uniformizer of $F_v$ and an unramified unit. The uniformizer
has an integral lift in the coefficient factor, so its relative
coefficient is integral. Division by it loses at most $1/2$
in the logarithmic coefficient. This proves the claim.

\smallskip\noindent\emph{The dyadic place.}
Set $V=T-1$, $t_0=\nu V$. For $\ell=0$ all $T$ are units by
reduction, and $m$ or $n$ is positive. If $m\le6$, then
$t_0=\nu(V-8)=(6+m)/4$, as unequal valuations with smaller
value three would give $\nu V+3\nu(V-8)>12$.
For $1\le\ell<6$ divide the quartic by $C_0$ and use the same
argument with $-\ell$ in place of $m$.

In the residue class of $U$ there are four twelfth roots of
unity, at pairwise distances of valuations $1/2$ or $1$.
A nearest one gives contact $c$ equal to the valuation of the
difference since the coordinate determinant is a unit. The sum of
the four depths is $t_0$. If $c\le1/2$ all depths equal $c$.
For $1/2<c\le1$ there are two depths $c$ and two depths $1/2$.
A larger $c$ would give $t_0>3$. Thus for the range $t_0\le3$
\[
 c=\begin{cases}t_0/4&t_0\le2,\\ (t_0-1)/2&2\le t_0\le3.\end{cases}
\]
A complementary local row gives a unit denominator in the chart.

For $1\le m\le6$, logarithmically differentiate
$y=-V^4(1-8/V)^3/(64(1+V)^3)$. The multiplier of
$\mathcal L(V)$ is
\[
 \frac{V^2+20V-8}{V(1-8/V)(1+V)} .
\]
The other terms have valuations at least $-1$ by the integral
rules in Section~\ref{prior17:section}. The numerator has
valuation three, giving $\nu\mathcal L(V)\ge t_0-4$.
For $m=1,2$, passage to $T=1+V$, division by $12$ for
$U$ and addition of $\delta_2$ give $D=3/2,1$, respectively.
For $3\le m\le6$ choose the sign of $U^6$ with
$Z=\pm U^6-1$ of depth $t_0-1>1$. Indeed the two factors of
$T-1$ differ by two, so the smaller depth is one.
In $V=2Z(1+Z/2)$ the logarithmic multiplier
$2(1+Z)/(2+Z)$ is a unit. The remaining terms have valuation
at least $-1$, so $\nu\mathcal L(Z)\ge t_0-4$.
The derivative of $1+Z$ is therefore bounded below by
$\min(0,2t_0-5)$. Passing to $U$ costs one, restored by
$\delta_2$. We take $D=[5-2t_0]_+$.

For $m\ge7$ one $T$ has $\nu V=m-3$ and is rational locally.
Indeed substituting $V=2^{m-3}u$ into $V(V-8)^3+64y(1+V)^3=0$
and dividing by $2^{m+6}$ leaves a simple unit root modulo two.
The other roots have $\nu V=3$, $\nu(T-9)=1+m/3>3$, by
the valuation identity and uniqueness of that simple root.
At them put $Z'=T-9$. The expression
$y=-(8+Z')Z'^3/(64(9+Z')^3)$ has multiplier
$3+Z'/(8+Z')-3Z'/(9+Z')$ of valuation zero.
After factoring out eight from $8+Z'$ all other logarithmic
terms have valuation at least $-1$. Thus
$\nu\mathcal L(Z'),\nu\mathcal L(V)\ge-1$. The signed sixth
power argument just used gives $D=0$, and the contact formula
gives $c=1$. At the simple root the substitution
$U=1+2^{m-5}u$ followed by division of $U^{12}-T$ by
$2^{m-3}$ gives a simple linear reduction. The terms of degree
two and higher vanish in the reduction, using
$v_2\binom{12}{2}=1$ and $m-5\ge2$.
All twelve roots are obtained by multiplying a rational local
root by twelfth roots of unity. The flag coordinates are
unramified over $F_v$ with contact $m-5$, so their contribution
is at least $(m-5)s_{3/4}+J_2$.

When $n\ge1$, $t_0=3/2$. To allow $n=1$ as well as powerful
$B$, use $Z_0=V^2/8+5V/2-1$ so $Z_0^2=(1-y)T^3$.
Its depth is $n/2$. The integral sum defining $Z_0$ and the
logarithmic derivative of its square give multiplier
$V^2/4+5V/2-3Z_0V/(2T)$ on $\mathcal L(V)$.
The three valuations are $1,1/2,1/2+n/2$.
The other terms have valuation at least $\min(-1,n/2-2)$
by the product rule and the factor $Z_0/2$ on the logarithmic
side. Hence $\nu(\partial V)\ge\min(0,n/2-1)$. Division by
$12$ and transfer give $D=3/2$ for $n=1$ and $D=1$ otherwise.

At a pole with $1\le\ell<6$ the multiplier displayed for
$\mathcal L(V)$ has valuation $t_0$, since $2t_0<3$.
Consequently $\nu(\partial V)\ge-1$ and $D=2$ suffices.
At $\ell=6$ the reduced polynomial $T^4+T^3+1$ is separable
and again $D=2$ suffices. When $\ell>6$ the valuations of $T$
are $6-\ell$ once and $(\ell-6)/3$ three times. Indeed there
can be no unit root and the two valuations follow by dominance,
with multiplicities fixed by the unit product. The multiplier
$T/(T-1)+3T/(T-9)-3$ is a unit, as seen directly at a small
root and after factoring $T$ out of both differences at a large
root. Thus $\nu\mathcal L(T)\ge-1$ and for $j=12,36$ on the
respective groups of $j$ roots we can take
\[
 D=[2-(\ell-6)/j]_+\le
 \begin{cases}3/2+(12-\ell)_+/12&j=12,\\
 7/6+(36-\ell)_+/36&j=36.\end{cases}
\]
This includes $\ell=6$. Here choose a weight-zero chart of
exact contact zero. The reductions of the three distinct
twelfth-root residue directions remain distinct by the unit
determinant. Choose a flag direction different from that of
the marked point and a complementary row avoiding both.

For explicit verification the resulting upper bounds on the
deficit after subtracting $\lambda W_2$ are given below with
$L=L_2$. For $m\le6$ write $(c_m,D_m)$ for the pairs just proved,
and for $m\ge7$ use $s_{3/4}\ge s$. The content subtracts
$\min(6,\ell)$.
\[
\begin{array}{c|l|r}
 &\text{bound}&\text{upper value}\\\hline
 n=1&48L(3/8,3/2)-24\lambda&-1.1255\\
 n\ge2&48L(3/8,1)&-1.1255\\
 1\le m\le6&ms+48L(c_m,D_m)-16\lambda(3-m)_+&-1.8382\\
 m\ge7&7s-2s_{3/4}+36L(1,0)-J_2&-2.9425\\
 1\le\ell\le5&48L((6-\ell)/16,2)-\ell-\lambda W_2&-1.2232\\
 \ell\ge6&12L(0,3/2)+36L(0,7/6)-6&-2.0441
\end{array}
\]

\smallskip\noindent\emph{The ternary place.}
At zero weight take any integral chart, using a unit coordinate
for the denominator. Write $y=(1-T)(1-9/T)^3/64$.
For $m>0$ there is a rational local simple root near one with
$\nu(T-1)=m$ by Hensel's lemma. The other three satisfy
$T=9(1+Z)$, $\nu Z=m/3$, by the equation. Indeed a valuation
strictly between zero and two would give residue $y=1$, and a
valuation greater than two would give a pole. At these roots
the logarithmic multiplier of $Z$ is
$3-3Z/(1+Z)-9Z/(1-9(1+Z))$, of valuation one.
It follows that $\nu\mathcal L(Z)\ge-2$ and
$\nu\mathcal L(T)\ge\min(-1,m/3-2)$.
Adding $\nu U=1/6$, subtracting one for division by $12$ and
adding $\delta_3$ gives $D=2,5/3,4/3$ for $m=1,2,\ge3$.
The simple unit root permits $D=1/2$ for $m=1$. For $m\ge2$
substituting $U=1+3^{m-1}u$ and dividing $U^{12}-T$ by
$3^m$ gives a linear reduction with unit slope. At $m=2$ use
$3\mid\binom{12}{2}$ for the quadratic term.
Thus all twelve coordinates are unramified over $F_v$ with
contact $m-1$. They contribute at least $s_{1/2}+J_3$ for $m=2$
and $(m-1)s_{3/4}+J_3$ for $m\ge3$.

If $m=n=\ell=0$, then $y\equiv-1\bmod 3$.
The unique simple unit root reducing to $-1$ permits $D=1/2$.
The others have $T=9W$ with $W,W-1$ units. The multiplier of
$\mathcal L(W)$ is $3/(W-1)-9W/(1-9W)$ of valuation one.
As $y$ is a rational unit, $\nu\mathcal L(W)\ge-1$, giving
$D=4/3$ on these roots.

For $n\ge1$ all $T$ reduce to zero by the square identity
\[
 1-y=(T^2+18T-27)^2/(64T^3).
\]
Set $t_1=\nu T$. For $t_1<3/2$ we get $n=t_1$, and for
$t_1>3/2$ we get $n=6-3t_1$. At equality $n\ge3/2$.
If $n\ge2$ then $t_1=3/2$ throughout. The local field of $T$
has even ramification index at most four and is tame. Adjoining
$\sqrt{27}$ does not change the index since the valuation of
$27$ in the integer normalization is even and a square root of a
unit is unramified at three. Apply the tame unit bound of
Section~\ref{prior17:section} to $T/\sqrt{27}$, whose absolute
coefficient has valuation at least $-3/4$. Since
$2\mathcal L(\sqrt{27})=3\mathcal L(3)$ modulo integral terms,
we obtain $\nu\mathcal L(T)\ge-3/4$.
Now $\nu U=1/8$ gives $D=9/8$.

If $n=1$ the valuations are $1$ once and $5/3$ three times
by the preceding alternatives and their sum six. At the first
use $64(1-y)=T(1+18/T-27/T^2)^2$, with both corrections
of positive valuation. The unit logarithmic multiplier gives
$\nu\mathcal L(T)\ge-1$. At the others factor out $-27$
and put $u=T^2/27$, $v'=2T/3$, of valuations $1/3,2/3$.
The multiplier $-3-2(2u+v')/(1-u-v')$ has valuation $1/3$,
so $\nu\mathcal L(T)\ge-4/3$. Passing to $U$ and the relative
frame gives $D=17/12,61/36$.

Finally at a pole, the reciprocal equation for $1/y$ has a
simple zero at $1/T=0$, giving one rational local root of
valuation $-\ell$. The other three roots have valuation
$2+\ell/3$ by the defining equation and degree at most three.
By \eqref{g18:ram} their logarithmic bounds are respectively
$-1,-2$. Thus the relative values of $D$ are bounded by
\[
 [3/2-\ell/12]_+\le1/2+(12-\ell)_+/12,\qquad
 [5/2-(2+\ell/3)/12]_+\le4/3+(36-\ell)_+/36 .
\]
Use the excess-loss rule. Writing $L=L_3$, the bounds on
the deficit with $\lambda W_3$ already subtracted are
\[
\begin{array}{c|l|r}
 &\text{bound}&\text{upper value}\\\hline
 m=n=\ell=0\text{ or }\ell>0&12L(1/2)+36L(4/3)&8.3659\\
 n\ge2&48L(9/8)&8.2326\\
 m\ge3&3s-2s_{3/4}+36L(4/3)-J_3&8.4665\\
 m=1&s+12L(1/2)+36L(2)-32\lambda&7.6858\\
 m=2&2s-s_{1/2}+36L(5/3)-J_3-16\lambda&7.8957\\
 n=1&12L(17/12)+36L(61/36)-24\lambda&8.2326 .
\end{array}
\]
The rational verification below supplies the rounded entries in
both tables. This proves the proposition.
\end{proof}

\subsection{The signed gap and the unit classification}
Passing from arbitrary endpoints to coprime ones can introduce small orders. The weight below accounts for those orders, while the first-coefficient gain offsets part of the cost.

For arbitrary reduced endpoints $A,B$ as above define
\[
 \mathcal W=\sum_p W_p\log p,\qquad
 \mathcal E=\sum_{\substack{p^m\parallel A\\p\ge5,\ m\ge3}}
       m\big(s_{1-\rho_p(A)/m}-s\big)\log p.
\]
Here $\rho_p(A)=0$ if $p\mid v_p(A)$ and $\rho_p(A)=1$
otherwise. Each summand of $\mathcal E$ is nonnegative.

\begin{thm}[A relative gap estimate]\label{g18:main}
Use \cite[Theorem~10.2 and Lemma~10.3]{ASH9}. Let $A_0,B_0$ be distinct
positive integers. Write $g=\gcd(A_0,B_0)$, $A=A_0/g$,
$B=B_0/g$, $K=|A_0-B_0|$ and $X=\max(A_0,B_0)$. Then
\begin{equation}\label{g18:general}
 X<2^{81}\max\left\{K,\,
        g\exp\left(\frac{\lambda\mathcal W-\mathcal E}{s-1}\right)
       \right\}.
\end{equation}
In particular, for $A_0$ cube-full and $B_0$ powerful,
\[
                         X<2^{81} K^{32.12}.
\]
For coprime such endpoints, $X<2^{81} K$ holds whenever
$\lambda\mathcal W-\mathcal E\le(s-1)\log K$. This includes
gaps all of whose prime orders $\ell>0$ satisfy either
$\ell\ge15$ or $p\ge5$ and $p\mid\ell$.
\end{thm}

\begin{proof}
It suffices to treat $M\ge2^{81}K'$. At $p\ge5$, the quartic
identity and derivative in Section~\ref{prior17:section}
give the same branch values for the present map. The twelfth
power is tame. Over zero there are twelve simple and twelve
triple centres, over one there are twenty-four double centres,
and over infinity two centres of indices $12,36$.
All local factors have unramified unit leading term at the
corresponding centre since $2,3$ are the only primes dividing
the indices, the fixed nonzero branch differences or the
discriminant $432$ of $T^2+18T-27$. At an unbranched residue,
the roots are unramified by Hensel's lemma.

For a parameter of depth $a>0$ at a centre of index $d$ the
$d$ roots have depth $a/d$ in the local coordinate, as in
Section~\ref{prior17:section}. Apply the logarithmic rule in Section~\ref{sec:tame} to this coordinate.
At zero weight, even without the divisibility test, the total
loss there is at most $\lambda(d-a)_+$. If the parameter is
$1/y$ and $p\mid\ell$, that proof instead gives integral
coefficients, eliminating this loss. For $n>0$ the loss is
therefore at most $24\lambda(2-n)_+$, and for $\ell>0$ it
is at most $\lambda W_p$.

For $m>0$ the triple centres cost at most $12\lambda(3-m)_+$.
On the twelve simple centres use the flag at $P_\omega$,
weight $m/6$ and contact $m$. The first coefficient has valuation
at least $m-\rho_p(A)$ by the same logarithmic rule. The flag
coordinate is the difference from $\omega$ times a unit rational
function in an unramified chart, so its logarithmic bound is
unchanged. For $m\ge3$ this gives
$ms_{1-\rho_p(A)/m}$ in total. For $m<3$ the loss from $ms$
is at most $12\lambda(1-m/3)$ across the simple points.
Combining it with the triple-centre loss gives
$16\lambda(3-m)$, as required. These choices use positive
weights only at finitely many places.

The contribution of the first jet can now be read off before
summing. Relative to using $\rho=1$ at every good prime, the
two lists of savings have coefficients
\[
 m(s_1-s_{1-1/m})\quad (p^m\parallel A,\ m\ge3),\qquad
 \lambda\big((12-\ell)_++(36-\ell)_+\big)
                          \quad(p^\ell\parallel K').
\]
Each coefficient multiplies $\log p$ exactly when $p\ge5$
divides that prime order. The following calculation identifies the first variation
in \cite[Proposition~7.1]{adelic} directly from the prime orders.
For $p^a\parallel N$, let $\rho=\mathbf1_{p\nmid a}$.
The first-order coefficient of
$\prod_{q\mid N}(1+T/q)^{v_q(N)}$ has $p$-denominator
$p^\rho$, since all summands except $a/p$ are integral at $p$.
For a block with elementary divisors $1,p^\rho$ the local loss is
\[
 D_{p,t}(N)=\log\frac{2}{1+p^{-t\rho}},\qquad
 \left.\frac{d}{dt}D_{p,t}(N)\right|_{t=0}=\tfrac12\rho\log p .
\]
For either displayed coefficient $b_p$, the corresponding saving
is $b_p(\log p-2D'_{p,0}(N))$, taking $N=A$ or $K'$.
This explains the first variation interpretation. The valuation
argument itself uses only the test $p\mid a$.

Adding the good-prime bounds and Proposition~\ref{g18:bad} in
\eqref{g18:height} cancels the content and yields
\[
 (s-1)\log M
 \le C_{81}+\lambda\mathcal W-\mathcal E ,
\qquad
 C_{81}=(6-1.1255)\log2+8.4665\log3+
 48\Phi+E_\infty+s/Y .
\]
Here $\log A\ge\log M-1/Y$ and $\sum_{v\mid p}n_v=1$
were used. The verification below gives
$C_{81}<81(s-1)\log2$ and $s>1$. Multiplication by $g$ after
exponentiation proves \eqref{g18:general}.

When the original endpoints have the claimed multiplicities,
every prime carrying positive $W_p$ divides $K$. Indeed outside
$K$ reduction removes no prime factors and all required orders
are preserved. Each $W_p\le46$. Write
$\beta=46\lambda/(s-1)<32.12$, which is greater than two.
If $p\mid g$, then $v_p(K)\ge v_p(g)\ge2$, and
$v_p(g)+\beta\le\beta v_p(K)$. This proves
$g(\operatorname{rad} K)^\beta\le K^\beta$ and gives the
second assertion. In the coprime case only the pole weight
remains. For $\ell\ge15$ its ratio to $\ell$ is at most
$21/15$, less than $(s-1)/\lambda$ by the same numerical
bounds. The other indicated pole weights vanish.
\end{proof}

The uniform bound in \eqref{g18:general} retains the full
prime-order correction. For instance at a gap factor $5^{10}$
the earlier index weight is $2+26=28$ and the first jet removes
it. If the gap has no other prime factors the linear bound
$X<2^{81}K$ already applies to coprime endpoints of the stated
multiplicities. The example concerns the criterion and does
not require that such endpoints exist. At $K=1$ the cut
correction can vanish everywhere. The uniform reduction there
uses the simultaneous relative kernels.

\begin{cor}[Reduction at unit distance]\label{g18:unit}
Under the external inputs of Theorem~\ref{g18:main} and the computation $F_{88}$, if $A_0>1$ is cube-full and
$B_0=A_0\pm1$ is powerful, the list of ordered pairs is exactly
\[
                       (8,9),\qquad(12167,12168).
\]
\end{cor}
\begin{proof}
For $K=1$ Theorem~\ref{g18:main} gives $X<2^{81}$.
Lemma~\ref{ug:finite} checks the larger interval
$1<A_0<2^{88}$ in both directions and verifies the two hits.
In each hit the powerful endpoint is the larger one. Neither
has a powerful predecessor. A positive powerful integer with a
cube-full successor would give precisely the missing orientation.
\end{proof}

The conditional classification was previously obtained by
DeLise \cite{prior17:delise} and justin
\cite[Corollary 2]{prior17:justin}. The latter proof already uses
an independent-orders inequality. The change here concerns the
numerical bound, the method of bounding the dyadic kernels and
the finite verification used in the implication. Proposition~\ref{ug:f} below gives a second numerical deduction
which discards both positive-shift improvements.

\subsection{Numerical verification and the size of the gain}

The verifier \texttt{gap\_profiles.py} uses the exact fractions and interval arithmetic of \texttt{degree48.py}. For the
finite recursion one may check each table entry by the following
loop, which fixes the number of iterations even when all inputs
are zero. For each of the fifteen pairs $(c,D)$, for each of the
three words and for each of the eight bins, initialize the kernel
state to zero. At each digit compute the three rounds in
Lemma~\ref{g18:word}, add the specified increment and increase
the count of that digit by one. Retain the smallest of the eight
totals and then sum against the masses. The computation uses
$360$ word and bin combinations. The ternary fractions follow
by direct substitution. The recursion uses only exact contacts
where it invokes the equality of two column valuations.

For $s_d$ use the clipped formula from
Section~\ref{prior17:section} with weight $1/6$, order one on
the two exterior intervals and order two on the middle
interval. The bounds on logarithms and on $\Gamma$ given there
apply to all the terms of $\Phi$ and $s_d$. In particular
\[
\begin{array}{c|rr}
 &\text{lower}&\text{upper}\\\hline
 s_{1/2}&1.0882065&1.0882066\\
 s&1.3663667&1.3663668\\
 s_{3/4}&1.4535392&1.4535393\\
 s_1&1.5592022&1.5592023
\end{array}
\qquad
 \Phi<.145624,\qquad E_\infty+s/Y<.889292 .
\]
The last bound uses the least multiples of $10^{-15}$ whose
eighteenth and sixth powers dominate $11.4/Y$ and $32/Y$,
respectively. The logarithm of one plus the first upper endpoint
is evaluated by the same series. All series arguments after
binary scaling are in $[1,2]$. Fewer than $10^4$ terms with
absolute multipliers below $10^6$ in the expanded affine
expressions, each of error below $10^{-35}$, give error below
$10^{-25}$. The verifier uses a margin $10^{-20}$ for the
final comparisons. In particular
\[
 C_{81}<20.560,\qquad
 81(s-1)\log2>20.569,\qquad
 \frac{46\lambda}{s-1}<32.12 .
\]
The threshold assumption $M\ge2^{81}K'$ entered the real-place
estimate. Dividing the computed numerator by $(s-1)\log2$
gives a value below $80.97$, but that calculation alone does
not permit an initial threshold below $81$.

We can isolate one part of the improvement with the bands,
cover and charges fixed. At $n\ge2$ and $p=2$, use the same
$c=3/8$ and $D=1$ throughout. In the two-slot rule
\cite[equations (20)--(21) and Lemma 8]{prior17:justin} the
auxiliary function is
$f_2(y)=\min(y,1/2+(y-1/2)/2,3/4)$.
The minima are found at $a=0$ or $1$ by concavity. In order
$1122,1221,122$, substitution at zero gives
$3/8+c/4+c/2+c/8,\ 3/4+c/2+c/4+c/8,\ 3/4+c/2+c/4$.
At one it gives
$3/16+1/4+1/8,\ 3/8+1/4+1/8,\ 3/8+1/4$,
the smaller values. The new row therefore lowers the total
dyadic deficit for these marks by
\[
 48\left(\frac{88}{645}\left(\frac{11}{16}-\frac{9}{16}\right)
       +\frac{56}{645}\left(\frac{51}{64}-\frac34\right)\right)
 =\frac{218}{215}.
\]
The corresponding difference in the binary quotient is
$218/(215(s-1))$, between $2.76$ and $2.77$. This comparison
concerns one local estimate. It does not establish optimality
among all uses of the independent orders inequality.
In particular the change uses simultaneous kernels and elementary
valuation propagation in that frame. No theorem about the abstract
tensor spectrum is required to obtain it.

\subsection{Shorter bounds from the orders of the numerator}\label{r18:ordersec}

The worst loss at two in Proposition~\ref{g18:bad} occurs on
the second endpoint. The worst loss at three occurs on the
first endpoint at order three. Thus a lower bound on the
order of a single prime of the first endpoint can move the
cutoff even if none of the orders is divisible by the prime.
We state the refinement before setting the gap equal to one.

Use reduced endpoints $A,B$ and the notation of
Theorem~\ref{g18:main}. Write
\begin{align*}
 \Delta_2&=1.8079\log2\ \mathbf1_{\{v_2(A)\ge3\}},\\
 \Delta_3&=\big(3s_{5/6}-2s_{3/4}-s\big)\log3\
                                  \mathbf1_{\{v_3(A)\ge4\}},\\
 D&=\mathcal E+\Delta_2+\Delta_3 .
\end{align*}
The positive quantities in this sum come from disjoint sets
of primes. In particular $\mathcal E$ uses only $p\ge5$.

\begin{thm}[Prime-order cutoffs]\label{r18:prime}
With the external inputs of Theorem~\ref{g18:main}, for any $h$ in the following table
and its corresponding $r_h$ one has
\[
 X<2^h\max\left\{K,\,
        g\exp\left(\frac{\lambda\mathcal W+r_h-D}{s-1}\right)
                                                    \right\}.
 \qquad
 \begin{array}{c|c}
 h&r_h\\\hline
 80&.278\\79&.568\\77&1.150
 \end{array}
\]
In particular, for a cube-full $A>1$ and a powerful neighbour $B$,
the following are strict upper bounds for $\log_2\max(A,B)$.
\[
\begin{array}{l|r}
 \text{Condition on }A&\text{bound}\\\hline
 \text{Some prime occurs to order at least four}&80\\
 \text{Some }p\ge7\text{ occurs to order at least four, or }5^5\mid A&79\\
 2\mid A&77
\end{array}
\]
Thus the first row applies to every noncube. The $81$-bit
estimate before the finite search is needed only for odd
cubes of squarefree integers.
\end{thm}

\begin{proof}
In the dyadic table of Proposition~\ref{g18:bad} at $m=3,4,5,6$
one may take the respective upper bounds
$-2.9334,-5.0089,-3.9867,-2.9645$ by substitution.
For $m\ge7$ the table gives $-2.9425$. In all these cases the
gain relative to $-1.1255$ is at least $1.8079$.

At three suppose $m\ge4$. The twelve simple contacts have depth
$c=m-1\ge3$ and coefficient depth at least $c-1/2\ge5c/6$.
The extra $J_3$ was obtained relative to the isolated integral
at the actual lower bound $c-1/2$. We may therefore keep
$cs_{5/6}+J_3$ on these twelve marks. The thirty-six
other contributions are unchanged. The loss is now at most
\[
 ms-(m-1)s_{5/6}+36L_3(4/3)-J_3 .
\]
Subtracting this from the former upper expression
$3s-2s_{3/4}+36L_3(4/3)-J_3$ gives at least
$3s_{5/6}-2s_{3/4}-s$, since $s_{5/6}\ge s$.
This proves the two extra terms independently of the size
of the gap.

For each $h$ it remains to consider $M\ge2^hK'$. Apply the
height argument again with $Y=2^h-1$. The root separation
requires only $2000/(64Y)<10^{-18}$, true already for $h=77$.
With $E_\infty(Y)$ given by \eqref{g18:height} and the expression
following it, put
\[
 C_h=(6-1.1255)\log2+8.4665\log3+
     48\Phi+E_\infty(Y)+s/Y.
\]
The same outward rounding as before gives
\[
\begin{array}{c|r}
 h&C_h-h(s-1)\log 2\quad\text{upper bound}\\\hline
 80&.27781\\79&.56715\\77&1.14985
\end{array}
\]
using the rational upper evaluation of $\Phi$, before its
short decimal rounding. Specifically round the eighteenth and
sixth roots up in steps of $10^{-15}$, then apply the odd
logarithm series through degree $83$. These operations are
checked in \texttt{gap\_profiles.py} with an enclosing grid of mesh $10^{-20}$ and the odd logarithm series through degree $49$ with a geometric tail. Since
$(s-1)\log M\le C_h+\lambda\mathcal W-D$, the first assertion
follows after multiplication of the endpoint bound by $g$.

At a unit gap we have $g=1$, $\mathcal W=0$.
The same integral evaluation gives $s_{5/6}>1.5130806$, so
the two nonzero savings at two and three exceed $1.25$ and
$.291$ respectively. At $p\ge5$ and $m\ge4$ the gain in
$\mathcal E$ is at least $4(s_{3/4}-s)\log5>.560$.
For $p\ge7$ the latter lower bound with $\log7$ exceeds
$.678$. If $m\ge5$ the lower bound
$5(s_{4/5}-s)\log5$ also exceeds $.678$.
These lower bounds exceed the indicated $r_h$, proving the
three rows. Finally, a cube-full integer with no order above
three is a cube of a squarefree integer. If it is even the
third row still applies.
\end{proof}

This argument provides a second way to reduce the finite part
of the relative comparison. One may check noncubes only below
$2^{80}$ and use a separate cube calculation up to bases
$2^{27}$. The larger recorded computation in
Lemma~\ref{ug:finite} covers both sets.

\subsection{Higher multiplicities and gaps of arbitrary size}\label{h18:sec}

The coefficient of $\log A$ in the preceding proof came from the
smallest permitted order of the numerator. We can vary that order
without changing the cover. Reduction by the common divisor needs
care. A prime left to small order after reduction must be paid
for, even when the two original orders were large.

For an integer $k\ge4$ put
\begin{align*}
 \sigma&=s_{1-1/k},\quad \delta=\sigma-s,\quad e=s_{3/4}-s,\\
 b_k&=\left[\delta+2e-(k-1)
            \left(s_{1-1/(2(k-1))}-\sigma\right)\right]_+,\\
 \Lambda_p&=\lambda W_p+.579\,\mathbf1_{\{0<v_p(A)<k\}},\qquad
 L_k=\sum_p\Lambda_p\log p .
\end{align*}
Use the notation of Theorems~\ref{g18:main} and~\ref{r18:prime},
including $Y=2^h-1$ and $C_h$, with $32/2^h$ in the expression
for $E_\infty$. Separate treatment of $b_k$ avoids charging a
full order defect at the prime three.

\begin{thm}[A family of relative gap inequalities]\label{h18:orders}
Use \cite[Theorem~10.2 and Lemma~10.3]{ASH9}. For arbitrary distinct positive
endpoints, $h\ge58$ an integer and $M\ge2^hK'$, one has
\begin{equation}\label{h18:basic}
  (\sigma-1)\log M\le C_h+\delta/Y+b_k\log3+L_k .
\end{equation}
For every integer $k\ge4$, define
\[
 h(k)=\begin{cases}
 68,64,62& k=4,5,6\text{ respectively},\\
 60&7\le k\le8,\\
 59&9\le k\le14,\\
 58&k\ge15.
 \end{cases}
\]
With $h=h(k)$ one has
\begin{equation}\label{h18:strong}
 X<2^h\max\{K,\,g\exp(L_k/(\sigma-1))\}.
\end{equation}
If $A_0$ is $k$-full and $B_0$ is powerful, then
$X<2^hK^{\beta_k}$ with $\beta_k=46\lambda/(\sigma-1)$.
The column $b$ is a strict upper bound on $\beta_k$.
\[
\begin{array}{r|rr@{\qquad}r|rr}
 k&h&b&k&h&b\\\hline
4&68&25.946&11&59&21.568\\
5&64&23.900&12&59&21.482\\
6&62&22.935&15&58&21.322\\
7&60&22.396&20&58&21.199\\
8&60&22.061&30&58&21.112\\
9&59&21.838&50&58&21.068\\
10&59&21.682&100&58&21.050
\end{array}
\]
In the coprime case a linear bound $X<2^h K$ holds if every
positive gap order $\ell$ satisfies $\lambda W_p\le
(\sigma-1)\ell$. For $k=4,5,6$ it suffices respectively to
have gap orders at least $14,13,12$, with arbitrary orders
divisible by their prime allowed at $p\ge5$.
\end{thm}

\begin{proof}
The function $d\mapsto s_d$ is nondecreasing and concave on
$[2/3,1]$. Indeed in the double band the integrand depends on
$d$ through $\min(z/6,d,2-z/6)$ with positive weight, and off
that band it is independent of $d$. Consequently for
$0<t\le t_0\le1/3$,
\[
  \frac{s_1-s_{1-t}}{t}\le\frac{s_1-s_{1-t_0}}{t_0}.
\]
Write $D=s_1-s<.192836$. We repeat the proof of
Theorem~\ref{g18:main} asking for $\sigma\log A$ on its
left. All local weights and all tests at $m=0$ are unchanged.

At $p\ge5$ the simple centres at $m\ge k$ give at least
$m\sigma$. At $m=1,2$ the increase $m\delta$ over the earlier
demand is at most $2D$. For $3\le m<k$ the deficit from the
simple centres is at most
$m(s_1-s_{1-1/m})\le3D<.579$. This proves the claimed charge
at every good prime, retaining the zero pole costs when $p\mid\ell$.

At $p=2$ and $1\le m\le6$ the individual margins below
$-1.1255$ in the dyadic table are at least $.7127$ for $m=1$,
$1.4254$ for $m=2$ and $1.8079$ thereafter. They cover $mD$.
For $m\ge7$ put $c=m-5$. In the simultaneous calculation
leading to $J_2$ the increment was measured relative to the
isolated estimate at coefficient depth $c-1/2$. We may keep
$c s_{1-1/(2c)}+J_2$. Relative to the expression at $m=7$
in the table the extra loss is at most
\[
  5\delta+2e+c(\sigma-s_{1-1/(2c)})
  \le 5\delta+2e+2(s_1-s_{3/4})\le7D<1.351 .
\]
This is below the available margin $1.8170$.

At three the margins $8.4665-7.6858$ and $8.4665-7.8957$
cover $mD$ for $m=1,2$. When $m\ge3$, put $c=m-1$ and
retain $c s_{1-1/(2c)}+J_3$ on the simple contacts. The excess
over the former expression at $m=3$ is at most
\[
 \delta+2e+c(\sigma-s_{1-1/(2c)}).
\]
For $m\ge k$ the difference in parentheses is nonpositive
and nonincreasing in $c$. Hence the expression is bounded by
$b_k$. For $3\le m<k$ the secant estimate gives an upper
bound $\delta+2e+2(s_1-s_{3/4})\le3D<.579$.

At infinity the initial separation is valid since
$2000/(64Y)<10^{-15}$ for $h\ge58$ and
$(1+10^{-5})(9+10^{-5})^3<64\cdot11.4$.
The bound $\log A\ge\log M-1/Y$ contributes $\sigma/Y$
in place of $s/Y$. This proves \eqref{h18:basic}.
For each of the fourteen rows the rational upper evaluation
in \texttt{gap\_profiles.py} gives
\[
 C_h+\delta/Y+b_k\log3-h(\sigma-1)\log2<-.016 .
\]
The closest row is $k=7$, with upper bound $-.0167$ using
the same rounding as in Theorem~\ref{r18:prime}.
For completeness we cover every unlisted $k$. Replace $b_k$
by the larger $\delta+2e$. The resulting expression is affine
in $\delta$, with slope $1/Y+\log3-h\log2<0$.
At $(k,h)=(12,59)$ and $(15,58)$ its upper values are
$-.3214$ and $-.0267$ respectively. Since $\delta$ is
nondecreasing, the first check covers $13$ and $14$ and the
second covers the entire tail. Exponentiation gives \eqref{h18:strong}, including the range
$M<2^hK'$ by the first entry of the maximum.

Under the multiplicity assumptions only primes of $K$ can be
charged. At a short positive numerator order the largest
charge is $32\lambda+.579<46\lambda$, and otherwise the
bound $46\lambda$ is immediate. At $p\mid g$ use
$v_p(K)\ge v_p(g)\ge2$ and $\beta_k>2$ as before.
For $g=1$ only poles remain. Their weight divided by $\ell$
is bounded by a decreasing function, and at the three
specified thresholds one has
$\lambda(36-\ell)<(\sigma-1)\ell$ by the tabulated integrals.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fronta}]\phantomsection\label{pf:A}
Apply Theorem~\ref{g18:main} for the first and the coprime estimates. For the fourth-full case, Theorem~\ref{h18:orders} with $k=4$ gives $h=68$ and $\beta_4<25.946$. Since $K\ge1$, replacing $\beta_4$ by its upper bound preserves the strict inequality. This proves Theorem~\ref{fronta}.
\end{proof}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.2cm,y=.023cm,font=\footnotesize]
\node[anchor=west] at (-.60,351) {Upper bound on $\log_2 X$};
\foreach \v in {60,120,180,240,300}{
  \draw[black!14] (0,\v)--(7,\v);
  \node[left] at (0,\v){$\v$};
}
\draw[black!60](0,330)--(0,42)--(7,42);
\foreach \i in {0,1,2,3,4,5,6,7}{
  \draw(\i,42)--(\i,38); \node[below] at (\i,38){$\i$};}
\node at (3.5,0){Binary gap size $\log_2 K$};
\foreach \k/\h/\b/\c/\p in {3/81/32.12/citeblue/0,4/68/25.946/urlgreen/0,6/62/22.935/BrickRed/4,15/58/21.322/black/-4}{
  \draw[\c,very thick](0,\h)--(7,{\h+7*\b});
  \node[anchor=west,text=\c] at (7,{\h+7*\b+\p}) {$k=\k$};
}
\node[anchor=north west] at (8.47,342) {
\begin{tabular}{@{}rrr@{}}
\toprule
$k$&$h$&$b$\\\midrule
3&81&32.120\\4&68&25.946\\5&64&23.900\\
6&62&22.935\\7&60&22.396\\8&60&22.061\\9&59&21.838\\
10&59&21.682\\12&59&21.482\\15&58&21.322\\\bottomrule
\end{tabular}};
\end{tikzpicture}
\caption{Selected bounds $\log_2 X<h+b\log_2 K$ from Proposition~\ref{g18:input} for one $k$-full and one powerful endpoint. The plotted coefficients are the outward bounds in Theorems~\ref{g18:main} and~\ref{h18:orders}.}
\label{h18:plot}
\end{figure}
\section{A cube-full integer and a powerful neighbour}\label{ug:sec}

Let $A>1$ be cube-full and $B$ powerful with $|A-B|=1$. The common finite interval below
also permits a weaker estimate on the relative cover.
The analytic theorems we cite are those of the 14 December
preprint \cite{ASH9}. We have not independently established
those general theorems.

\subsection{The rational comparison}
We first verify the rational comparison using only the defining
coordinates and the external inequality.
For a unit gap the rational flags have positive height and the defining polynomial is primitive. These two facts determine the flag charge and the normalization of the finite terms.

\begin{prop}[The required rational instance]\label{ug:q}
Let $A>1$ be cube-full and $B$ powerful with $|A-B|=1$.
For $G=1$, $y=A/(A-B)$ and $(L,a,b)=(4.999,1.49,3.60)$,
the comparison \eqref{prior17:spec} and the joint readings in
the rational flag coordinates follow from
\cite[Section~2 and Theorem~3.3]{ASH9}.
\end{prop}
\begin{proof}
We have $y=A$ or $-A$ and
$|1-y|=B$. Take a common Galois splitting field containing the
cube roots of unity. Use the twenty-four roots of the monic
polynomial of Section~\ref{prior17:section}, with $T=U^6$.
Its critical parameters $0,1$ are absent. The nonrationality argument in
Section~\ref{prior17:section} applies to every such $y$.

The positive square root of the real Gram matrix in
Section~\ref{prior17:section} has determinant one. Each of the
six target rows there extends to an integral unimodular basis.
Their heights are $S_0=\tfrac14\log(4/3)>0$ and
$S_1=S_0+\tfrac12\log3$. Apply \cite[(3.8)]{ASH9}
separately for each constant mark, with weights $w\log p$.
The cap on the flag charge leaves both heights unchanged.
No stability test is needed. Only primes dividing $6A$ need
positive weight.

To identify the joint kernels, put $x=uw$ and write the column
of \cite[(2.1)]{ASH9} in the chosen flag coordinates as
$T_{-x/2}(T_xV,W)$ with $V,W$ in the same Witt ring.
Choose compatible brackets. On the kernel of the preceding
layers, multiplication by the common factor multiplies the
next value by its evaluation. The valuation shift at slot $i$
is $-p^ix/2$ in units with $\nu(p)=1$. If the chart row is
$(1,t)$ and the first layer vanishes, the next unshifted
value is
\[
 \theta\left(\frac{\varphi^i(T_xV)+\langle t\rangle\varphi^i W}
                         {\xi}\right)+(\partial t)\theta_i W .
\]
Indeed the algebraic lift after transport by $\varphi^i$ is
unique, and its difference from $\langle t\rangle$ gives
the displayed first coefficient. Scaling a primitive row by a
unit preserves the kernels and the pivot valuations. The interleavings and
passage to real shifts are covered by \cite[Section~2.1 and
Lemma~2.2]{ASH9}. The isolated lower bounds use
\cite[(2.7) and Lemma~2.4]{ASH9}.

For completeness, $2R\Phi=C+D_++\sum_p C_p^0$ in the
logarithmic convention of \cite[(2.2)--(2.4)]{ASH9}. The
difference term counts unordered interval pairs, the positive
reflection uses the entire square, and $C_p^0$ counts each
scalar contact at its higher frequency. Only the prime powers
$2,3,4$ can occur. Thus dividing by $R$ and adding the
finite row correction gives
\[
 \sum_{p,v\mid p} n_v(\log p)H_v(U)
 \le h(P_U)+\sum_{p,v\mid p}n_v(\log p)\delta_v(U)+\Phi.
\]
The finite correction cancels the excess in the minimum row
valuation. The roots are algebraic integers, and the squared
real norm is $\sqrt3(1+|U|^2)$. Summing gives
(\ref{prior17:spec}), with $c_F=1$, real constant $6\log3$
and cost $24\Phi$.
\end{proof}

\subsection{The relative comparison}
The quadratic route uses the same enumeration with a smaller analytic interval. We quantify the cost of dropping the positive-shift improvements.

\begin{prop}[A relaxed quadratic cutoff]\label{ug:f}
Let $A>1$ be cube-full, $B$ powerful, $|A-B|=1$ and
$M=\max(A,B)$. Use \cite[Theorem~10.2 and Lemma~10.3]{ASH9}. At unit distance
the estimate $M<2^{85}$ remains valid on omitting both extra
simple-centre gains $J_2,J_3$ in Proposition~\ref{g18:bad}.
\end{prop}
\begin{proof}
Take $C_0=A-B=\pm1$. We may assume $M\ge2^{81}$, so all
marks used in \eqref{g18:height} are outside $\mathbb P^1(F)$.
Their flag heights are $(\log2)/2$. Thus Proposition~\ref{g18:input}
and Lemma~\ref{g18:match} give exactly $H_{48}(1)$, for all
choices of the individual places and marks.
To see how much precision is needed, use the proof of
Theorem~\ref{g18:main} with $\mathcal W=0$ and discard
$\mathcal E\ge0$. In the dyadic table the only affected row
after omitting $J_2$ is $m\ge7$. Its loss is bounded by
\[
 7s-2s_{3/4}+36(-10/43)<-1.71460<-1.1255.
\]
At three the only affected unit-gap row has $m\ge3$.
Omitting $J_3=1/R$ increases the upper bound by at most
$1/R$. Thus, even keeping the archimedean error at 81 bits,
\[
 (s-1)\log M\le C_{81}+\frac{\log3}{R}
             <21.46<85(s-1)\log2 .
\]
The last gap between $85(s-1)\log2$ and
$C_{81}+(\log3)/R$ exceeds $.1267$. In particular the
unit classification does not require the two extra gains.
The sharper estimate with them is Theorem~\ref{g18:main}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{frontb}]\phantomsection\label{pf:B}
In the rational frame Theorem~\ref{d18:cut} gives both entries of the first row, using the specialization of Proposition~\ref{ug:q}.
In the relative frame Theorem~\ref{g18:main} gives the second row at $K=1$, with the noncube refinement from Theorem~\ref{r18:prime}.
Indeed a noncube with all orders at least three has an order of at least four.
This proves Theorem~\ref{frontb}. Proposition~\ref{ug:f} gives the separate relaxed cutoff.
\end{proof}

\subsection{The common finite interval}
The search can now be specified independently of the derivation of either bound. A unique decomposition of each cube-full integer determines the inputs, and a multiplicity test decides both signs.

\begin{lem}[Finite classification through 88 bits]\label{ug:finite}
For $1<A<2^{88}$ cube-full, the pairs $(A,\varepsilon)$
with $\varepsilon\in\{-1,1\}$ and $A+\varepsilon$ powerful
are precisely $(8,1)$ and $(12167,1)$.
\end{lem}
\begin{proof}
Every cube-full integer has exactly one decomposition
$A=z^3u^4v^5$, where $u,v$ are positive, squarefree and
coprime to each other. A prime exponent congruent to $1$
or $2$ modulo three contributes once to $u$ or $v$
respectively, leaving a nonnegative multiple of three.
There is no coprimality requirement on $z$.
For each $v^5<2^{88}$ and $u^4v^5<2^{88}$ satisfying these
conditions, enumerate exactly
\[
 1\le z\le
 \left\lfloor\sqrt[3]{\left\lfloor(2^{88}-1)/(u^4v^5)
                              \right\rfloor}\right\rfloor.
\]
Omit $A=1$. The bound and the enumeration use integer tests.
Set $J=A+\varepsilon$. For every prime $p\le 2^{88/5}$,
reject if its valuation in $J$ equals one, and otherwise
remove its entire contribution. Write $J'$ for the residue.
All primes dividing $J'$ exceed $2^{88/5}$, so there can
be at most four factors counted with multiplicity.
The partitions of a positive multiplicity total at most
four into parts of size at least two are $2,3,4,2+2$.
Including $J'=1$, the exact remaining test is whether
$J'$ is a square or cube.

The programs are in \texttt{unit-gap}.
The CUDA implementation uses radix $b=2^{32}$ and three
limbs. For odd $p$ reconstruct the two low quotient limbs
$\ell,m$ with the inverse of $p$ modulo $b$. If the input
is $a_0+a_1b+a_2b^2$, write
$p(\ell+mb)=a_0+a_1b+kb^2$, where $0\le k<p$.
Then $1\le a_2+p-k<b$ throughout this domain.
The integer $p$ divides the input exactly when
$(a_2+p-k)p^{-1}\bmod b\le\lfloor(b-1)/p\rfloor$.
The remaining quotient limb is that residue minus one.
The even prime is tested separately. Approximate square
and cube roots only select initial candidates. Both
adjacent integer inequalities must hold or the run aborts.
The GPU enumerates consecutive disjoint batches of global
indices with 64-bit offsets. The ranges and the two signs
cover the set above exactly.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrrr@{}}
\toprule
$h$ & Inputs $1<A<2^h$ & After first 32 primes (both signs)
 & Hits\\\midrule
84 & 1,238,588,366 & 671,849,814 & 2\\
88 & 3,127,300,176 & 1,697,286,421 & 2\\
\bottomrule
\end{tabular}
\end{center}
Both rows returned positive sign at $8,12167$ and zero
root-certification failures. The first row is a nested check, so the two input counts must not be added. The independent CPU enumeration
adopts the same unique factorization but uses 128-bit
integers and a product and remainder tree for the
primorial. It checks $970,152,912$ noncubes below $2^{84}$
and $1,480,732,302$ in the subsequent band up to $2^{88}$.
There are no hits among these noncubes in either direction.
The factorization test for cubes described below
was independently replayed for $2\le z<2^{30}$, sufficient
for every cube $A<2^{88}$. It tests $92,269$ candidates per
sign after the reduction to powerful factors, and gives
the same two positive signs. These are actual hits since
$8+1=3^2$ and $12167+1=2^3 3^2 13^2$.
\end{proof}

For clarity, the separate test on cubes uses
\[
 z^3+\varepsilon=(z+\varepsilon)(z^2-\varepsilon z+1)=tq,\qquad
 \gcd(t,q)=\gcd(t,3).
\]
Indeed $q=t^2-3\varepsilon t+3$. If $3\mid t$ then $q\equiv3\pmod 9$.
Consequently $tq$ is powerful exactly when $t$ is powerful away from three and $q/\gcd(t,3)$ is powerful. The first condition enumerates $t=u^2v^3$ with $v$ squarefree, together with $t=3u^2v^3$ when $3\nmid uv$. Every exponent $e\ge2$ is uniquely $2u'+3v'$ with $v'\in\{0,1\}$ by parity. The two lists are disjoint because the second has 3-adic order one. Testing the second condition by the preceding square-or-cube rule completes this independent check.

\begin{thm}[Classification of cube-full integers with a powerful neighbour]
\label{ug:main}
Assume either $F_{88}$ and \cite[Theorem~3.3]{ASH9}, or
$\mathcal U(2^{81})$ and \cite[Theorem~10.2 and Lemma~10.3]{ASH9}. Then
the only ordered pairs of positive integers $(A,B)$ with
$A>1$ cube-full, $B$ powerful and $|A-B|=1$ are
\[
                      (8,9),\quad(12167,12168).
\]
\end{thm}
\begin{proof}
In the rational case Theorem~\ref{d18:cut} gives
$A<2^{87.351}<2^{88}$. In the relative case
Theorem~\ref{g18:main} at $K=1$ gives $A<2^{81}$.
The appropriate finite list now applies. In both pairs the powerful
integer is the larger entry, hence it cannot be a predecessor.
\end{proof}

The second list is contained in Lemma~\ref{ug:finite}. It can also
be checked on its own. Below $2^{81}$ the noncube test covers
$483\,942\,057$ inputs, with neither sign surviving. The cube test
has $2\le z<2^{27}$ and $32\,343$ candidates $t$ for each sign.
It returns $z=2,23$ for the plus sign only.

\begin{proof}[Proof of Corollary~\ref{frontc}]\phantomsection\label{pf:C}
Lemma~\ref{ug:finite} gives the finite statement. Theorem~\ref{ug:main} extends it under either comparison. Both neighbours are successors, and $v_3(9)=v_3(12168)=2$, so neither is cube-full. A pair involving $1$ would require $2$ to be cube-full. This proves Corollary~\ref{frontc}.
\end{proof}
\subsection{How the cutoffs compare}
The two panels below record the role of the measured prime orders and the size of the interval needed at $K=1$.
Let $\alpha=V(A)/\log A$, where $V(A)$ counts the logarithmic
mass at primes $p\ge5$ of order at least four. For $h\ge60$
put $r_h=2000/(64\cdot2^h)$ and
\[
 E_h=r_h+9\left(\frac{730}{64\cdot2^h}\right)^{1/9}
           +3r_h^{1/3}.
\]
The argument for \eqref{d18:main} applies with $E_h$ in place
of $.0214$ when $A\ge2^h$. Indeed $r_h^{1/3}<10^{-5}$ and
$(1+10^{-5})(9+10^{-5})^3<730$. Hence, writing
$C=(6-.29637)\log2+(6+5.77417)\log3-24(.295238)$, we get
\[
 (.162262+.076278\alpha)h\log 2<C+E_h .
\]
For each $j=0,\ldots,10$ the plotted $h$ violates this
inequality at $\alpha=j/10$ by more than $.0007$ and so
bounds $\log_2 A$ strictly from above for all $\alpha\ge j/10$.
For a rational check put $m=10h$ and round $2^{-h}$ up to the
least multiple of $10^{-40}$ whose tenth power is at least
$2^{-m}$. Round both roots upwards to multiples of $10^{-8}$
by integer powers and use Section~\ref{sec:masses} for the
logarithms.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.29cm,y=.078cm,font=\footnotesize]
\node[anchor=west] at (0,112) {\textbf{A}\quad Order correction at degree $24$\quad $\log_2 A$};
\foreach \v in {50,60,70,80,90,100}{
 \draw[black!15](0,\v)--(10,\v); \node[left] at (0,\v){$\v$};}
\draw[black!65] (0,102)--(0,44)--(10,44);
\draw[BrickRed,dashed](0,98.65)--(10,98.65) node[above left]{DeLise $98.65$};
\foreach \i/\q in {0/87.3,1/83.5,2/79.9,3/76.7,4/73.7,5/71.0,6/68.5,7/66.1,8/63.9,9/61.9,10/60.0}{
\ifnum\i<10\draw[citeblue,thick](\i,\q)--({\i+1},\q);\fi
\fill[citeblue](\i,\q)circle(1.25pt);
\node[above,text=citeblue] at (\i,\q){$\q$};
\node[below] at (\i,44){$\ifnum\i=0 0\else\i 0\fi\%$};}
\node at (5,32){Lower bound on $\alpha(A)$};
\end{tikzpicture}
\par\medskip
\begin{tikzpicture}[x=.392cm,y=.55cm,font=\footnotesize]
\node[anchor=west] at (62,1.1) {\textbf{B}\quad Thresholds at unit distance};
\fill[urlgreen!8] (75,.5) rectangle (88,-10.55);
\draw[urlgreen,dashed] (88,.5) -- (88,-10.55);
\node[above,text=urlgreen] at (88,.5){$88$-bit search};
\foreach \t in {76,80,84,88,92,96,100}{
  \draw[black!16] (\t,.4)--(\t,-10.55);\node[below] at (\t,-10.55){$\t$};}
\node[rotate=90] at (62.6,-2.5){Degree $24$};
\node[rotate=90] at (62.6,-8){Degree $48$};
\draw[black!35](63.6,-5.55)--(101,-5.55);
\foreach \i/\t/\lab/\col/\bg in {
0/98.65/DeLise/citeblue/white,1.3/87.351/Two digits/citeblue/citeblue,
2.6/83/Noncubes/citeblue/citeblue,3.9/79.9/{$\alpha\ge .2$}/citeblue/citeblue,
6.2/84/justin/urlgreen/white,7.2/85/No extra gains/urlgreen/urlgreen,
8.2/81/Joint kernels/urlgreen/urlgreen,9.2/80/Noncubes/urlgreen/urlgreen,
10.2/77/Even entry/urlgreen/urlgreen}{
\node[anchor=east] at (74.6,-\i){\lab};
\draw[\col,line width=.7pt](75,-\i)--(\t,-\i);
\draw[\col,fill=\bg] (\t,-\i)circle(1.6pt);
\node[anchor=west,text=\col] at (\t,-\i){$\t$};}
\node at (88,-11.9){Binary exponent of the upper bound};
\end{tikzpicture}
\caption{Panel A gives the degree-$24$ bound for $\log_2 A$ as the measured order mass increases. Each interval uses its left endpoint. Panel B compares upper bounds on $\log_2 A$ in degree $24$ and on $\log_2\max(A,B)$ in degree $48$. Open points indicate DeLise \cite{prior17:delise} and justin \cite{prior17:justin}. The last row assumes $A$ even.}
\label{gapfig}
\end{figure}
\section{Consecutive products and exact powers}\label{short:triple}
The unit classification controls a product of three terms through the centre and the product of the endpoints. The latter is one less than a square, so only the predecessor part of the classification is needed.

\begin{lem}\label{short:middle}
Let $x>1$ be an integer. The product $(x-1)x(x+1)$ is powerful exactly when both $x$ and $x^2-1$ are powerful.
\end{lem}
\begin{proof}
The factors $x$ and $x^2-1$ have gcd one. A prime in their product therefore has its full multiplicity in just one of them.
\end{proof}
\begin{proof}[Proof of Corollary~\ref{frontd}, product assertion]\phantomsection\label{pf:D}
A prime of order one in $x$ survives in the product. Otherwise
$2v_p(x)\ge4$ at every prime divisor, so $X=x^2$ is fourth-full.
Both exceptional pairs have second coordinate $X+1$.
By $\mathcal U(T)$ there is a prime $p$ with
\[
 v_p(X-1)=v_p(x-1)+v_p(x+1)=1.
\]
For $x$ even, $v_2(X-1)=0$, and for $x$ odd, $X\equiv1\pmod8$.
Thus $p$ is odd and the valuation pair is $(1,0)$ or $(0,1)$. Lemma~\ref{short:middle} finishes the product assertion. If all three terms were powerful their product would be powerful as well. The finite test applies for $1<x<2^{44}$.
\end{proof}
The distinction between an endpoint and the endpoint product matters. At $x=17$ the two neighbours are $16$ and $18$. Their product is $2^5 3^2$ although $18$ has a simple factor at two. At the powerful centre $x=9$, the odd simple prime supplied by the argument is $5$ in $10$.

\subsection{Resolving the possible bases}\label{short:base}
For the plus sign the two exceptional cube-full entries still have to be expressed as powers. Their prime orders determine both the base and the exponent.

\begin{proof}[Proof of Corollary~\ref{frontd}, exact powers]
Put $X=a^m$. Every prime order in $X$ is a positive multiple of $m$, so $X$ is cube-full when $m\ge3$. The list in Section~\ref{short:unit} contains no predecessor. Its two first coordinates have the form $p^3$ with $p$ prime. If $a^m=p^3$, the support of $a$ is $\{p\}$ and $m v_p(a)=3$. Since $m\ge3$, necessarily $m=3$ and $a=p$. Both exceptions give powerful successors by the factorizations in the introduction. This proves Corollary~\ref{frontd}.
\end{proof}
\subsection{The powers of two}
At base two the finite classification already covers a long initial interval. The two exponents below three require a direct check.

\begin{cor}\label{short:two}
For $1\le m\le87$ the only powerful values among $2^m-1,2^m+1$ are $1$ and $9$, using the finite check. Under $\mathcal U(\infty)$ the same holds for every $m\ge1$.
\end{cor}
\begin{proof}
For $m\ge3$ apply Corollary~\ref{frontd} with $a=2$, observing that $2^{87}<2^{88}$. The small cases are
\[
\begin{array}{c|rr}
 m&2^m-1&2^m+1\\\hline
 1&1&3\\
 2&3&5\\
 3&7&9
\end{array}
\]
The unit is powerful by the empty-support convention. Each of $3,5,7$ is prime.
\end{proof}
The condition $m\ge3$ in the general-base statement matters. At exponent two the base three has the powerful predecessor $3^2-1=8$.

\subsection{A direct check for fourth-full integers}
The square of a powerful centre has more multiplicity than the
predecessor argument needs. Keeping that multiplicity gives a
shorter computational proof of the product assertion.

\begin{prop}[Fourth-full integers at distance one]\label{short:fourthfull}
For $1<A<2^{68}$ fourth-full, both $A-1$ and $A+1$ have a
simple prime divisor. Under \cite[Theorem~10.2 and Lemma~10.3]{ASH9}
the conclusion holds for every fourth-full $A>1$.
\end{prop}
\begin{proof}
Write
\[
 A=u^4v^5w^6z^7,\qquad v,w,z\ \text{squarefree and pairwise coprime}.
\]
At each prime, the residue of its exponent modulo four specifies
one of $0,5,6,7$. Subtracting this number leaves a nonnegative
multiple of four, so the representation exists and is unique.
There is no coprimality condition on $u$. Put $D=2^{68}-1$.
Run through $z,w,v$ in that order, stopping each variable when
the partial product exceeds $D$. For $e=v^5w^6z^7$ use
$1\le u\le\lfloor(D/e)^{1/4}\rfloor$, omitting $u=e=1$.

For each neighbour $J$, partition the primes up to $2^{14}$ into
blocks. If $d$ is the gcd of the current cofactor with a block
product, failure of divisibility by $d^2$ detects a simple prime.
Otherwise strip the block completely by repeated gcd. Each
remaining prime exceeds $2^{14}$ and $J\le2^{68}$, so at most
four prime factors remain with multiplicity. The remaining
cofactor is powerful precisely when it is a square or a cube.
The computation gave
\[
\begin{array}{r|r|rr}
 A\text{ tested}&\text{signed tests}& A-1\text{ powerful}& A+1\text{ powerful}\\\hline
 1\,078\,601&2\,157\,202&0&0
\end{array}
\]
If either neighbour were powerful, Theorem~\ref{fronta} at $K=1$
would place $A$ in this interval, proving the global assertion
under the cited input.
\end{proof}

For a powerful centre $x>1$, take $A=x^2$ and use
Lemma~\ref{short:middle}. The prime supplied for $A-1$ is odd
because $v_2(x^2-1)$ is zero or at least three. For $A=a^m$
the same argument with either sign applies to every $m\ge4$.
In particular, adding the three small cases in
Corollary~\ref{short:two} resolves the exponential families at
base two under the relative comparison alone and this short test.
These deductions require neither the two exceptional cubes nor
the larger enumeration in Lemma~\ref{ug:finite}.

\section{Fermat sequences and non-Wieferich primes}\label{nw:order}
Call an odd prime $p\nmid a$ non-Wieferich to base $a$ if $v_p(a^{p-1}-1)=1$.
\begin{lem}\label{nw:lift}
If $p$ is odd and $v_p(a^n-1)=1$ then $p$ is non-Wieferich to base $a$.
\end{lem}
\begin{proof}
Put $f=\operatorname{ord}_p(a)$. Then $f\mid n$ and $f\mid p-1$. Hence $v_p(a^f-1)=1$. For $b=(p-1)/f$ the quotient of $a^{fb}-1$ by $a^f-1$ is congruent to $b$ modulo $p$, which is nonzero.
\end{proof}
\begin{proof}[Proof of Corollary~\ref{fronte}, prescribed orders]\phantomsection\label{pf:E}
Let $a$ be even and $j\ge2$. Then $a^{2^j}$ is fourth-full, so neither first coordinate in Section~\ref{short:unit} can equal it. Under the stated size condition choose a simple prime $p$ of $a^{2^j}+1$. It is odd, and $a^{2^j}\equiv-1\bmod p$ forces $f=2^{j+1}$. The other factor $a^{2^j}-1$ is prime to $p$, so Lemma~\ref{nw:lift} applies with $n=2^{j+1}$. Distinct indices give distinct orders. For base two, $F_0=3$ and $F_1=5$ give orders two and four directly.
\end{proof}
\subsection{Removing the parity restriction for infinitude}\label{nw:all}
For infinitude it suffices to force a new prime at each step. We use the minus sign to control the factor two and let previously seen primes determine the next exponent.

\begin{proof}[Proof of Corollary~\ref{fronte}, infinitude]
Start with $m_0=4$. After choosing $p_0,\ldots,p_{j-1}$ let $m_j=4\prod_{i<j}p_i$. Since $a^{m_j}$ is fourth-full, its predecessor has a simple prime $p_j$ under $\mathcal U(\infty)$. This prime is odd since for odd $a$ the predecessor is divisible by eight and for even $a$ it is odd. For each $i<j$ the quotient $m_j/m_i$ is a multiple of $p_i$. Writing $z=a^{m_i}\equiv1\pmod{p_i}$ gives
\[
 \frac{z^{p_i}-1}{z-1}=\sum_{k=0}^{p_i-1}z^k
 \equiv p_i\equiv0\pmod{p_i},\qquad
 p_i^2\mid z^{p_i}-1\mid a^{m_j}-1 .
\]
Hence $p_j\ne p_i$ for every $i<j$. Apply Lemma~\ref{nw:lift} at every step. This proves Corollary~\ref{fronte}.
\end{proof}
In this recursion every exponent is a multiple of four. Thus the
global conclusion of Proposition~\ref{short:fourthfull} can replace
$\mathcal U(\infty)$ at every step. The same substitution works
for the prescribed orders at even bases.
For $a=2$ the finite interval $2^{2^j}<2^{88}$ covers $0\le j\le6$. The last argument gives distinct primes without prescribing their orders. At an odd base the plus sign alone could give the simple prime two at every index.

\subsection{Odd simple divisors at every base}
The order argument for an even base can be made uniform in
the base by controlling the odd part of $x^4+1$. For a positive
integer $b$ write $S(b)=\prod_{v_p(b)=1}p$. A useful feature
of Theorem~\ref{h18:orders} is that its first inequality is valid
even when the second endpoint fails to be powerful.

\begin{prop}\label{prop:prod}
Use \cite[Theorem~10.2 and Lemma~10.3]{ASH9}. If $A>1$ is $k$-full, $k\ge4$, then for
$B=A\pm1$,
\[
 \max(A,B)<2^{h(k)} S(B)^{24\beta_k/46}.
\]
In particular $a^n<2^{58}S(a^n\pm1)^{11.125}$ for every
integer $a\ge2$ and $n\ge15$.
\end{prop}
\begin{proof}
There is no pole prime, since the gap is one. Each positive
order of $A$ is at least $k$, so its two charges vanish.
The only positive weights are $W_p=24$ for the simple primes
of $B$. Thus $L_k=24\lambda\log S(B)$, also at two and three
with the conventions of \eqref{h18:strong}. This proves the
first claim. Take $k=15$ and use $24(21.322)/46<11.125$.
\end{proof}

\begin{lem}[Finite fourth-power test]\label{lem:fourth}
If $2\le x<2^{27}$, the odd part of $x^4+1$ has a simple prime.
\end{lem}
\begin{proof}
For odd $x$ the exact order at two is one. Every odd prime
dividing $x^4+1$ gives order eight for $x$ modulo that prime,
hence lies in $1\bmod8$. For the initial range $x<2^{21}$ remove powers of the $3043$ primes
in this class through $132000$, rejecting an exact exponent one
as soon as it occurs. Since $132000^5>2^{84}$, at most four
prime factors counted with multiplicity remain in a cofactor
that passes this test. Such a cofactor is powerful if and only
if it is a square or a cube, by partitioning the total multiplicity
into parts at least two. This includes the unit.
\[
\begin{array}{c|r|r|r}
 x&\text{tested}&\text{passed prime removal}&
       \text{powerful odd parts}\\\hline
 \text{even}&1\,048\,575&273\,868&0\\
 \text{odd}&1\,048\,575&273\,554&0
\end{array}
\]
The counts agree in two traversals. The first tests each input
by multiplying by the inverse of the prime modulo $2^{128}$.
A residue at most $\lfloor(2^{128}-1)/p\rfloor$ is the exact
quotient, since multiplication back by $p$ has no wrap in that
range. Adjacent integer comparisons correct both roots.
The second traversal solves $r^4=-1$ modulo each prime by
enumeration, visits each resulting progression and uses exact
division and integer roots in GMP.

For the larger interval take $L=2^{22}$. There are $73\,897$
primes $p\le L$ in the prescribed class. For each, an element
$z$ of order eight gives all four roots $\pm z,\pm z^3$.
For a representative $0<r<p$ the expansion modulo $p^2$ shows
that $r+kp$ has a simple divisor $p$ except when
\[
 k\equiv-\frac{r^4+1}{p}(4r^3)^{-1}\pmod p.
\]
Strike precisely the other indices, then remove all powers of
the small primes from the unstruck odd parts. The lift lists
suffice for this second pass. The same square and cube test is
exact since $x^4+1<2^{108}<L^5$.
\[
\begin{array}{c|r|r|r|r}
 x&\text{tested}&\text{unstruck}&\text{further divided}
 &\text{powerful odd parts}\\\hline
 \text{even}&67\,108\,863&13\,553\,561&317\,720&0\\
 \text{odd}&67\,108\,863&13\,556\,610&317\,881&0
\end{array}
\]
The fourth column counts unstruck inputs with at least one
removed odd prime. The accelerated run used the lift formula.
An independent traversal generated the roots from quadratic
nonresidues and tested divisibility by $p^2$ directly in unsigned
$128$-bit arithmetic. Both traversals used integer comparisons
to certify square and cube roots and returned every count above.

\end{proof}

\begin{proof}[Proof of Corollary~\ref{frontf}]
If $x^4+1$ has no odd simple divisor, then $S(x^4+1)\le2$.
Proposition~\ref{prop:prod} at $k=4$ gives
\[
 4\log_2 x<68+24(25.946)/46<82 .
\]
Thus $x<2^{21}$, contradicting even the initial range of
Lemma~\ref{lem:fourth}. For $j\ge2$ take
$x=a^{2^{j-2}}$. An odd simple divisor of $x^4+1$ divides
$a^{2^{j+1}}-1$ simply and has order $2^{j+1}$.
Lemma~\ref{nw:lift} proves the last assertion. A uniform
conclusion at $j=1$ fails since $7^2+1=2\cdot5^2$.
This proves Corollary~\ref{frontf}.
\end{proof}

\subsection{A count of prescribed orders from a Witt bound}\label{nw:count}
There is a separate route to infinitude which uses no spectral
comparison and no search for exceptions. Its threshold is enormous,
but it leads to a lower bound for the number of distinct orders,
including many that are not powers of two.

Write $T_0(t)=t$, $T_{i+1}(t)=2^{T_i(t)}$ and $W=T_3(525.339)$.
We use the combined theorem \cite{wcount}, which incorporates
the counted vanishing result of Alp\"oge, Anonymous and Claude
and the two-column Witt cost. In positive coprime integers with
$b+c=d$ it asserts
\[
 \operatorname{rad}(bcd)^{42}\le d^{41}\ \Longrightarrow\ d<W .
\]
Here the constant refers to the combined declaration, including
the vanishing estimate. A bound with that estimate as an
unfilled parameter would not suffice.

\begin{prop}[Simple divisors of exact order]\label{w:orders}
Let $a,n\ge2$ be integers with $a^n\ge W$. Write $P_n(a)$
for the product of primes dividing $a^n-1$ simply and having
order exactly $n$ for $a$. Then
\[
 P_n(a)>\frac{\Phi_n(a)a^{-n/21}}{\operatorname{rad}(a)^2}
       >\frac{a^{\varphi(n)-n/21}}{4\operatorname{rad}(a)^2},
\]
where $\Phi_n$ denotes the cyclotomic polynomial. Each such
prime is non-Wieferich to base $a$.
\end{prop}
\begin{proof}
Write $M=a^n-1$ and let $S$ be its product of simple prime
divisors. Prime by prime, $\operatorname{rad}(M)^2\le MS$.
Apply the contrapositive to $M+1=a^n$. This gives
\[
 \operatorname{rad}(a)^2MS\ge
 \operatorname{rad}(aM)^2>a^{41n/21}.
\]
A simple prime of smaller order $d$ divides $a^d-1$, hence
$M/\Phi_n(a)$. Thus $S\le P_n(a)M/\Phi_n(a)$ and $M<a^n$
gives the first bound. M\"obius inversion gives
\[
 \frac14<\prod_{j\ge1}(1-2^{-j})
 \le\Phi_n(a)a^{-\varphi(n)}
 \le\prod_{j\ge1}(1-2^{-j})^{-1}<4.
\]
Indeed the first two factors have product $3/8$ and the
remaining product is at least $1-\sum_{j\ge3}2^{-j}=3/4$.
Finally $n\ge2$ forces $p$ odd and Lemma~\ref{nw:lift}
applies.
\end{proof}

Taking $n=2^{j+1}$ proves the eventual assertion of
Corollary~\ref{frontf} for every fixed base, since
$\Phi_n(a)=a^{2^j}+1$ and $\varphi(n)=n/2$.
Distinct orders give distinct primes. The argument leaves an
interval between the finite test and the tower threshold. The
relative comparison is what fills that interval.

For a varying rational base we need a uniform replacement for
the cyclotomic estimate. Put $\Phi_n(a,b)=b^{\varphi(n)}\Phi_n(a/b)$.
Write $\omega(n)$ for the number of distinct prime divisors of $n$
and $\mu$ for the M\"obius function.

\begin{lem}[A uniform choice of orders]\label{w:uniform}
Let $1\le b<a$ be coprime integers, $n\ge2$ and $a^n\ge W$.
If $\varphi(n)>n/21+\sqrt n+4$, there is an odd non-Wieferich
prime to base $a/b$ of exact order $n$ with
$p\le a^{\varphi(n)+\sqrt n}$.
\end{lem}
\begin{proof}
Put $M=a^n-b^n$. Let $S$ be the product of its simple prime
divisors and $P$ the subproduct of order $n$ for $a/b$.
The three terms in $M+b^n=a^n$ are pairwise coprime.
As in Proposition~\ref{w:orders},
\[
 a^{41n/21}<\operatorname{rad}(ab)^2MS,\qquad
 S\le P\,M/\Phi_n(a,b).
\]
Indeed a prime of order $d<n$ divides $a^d-b^d$ and $d\mid n$,
so it divides the product of the proper cyclotomic factors.
Since $M<a^n$ we obtain
$P>\Phi_n(a,b)a^{-n/21}/\operatorname{rad}(ab)^2$.

In the product
\[
 \Phi_n(a,b)a^{-\varphi(n)}
 =\prod_{d\mid n}(1-(b/a)^d)^{\mu(n/d)}
\]
each nontrivial factor before exponentiation belongs to $[1/a,1]$.
The M\"obius function $\mu(n/d)$ has each sign $2^{\omega(n)-1}$
times. This number is at most $\sqrt n$ because
$\prod_{p\mid n}(4/p)\le(4/2)(4/3)<4$. Hence
\[
 a^{\varphi(n)-\sqrt n}\le\Phi_n(a,b)\le a^{\varphi(n)+\sqrt n}.
\]
Now $\operatorname{rad}(ab)^2\le a^4$ gives $P>1$. Each prime of
$P$ divides $\Phi_n(a,b)$, since no proper factor can contain
a prime of order $n$. Such a prime is odd and $n\mid p-1$.
Writing $r=(p-1)/n$, the quotient
$(a^{p-1}-b^{p-1})/(a^n-b^n)$ is congruent to
$r b^{n(r-1)}\not\equiv0\pmod p$, proving simplicity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fronth}]
Set $g(n)=n/\varphi(n)$, $B=20.99$ and $k=30\,000$.
For $g(n)\le B$ we have $\varphi(n)-n/21\ge n(1/B-1/21)$.
Discard a fixed initial interval of indices so that $2^n\ge W$ and the
last lower bound exceeds $\sqrt n+4$. This choice is independent
of every base. Put $Y_0=\log_L X$ and $y=Y_0-\sqrt{21Y_0}$, positive for large $X$.
For $n\le21y$ and $\varphi(n)\le y$, Lemma~\ref{w:uniform}
then supplies, whenever $g(n)\le B$, a prime for each base with
$p\le L^{y+\sqrt{21y}}\le X$. We count these same indices once
for the whole family.

For $p>k$ put $c_p=(1-1/p)^{-k}-1$. Since
$k/(p-1)\le1$, the chord of the exponential on $[0,1]$
gives $0<c_p\le 2k/(p-1)$. Expanding the product on divisors
and using $\lfloor Y/d\rfloor\le Y/d$ gives
\[
 \frac1Y\sum_{n\le Y}g(n)^k
 \le\left(\prod_{p\le k}\frac p{p-1}\right)^k
       \prod_{p>k}(1+c_p/p)
 <9(92/5)^k.
\]
The second product is bounded by
$\exp(2k\sum_{j>k}1/(j(j-1)))=e^2$.
For the first, multiplying the $3245$ primes through $k$
gives $5\prod p<92\prod(p-1)$. Integer comparison gives
$21\cdot9\cdot1840^k\cdot10^{1700}<2099^k$.
Therefore fewer than $10^{-1700}y$ integers $n\le21y$
have $g(n)>B$.

To count the retained orders, fix $D$ and set
$g_D(n)=\prod_{p\mid n,\,p\le D}p/(p-1)$. In each residue
class modulo $\prod_{p\le D}p$ this function is constant.
The number of $n\le y\min\{g_D(n),21\}$ is
$y$ times the periodic mean of $\min\{g_D,21\}$, up to $O_D(1)$.
These indices have $n\le21y$ and $n\le y g_D(n)\le y g(n)$,
so $\varphi(n)\le y$. Discard the indices with $g(n)>B$.
The mean of $g_D$ equals $\prod_{p\le D}(1+1/(p(p-1)))$.
The loss from truncation is at most the mean of
$g_D^k/21^{k-1}$, hence is also less than $10^{-1700}$.
The discarded initial interval costs $O(1)$ orders.
Since $Y_0\to\infty$ and $y/Y_0\to1$, let $X$ tend to infinity first, then
let $D$ increase. The limit of the products is
$\zeta(2)\zeta(3)/\zeta(6)$ by the Euler factors. The two
losses give the claimed bound. For a fixed base $a$ take $L=a$
and keep just the pair $(a,1)$.
\end{proof}

\section{Comparison with related work and limitations}\label{sec:limits}
The gain in the unit cutoff and the cost of varying the gap should be compared separately. We then distinguish consequences already known for individual problems from the conclusions at prescribed orders.

\subsection{Uniform estimates and the range of improvement}
The conclusion at unit distance was obtained in the earlier preprints of DeLise \cite{prior17:delise} and justin \cite{prior17:justin}. The estimate $2^{81}$ reduces the earlier $2^{84}$ bound by a factor of eight. For general $K$, the bound $2^{81}K^{32.12}$ improves $2^{84}K^{32.113}$ when $K^{.007}<8$ and improves $2^{88}K^{31.702}$ when $K^{.418}<128$. For comparison with both earlier bounds one must impose both inequalities. At sufficiently large $K$ the earlier exponent is preferable. The refinement and its application to finite progression searches are the focus here. The local maps are identified in Lemma~\ref{g18:match} and Proposition~\ref{ug:q}.

Theorem~\ref{g18:transfer} applies before the value of the
gap is prescribed. Thus the same comparison covers unit gaps,
poles and cancellations of common factors. A bound on size at fixed gap does not imply an empty interval.

\subsection{Which questions does the classification answer?}
For each application the size of the input to the unit classification determines whether the finite enumeration suffices. Beyond that range the analytic premises must be retained.

\paragraph{Powerful predecessors and triples.}
Problem~366 asks about the orientation $B+1=A$ with $B$ powerful and $A$ cube-full. DeLise \cite{prior17:delise} and justin \cite{prior17:justin} already give the conditional negative answer and the two exceptional pairs in the reverse direction. For Problem~364 the earlier manuscript of OpenAI \cite[Theorem~1.1]{g18:emw} reports exclusions at both steps one and two. Theorem~1.2 there gives a quantitative estimate for general steps. Only step one follows from the product argument above.

\paragraph{Products of consecutive integers.}
Problem~137 concerns products of length at least three. Our argument covers precisely length three. This case occurs in DeLise \cite{prior17:delise}, Pham \cite[Theorem~1.1]{pham26} and the author's earlier work \cite{w15:simple}. Plymesser \cite{ply} and the latter paper give conditional treatments of arbitrary lengths. For a powerful centre the useful extra information in the proof of Corollary~\ref{frontd} is the position of a simple odd prime. Once more distant factors are allowed, that prime can divide another term.

\paragraph{The four families in Problem~936.}
The question asks for finiteness in the families $2^m\pm1$ and $m!\pm1$. Under Theorem~3.5 and local estimates from \cite{g18:emw}, Pham \cite{shifts} classifies the two exponential families and proves finiteness for both factorial families. Here Corollary~\ref{short:two} covers the two exponential families. Its only powerful values are $1$ and $9$. The argument gives no bound for factorials. The same exponential lists already appear in \cite[Theorem~A]{w15:simple}, whose finite certificates reach exponent $1082$. Our direct check reaches exponent $87$ at base two and works simultaneously for all bases with $a^m<2^{88}$, $m\ge3$.

\paragraph{Non-Wieferich primes.}
The connection with simple prime divisors goes back at least to Silverman's argument under the $abc$ conjecture \cite{silverman}. For base two, Bachmann \cite{bachmann} reports a proof of infinitude by a determinant method. Ercan \cite[Theorems~2, 8 and 9]{ercan} obtains simple primes of
every sufficiently large prescribed rank and quantitative counts
from spectral estimates. In particular, the full coefficient
$\zeta(2)\zeta(3)/\zeta(6)$ already occurs there. For rational
roots the uniform rank result together with the cyclotomic
estimate above also yields common orders. The distinction in
Theorem~\ref{fronth} is the use of a single fixed radical deficit
in place of a spectral inequality. This route incurs the stated
loss and does not supply every sufficiently large order.

The prescribed orders in Corollary~\ref{fronte} allow a closer comparison. Ercan \cite[Theorem~5]{ercan} supplies an odd simple divisor of $a^{2^j}+1$ for $j\ge8$ and every $a\ge2$, and for $j\ge2$ at even bases up to $20$. Theorem~B(b) of \cite{w15:simple} treats both signs for exponents at least eleven, hence all $j\ge4$ at even bases. Among even bases the range left by these two comparisons is $a\ge22$ at $j=2,3$. It follows here from the same unit-gap classification. Theorem~H(a) of \cite{w15:simple} gives a quantitative order criterion at general exponents. Corollary~\ref{frontf} instead treats every power of two from four onwards without a lower bound on the base. It uses a different comparison and an exhaustive fourth-power check. We make no claim of absolute priority.

\subsection{Dependence on the spectral theorems}
The two proofs at distance one share a finite list, with
different global inputs. The rational proof uses the
unrestricted-weight theorem of \cite[Theorem~3.3]{ASH9}.
For the relative proof, the stable inequality and coefficient
change in \cite[Section~10]{ASH9} suffice. The removal of
stability, the exact charge and the passage to the common
Witt kernels are established above. We make no independent
verification claim for the underlying spectral theorems.
An open optimization problem is to attain simultaneously
the small unit cutoff here and the smaller gap exponent of justin.

\section{A signed sum with two cube-full terms}\label{gap:orders}
Consider a primitive identity $A=B+C$ of nonzero signed
integers, with $|B|,|C|$ cube-full and $|A|$ $j$-full.
Write $M=\max(|A|,|B|,|C|)$, $H=\log M$ and $q=|A|/M$.
The case $|A|=1$ would give two consecutive cube-full integers.
It is excluded by Corollary~\ref{frontc} under the inputs there.
We now treat $|A|>1$ directly, without a search bound.

\subsection{An upper bound on the ratio}
Four branches of a twelve-point cover pass close to rational
lines above the primes of $A$. At high order, their weighted
contributions suffice to bound the ratio even when the other
eight branches carry no flag weight.

\begin{thm}[Separation in a signed sum]\label{sum:separation}
Use the independent orders inequality and coefficient change
of Theorem~\ref{g18:transfer}. If $j\ge64$ and $|A|>1$, then
\begin{equation}\label{sum:linear}
 1.211\log|A|< H+
 \begin{cases}
  9.360& (2\mid A),\\
  10.097& (2\nmid A).
 \end{cases}
\end{equation}
In particular $B,C$ have opposite signs. For odd $A$ one has
$q<.009$, and for even $A$ at $j\ge128$ one has $q<.000087$.
\end{thm}
\begin{proof}
Let $\omega$ be a primitive cube root of unity and
$\iota^2=-1$. Take the twelve choices
\[
 T^3=-C/B,\qquad
 U^4=-\omega^2\frac{T-\omega}{T-\omega^2},\qquad
 P_U=[1+U:\iota(1-U)].
\]
All differences in the fraction are nonzero since $A\ne0$.
Apply Theorem~\ref{g18:transfer} over $F=\Q$ with the Euclidean
metric, in a common Galois field containing the coordinates and
roots of unity. Indeed a rational $P_U$ would put $U$ in
$\Q(\iota)$ and $T$ in $\Q(\iota,\omega)$. A cubic over
$\Q$ without a rational root is irreducible, so the degree-four
field could contain such a $T$ only if $-C/B$ were a rational
cube. Then $T\in\Q(\omega)$ and
$U^4\in\Q(\omega)\cap\Q(\iota)=\Q$. The displayed fractional
linear map sends the unit circle to the real line, taking
$1,-1,\omega^2$ to $1,-1,\infty$. This would give $|C|=|B|$,
impossible by primitivity and the order on $A$.

\emph{Heights of the marks.}
At any finite place the minimum valuation of the two coordinates
is at least $\min(0,\nu U)$. Summed over the four choices of $U$,
the corresponding height cost is bounded by
\[
 [\nu(T-\omega^2)-\nu(T-\omega)]_+
 \le \nu(T-\omega^2)+(-\nu T)_+ .
\]
The sum over $T$ of the right side is $v_p(A)$ by the cubic
equation. Denote any saving from coordinate content by a positive
term on the left of the height inequality.

At infinity the norm is at most $2\max(1,|U|)$. The product
over $T$ of the larger of $|T-\omega|,|T-\omega^2|$ is at most
$3^{3/2}M/|B|$. To see this put $r=|C/B|^{1/3}$. For real root
$r$ the product is $(1+r+r^2)^{3/2}$, and for real root $-r$
it is $(1+r)^2\sqrt{1-r+r^2}$. These are bounded respectively
by $3^{3/2}$ and $4$ times $\max(1,r^3)$.
The product of the denominators is $|A/B|$ in absolute value.
The same computation works at every embedding. Thus the sum of
the heights, before the content saving, is at most
\[
 H+\tfrac32\log3+12\log2 .
\]

\emph{Price and gain.}
Use $(a,b,L)=(1.15,2.40,2.50)$ with the profile and
$R,\lambda,\Phi$ of Section~\ref{prior17:section}.
An axis has height zero and a diagonal $[1:\pm1]$ has height
$(\log2)/2$. Use $s=0,1$ respectively and set
$u_0=.617$, $u_1=.519$.
For a contact of depth $c\ge61$ with first coefficient of
valuation at least $.975c$, choose weight $cu_s\log p$.
After division by $R$ and removal of the flag charge, a pair
of such contacts of the same depth gives at least $cK_s\log p$,
where, with $d_1=1$, $d_2=.975$,
\[
 K_s=\frac{1}{R}\left(
  \int_1^L o(z)\min\{u_sz,d_{o(z)},2-u_sz\}\frac{dz}{z^2}
  -s u_s\log2\right).
\]
This is the isolated estimate of Section~\ref{prior17:section}
on each mark. The three affine pieces integrated there give
\[
 K_0>.792,\quad K_1>.419,\quad
 \Phi<-.447,\quad \lambda<.431.
\]
For instance the break points in the order-two band are
$.975/u_s$ and $1.025/u_s$. The reciprocal-interval formula
for $\Phi$ has only the prime power two. Using $\Gamma>2.41509$
and the logarithm bounds in Section~\ref{sec:tame} gives
$K_0>.792013$, $K_1>.419187$ and $\Phi<-.447273$.
Write $k=1.211$.

\emph{The four measured marks.}
Fix a finite place above $p\mid A$ and write $n=v_p(A)$.
Choose the cube root $T_0$ near one. For $p\ne3$ this is the
simple lift with $\nu(T_0-1)=n$. At $3$ Hensel lifting at one
gives a rational local root of depth $n-1$, since $n\ge64$.
The identity
\[
 U^4-1=\omega\frac{T_0-1}{T_0-\omega^2}
\]
has right side of valuation $n$ away from three and $n-3/2$
at three. Write $U=\eta V$, $\eta^4=1$, with $V$ near one.
At odd $p$ the valuation of $V-1$ is the displayed depth.
The centres $\eta=1,-1$ give the axes and $\eta=\pm\iota$
the two diagonals. Since the coordinate change has determinant
$-2\iota$, these depths are preserved in the corresponding
primitive rational charts. The chosen roots and their charts
lie in tame fields, since $T_0$ is rational locally and the
fourth root at one lifts simply. The first coefficient has
valuation at least $c-1$ at depth $c$.

At two, $V$ belongs to an unramified field by Hensel lifting
at one with $n>4$, and $\nu(V-1)=n-2$. The two axial charts
are unit multiples by fourth roots of unity of
$(1-V)/(1+V)$, of depth $n-3$. The diagonal charts are obtained
by subtracting the target slope $\pm1$ from
$\iota(1-U)/(1+U)$. Up to signs their numerators are
$(1\pm\iota)(1-V)$ and the denominators $1\pm\iota V$
have valuation $1/2$. Thus the diagonal depth is $n-2$.
The logarithmic coefficient of $1-V$ or $1+V$ has valuation
at least $-1$ in the unramified field. From $\iota^2=-1$
one has $\nu(\partial\iota)\ge-1$. Hence each factor
$1\pm\iota$ or $1\pm\iota V$ has logarithmic coefficient of
valuation at least $-3/2$. The product rule now gives
$\nu(\partial t)\ge c-3/2\ge .975c$ in all four charts.
Their coordinate contents at two total
$2\cdot1+2\cdot(1/2)=3$.

\emph{The zero-weight marks.}
For $p\mid A$ the other two cube roots are $\omega T_0$ and
$\omega^2T_0$. For each choose $W=U$ or $U^{-1}$ integral.
Then $4\nu W$ is $n$ for $p\ne3$, and $n-3/2$ for $p=3$.
The expression for $W^4$ belongs to a tame field. By the
logarithmic product rule $\nu(\mathcal L(W))\ge-1-\nu(4)$.
Thus $\partial W$ is integral. The coordinate
$\pm\iota(1-W)/(1+W)$ has integral first coefficient at odd
$p$ and one of valuation at least $-1$ at two.

For $p\nmid A$ take $Z=T$ or $T^{-1}$ integral. Both linear
factors in the fraction giving $U^4$, after this substitution,
are units. Otherwise $Z^3$ would reduce to one. For $p\ne3$
the cubic is tame and either $Z$ is an unramified unit or
$\nu Z\ge1$ by cube-fullness. This gives integral $\partial Z$
and $\partial(U^4)$. At $p\ge5$ all primitive charts required
at zero weight therefore have integral first coefficient.
At two, $\nu(\partial U)\ge-2$. If $A$ is odd one of $B,C$
is even, so $Z$ reduces to zero and $U^4$ reduces to a
nontrivial cube root of unity. Thus $1+U$ is a unit. In the
derivative of $\iota(1-U)/(1+U)$ the multiplier of
$\partial U$ contains a factor of two, giving valuation
at least $-1$ for the first coefficient of the chart.
At three the rational cube $Z^3$ gives
$\nu(\partial Z)\ge-1$, by the ordinary rule for a unit
and the logarithmic rule when $\nu Z\ge1$. The multiplier
of $\partial Z$ in the fraction for $U^4$ contains
$\omega-\omega^2$, of valuation $1/2$. Since
$\nu(\partial\omega)\ge-1/2$, this gives
$\nu(\partial U)\ge-1/2$. The matrix has unit determinant
at three, so the same bound holds in a primitive chart.

\emph{Collecting the local costs.}
At three, either the measured loss is $3k/2$ in units of
$\log3$, or the twelve unmeasured losses total at most
$6\lambda$. Both are below $6\cdot.431$.
At two every zero-weight mark costs at most $\lambda-J$
in units of $\log2$, where
\[
 J=\frac{1/2-1/L+1/(2a)-1/b}{R}>.112 .
\]
Indeed Lemma~\ref{prior17:pivot} with $D=1$, $c=0$ saves
at least $1,2,1$ in upper-slot units for patterns $12,22,21$
on the intervals cut by $1,a,b/2,L/2$. Integration gives $J$.
For even $A$, the four weighted contacts supply at least
$k(n-3)+.419$ and the content adds three. For odd $A$ all
twelve marks have zero weight at two. These estimates apply
at each place, even if the labels of the measured marks change.
Since the local degrees sum to one at each prime, summation
of \eqref{g18:realstep} gives
\begin{align*}
 k\log|A|&< H+\tfrac32\log3+12(\log2-.447)
            +6\cdot.431\log3+ E_2\log2,\\
 E_2&=\begin{cases}
 3k-.419+8\cdot.319-3& (2\mid A),\\
 12\cdot.319& (2\nmid A).
 \end{cases}
\end{align*}
The excess over $H$ is below $9.360$ and $10.097$ respectively.
Subtracting $\log|A|$ gives
$\log q<C-.211\log|A|$, with $C$ the corresponding constant.
For even $A$ use $|A|\ge2^j$ and $.211\cdot64\log2>9.360$.
For odd $A$ use $|A|\ge3^j$. This gives the stated bounds.
In both cases $q<1$ forces opposite signs.
\end{proof}

\subsection{The remaining range at high order}
The ratio estimate gives a lower bound on the size of a
putative sum. We spell out its implications at a fixed height
so that its direction is explicit.
\begin{prop}[Orders in a bounded range]\label{sum:orders}
Under the hypotheses of Theorem~\ref{sum:separation}, if
$j\ge92$ and $H<112.129$, then
\[
 |A|=2^e,\qquad j\le e\le144 .
\]
Without the height restriction, every exception to this conclusion
has $H>112.129$ and $q<.000014$.
\end{prop}
\begin{proof}
If $A$ has an odd prime divisor, then $|A|\ge3^{92}$.
Equation~\eqref{sum:linear} gives
$H>1.211\cdot92\log3-10.097>112.129$ and
$q<\exp(10.097-.211\cdot92\log3)<.000014$.
Otherwise $|A|=2^e$ with $e\ge j$. For $e\ge145$ the same
calculation gives $H>1.211\cdot145\log2-9.360>112.129$
and $q<.0000072$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize,x=.124cm,y=.116cm]
\foreach \y in {0,8,16,24,32}{
 \draw[black!15](64,\y)--(145,\y);
 \node[left] at (64,\y){\y};}
\foreach \x in {64,80,92,101,112,128,145}{
 \draw[black!15](\x,0)--(\x,34);
 \node[below] at (\x,0){\x};}
\draw[citeblue,line width=1.15pt](64,6.83644)--(145,33.92504);
\draw[urlgreen,line width=1.15pt](64,.00037)--(145,17.09137);
\node[citeblue] at (82,17){Odd $A$};
\node[urlgreen] at (126,9){Even $A$};
\node at (104.5,-6.4){Required order $j$ on $|A|$};
\node[rotate=90] at (54,17){Lower bound on $-\log_2 q$};
\end{tikzpicture}
\caption{The bounds $(.211j\log p-C)/\log2$ from
Theorem~\ref{sum:separation}, with $(p,C)=(3,10.097)$
for odd $A$ and $(2,9.360)$ for even $A$.}\label{fig:ratio}
\end{figure}

There is an independent, much larger cutoff. Moving the signs
gives a primitive positive sum with the largest magnitude on
one side. For $j\ge4$ the three magnitudes have multiplicities
at least $3,3,4$ in the order $|B|,|C|,|A|$. Thus
\texttt{campana334Merged} in \cite{wcount} yields
$M<T_3(51.784)$. When $|A|>1$, it also gives
$j\le\log_2|A|<T_2(51.784)$. These bounds require no spectral
estimate.

A cutoff small enough to exclude order $145$ requires a further argument.
Indeed \eqref{sum:linear} is preserved when $H$ increases at
fixed $|A|$. A global exclusion at order $145$ would follow
from an independent upper bound $H<112.129$ just for
$q<.000014$ in that order range, together with the unit case.
Neither this upper bound nor a general exclusion for $(3,3,4)$
is established here.

\section{Code and reproducibility}
The computational material used here is available in the public
repository \cite{campanacode}. Paths are relative to the root of
that repository at the cited revision of the main branch, unless
a different directory or historical revision is specified. Use
the archived versions of the programs, not the most recent
substitute for a specific search. Run all programs with assertions
enabled. The main replay guide is
\path{paper/series/v12/Reproduction/gaps/README.md}. It gives
root-relative commands for the fourth-full and cube tests,
the complete three-band CPU enumeration, and the rational
spectral and order certificates. The archived integer columns
are the comparison targets; elapsed times are not. The programs
use Python with rational and integer arithmetic, GNU C++17,
OpenMP and GMP for the large CPU search, and CUDA for the
earlier accelerated search.

\paragraph{External input and exact power tests}
For Theorem~\ref{fronth},
\path{paper/series/v12/Reproduction/witt/check.py} checks
the exponents and the height threshold in the combined
declaration of \cite{wcount}. We checked the statement
and did not rerun the external proof. For this statement check,
run \path{paper/series/v12/Reproduction/witt/check.py}
with the path to a separate checkout of \cite{wcount} at
the cited revision. The comparison output is
\path{paper/series/v12/Reproduction/witt/check.log}.

For Proposition~\ref{short:fourthfull} and the cubes below $2^{81}$
we ran \path{paper/series/v12/Reproduction/gaps/verify.py}.
Both tests use integer arithmetic. In the same directory
\path{crosscheck.py} reconstructs the entire fourth-full set by
adjoining prime powers in increasing prime order. It also tests
the cyclotomic identities and lifting on small rational examples.
Those checks do not test the height theorem. This directory
contains the logs of all three CPU bands, the fourth-power
check and the numerical verifiers listed below.

For the initial range in Lemma~\ref{lem:fourth} we ran \path{fourth.cpp} and
\path{sieve.cpp} in \path{paper/series/v6/Reproduction/ferm/}.
The programs use different traversals and integer root tests.
Their parity counts agree. The two logs and build commands are
included there.

\paragraph{Full signed noncube enumeration}
The \code{unit-gap}{\nolinkurl{unit-gap/}} directory of the repository provides \texttt{frontier.cu}, \texttt{audit.cpp}, and the original run records. The $88$-bit run on an NVIDIA GeForce RTX 3050 Laptop GPU with CUDA 12.9 used a prime table generated by the prime sieve documented in the \code{unit-gap}{archived run record}. It tested $3\,127\,300\,176$ inputs in both directions, or $6\,254\,600\,352$ signed positions. These are archived GPU results.

From the repository root, build the CPU verifier and repeat the
three disjoint bands with the following commands (adjust the
OpenMP thread count to available memory).
\begin{verbatim}
g++ -O3 -std=c++17 -fopenmp unit-gap/audit.cpp -lgmp -o audit
./audit 81
./audit 84 81
./audit 88 84
\end{verbatim}
\paragraph{Independent interval and order checks}
Within \path{unit-gap/}, for this manuscript we executed the Python verifiers
\texttt{degree24.py}, \texttt{degree48.py}, \texttt{cutoffs.py} and \nolinkurl{check_records.py}. The first program also reruns the exact cube test. We built \texttt{audit.cpp} with GCC, GMP and OpenMP. The archived checks using \texttt{controls.py} cover $16,19,21$ bits. We repeated the complete noncube search on CPU using \texttt{audit 81},
\texttt{audit 84 81} and \texttt{audit 88 84}. The three disjoint bands
contained $483\,942\,057$, $486\,210\,855$ and $1\,480\,732\,302$ noncubes.
The combined $4\,901\,770\,428$ signed tests on $2\,450\,885\,214$ noncubes
gave no powerful neighbour. Together with the separate cube check of
Lemma~\ref{ug:finite}, this reproduces the finite input $F_{88}$ on CPU. The new records are \path{first.log}, \path{middle.log} and
\path{last.log} in \path{paper/series/v12/Reproduction/gaps/}.
The first band alone, together with the smaller cube check,
supplies the relative route. For the first two bands combined
the input and first-filter counts agree with the earlier split
at $83$ bits. The later primorial depends on the endpoint of
each run, so its intermediate counts need not be additive
across different partitions.
The companion calculations are in \href{https://github.com/sapinedamo/weak-campana-sums/tree/main/paper/series/v2/Reproduction/III}{\nolinkurl{paper/series/v2/Reproduction/III/}}. The first script, \nolinkurl{gap_profiles.py}, takes the directory containing \texttt{degree48.py} as its optional argument. With assertions enabled, it checks the $360$ dyadic cases, seven ternary losses, exceptional-prime bounds, refined cutoffs and higher-order rows using rational intervals. The verifier uses the odd series through degree $49$ with a rigorous tail, and the separate rational check uses degree $83$. Logs are in \nolinkurl{III/checks/}. For Section~\ref{gap:orders} we executed \nolinkurl{signed_orders.py} in \path{paper/series/v8/Reproduction/III/}. It checks the two integrated gains, the archimedean and scalar terms, the parity constants and the final comparisons by rational intervals, with results recorded in \nolinkurl{signed_orders.log}. No numerical check establishes a general spectral inequality.

For Lemma~\ref{lem:fourth} the directory
\href{https://github.com/sapinedamo/weak-campana-sums/tree/main/paper/series/v8/Reproduction/fourth}{\nolinkurl{v8/Reproduction/fourth/}}
contains the independent CPU program \nolinkurl{fourth_check.cpp}
and the accelerated run \nolinkurl{fourth_cuda.py}. The latter
checked its CUDA prime list against Eratosthenes, marked the
progressions on an RTX 3050 Laptop GPU and completed the tests
with arbitrary precision integers on the host. The entry point
\texttt{public.py} substitutes the same Eratosthenes list.
The integer tests in Theorem~\ref{fronth} use
\path{paper/series/v8/Reproduction/III/order_density.py}.
The logs \path{order_density.log}, \path{fourth_check.log} and
\path{fourth_cuda.log} are stored next to the corresponding
programs. The newer replay directory also preserves the
\path{degree24.log}, \path{degree48.log}, \path{cutoffs.log},
\path{check_records.log}, \path{gap_profiles.log},
\path{signed_orders.log} and \path{order_density.log}
outputs for direct comparison.

For a direct check of the CPU method, let $P$ be the primorial through $\lfloor2^{h/5}\rfloor$. A surviving input $J$ is first tested against $d=\gcd(J,P)$. If $d^2\nmid J$, some prime in the support of $d$ is simple. Otherwise divide by $d^2$ and remove all remaining factors of $d$ by repeated gcd. This gives exactly the cofactor $J'$ used in Lemma~\ref{ug:finite}. The implementation evaluates $P$ modulo products of candidates down a binary tree. If a node has modulus $m$ and its child has modulus $n$, then $n\mid m$, so $(P\bmod m)\bmod n=P\bmod n$. This accounts for the entire batch without any independence assumption on the candidates.

\section*{Provenance statement}
ChatGPT and Codex assisted with the mathematical analysis, implementation, exposition and checks. The spectral arguments rely on the indicated theorems of OpenAI. Theorem~\ref{fronth} uses the separate height theorem in \cite{wcount}. The signed-sum ratio bounds use the spectral results. The order restriction in Proposition~\ref{sum:orders} applies in the stated height range. The proofs and computations await independent specialist review.

\end{document}